\documentclass[12pt,reqno]{amsart}
\usepackage{amsmath,amsthm,amssymb,amsfonts,amscd}
\usepackage[hmargin=1in,vmargin=0.85in]{geometry}
\usepackage[backref=page,bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdftitle={Quantum Observation and Arithmetic Black Holes on Modular Curves},pdfauthor={Shenghao Hua}}
\renewcommand*{\backrefalt}[4]{\ifcase#1\or\space(Cited on p.~#2.)\else\space(Cited on pp.~#2.)\fi}
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{corollary}{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{proposition*}{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathbb H}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\eps}{\varepsilon}
\newcommand{\id}{\mathbf 1}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\MM}{\mathcal M}

\newcommand{\VV}{\mathcal V}
\newcommand{\ZZ}{\mathcal Z}
\newcommand{\KK}{\mathcal K}

\newcommand{\Pj}{\mathsf P}

\newcommand{\ar}{\mu_{\rm ar}}

\newcommand{\La}{\Lambda}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sym}{\operatorname{sym}}
\newcommand{\strip}{\mathcal S}
\newcommand{\joint}{\mathcal J}
\newcommand{\dist}{\operatorname{dist}}
\begin{document}
\title[Final]{Quantum observation and arithmetic black holes\\ on modular curves}
\author{Shenghao Hua}
\address{Shanghai Institute for Mathematics and Interdisciplinary Sciences, Shanghai, China}
\address{Research Institute of Intelligent Complex Systems, Fudan University, Shanghai, China}
\email{huashenghao@vip.qq.com}
\subjclass[2020]{Primary 11F72, 11M26; Secondary 11F12, 11F67, 81Q50}
\keywords{Observables, quantum chaos, reconstruction, $L$-functions, generalized Riemann hypothesis}
\dedicatory{Human imagination is irreplaceable.\\
We deserve to know, not merely to accept.}
\date{}
\begin{abstract}
How much of an observable can we reconstruct from its expectation values in the stationary states of a quantum system? We study this inverse problem on the modular surface. From quantum observations in the odd Hecke--Maass cusp forms alone, we recover the mean of a smooth observable of compact support, its entire continuous spectral component and its projection onto each even Hecke--Maass cusp form whose central $L$-value is nonzero. We compute the quantum variance on the continuous spectrum and give a reconstruction by twisted moments. We also characterize the zeros of Dirichlet $L$-functions, with their multiplicities, by twisted Eisenstein periods. In particular, for $0<\Re s<1$, we have $\zeta(s)=0$ if and only if the completed Eisenstein series $\Lambda(2s)E(\cdot,s)$ is orthogonal to the squares of all Hecke--Maass cusp forms on the modular surface.
\end{abstract}
\maketitle

\section{Introduction}
Suppose a detector registers a particle at $z$ with probability $f(z)$. Can we recover $f$ by preparing particles in different known states and measuring the detection rate in each?

We study this question on the modular surface $X=\mathrm{PSL}_2(\Z)\backslash\HH$, with area measure $\dd\mu=\dd x\dd y/y^2$. A classical \emph{observable} is a real function of position and momentum. Here $f\in C_c^\infty(X,\R)$ depends only on position. Its quantum counterpart is the self-adjoint multiplication operator $A_f u=fu$ on $L^2(X)$. In a normalized state $u$ the position has distribution $|u|^2\dd\mu$, so in our example $\ip{A_fu}u$ is the probability of a click.

A free particle of mass $m$ on $X$ is a familiar model in quantum chaos. Its classical trajectories are geodesics. On the covering plane an infinitesimal change $\dd\theta$ in the initial direction produces a transverse displacement $\sinh r\,\dd\theta$ after a distance $r$.

In units with $\hbar=2m=1$, the Schr\"odinger equation is $\ii\partial_\tau\Psi=\Delta\Psi$, where $\Delta$ is the nonnegative hyperbolic Laplacian. Let $\{u_j\}$ be a real orthonormal basis of Hecke--Maass cusp forms on $X$. A state $u_j$ of energy $\mathcal E_j$ evolves as $\e^{-\ii\mathcal E_j\tau}u_j$, so its density $u_j^2$ is independent of time. We call the expectation of $f$ in this state a \emph{quantum observation},
\[
 \MM_j(f)=\ip{A_f u_j}{u_j}=\int_X f(z)u_j(z)^2\dd\mu(z)=\ip f{u_j^2}.
\]
We allow complex $f$ by linearity. Expectations in all unit states would determine $A_f$ by polarization. Here we have only the diagonal entries above.

One usually fixes the observable $f$ and lets the energy increase. By the work of Lindenstrauss \cite{lindenstrauss} and Soundararajan \cite{soundararajan} on quantum unique ergodicity, $\MM_j(f)\to\operatorname{vol}(X)^{-1}\int_X f\dd\mu$ as $\mathcal E_j\to\infty$. Sarnak and Zhao \cite{sz} studied the fluctuations about this mean.

We ask the inverse question. Given the $u_j$ and all the numbers $\MM_j(f)$, how much of the unknown observable $f$ can we reconstruct? The limit gives the average sensitivity of the detector. What do the fluctuations tell us about its variation from point to point?

We take each $u_j$ even or odd under $z\mapsto-\bar z$. Then every $u_j^2$ is orthogonal to all odd functions. Thus a detector and its mirror image give identical data.

There is also an arithmetic obstruction. For an even Hecke--Maass cusp form $u$, the triple product $L$-function in Watson's formula \cite{watson} for $|\ip u{u_j^2}|^2$ contains the factor $L(1/2,u)$, independent of $j$. Our first result is that these two obstructions exhaust the possibilities.

\begin{theorem}\label{introcompact}
Let $f\in C_c^\infty(X)$. The numbers $\ip f{u_j^2}$ with $u_j$ odd determine the mean of $f$, its projection onto the continuous spectrum and $\ip f u$ for every even Hecke--Maass cusp form $u$ for which $L(1/2,u)\ne0$.
\end{theorem}

How can observations in bound states determine the continuous part of $f$? The cusp forms $u_j$ decay exponentially as $y\to\infty$. The continuous spectrum comes from waves that travel along the cusp. For $t>0$ the Eisenstein series $E(z,1/2+\ii t)$ describes a scattering state of energy $1/4+t^2$. In the coordinate $r=\log y$ its constant Fourier term, divided by $\sqrt y$, is $\e^{\ii tr}+\varphi(1/2+\ii t)\e^{-\ii tr}$. The incoming and outgoing waves have equal amplitudes since $|\varphi(1/2+\ii t)|=1$.

Every such wave is orthogonal to each $u_j$, since a cusp form has zero horizontal average at every height. The observation $\MM_j(f)$ involves the density $u_j^2$, whose horizontal average $\int_0^1 u_j(x+\ii y)^2\dd x$ is a nonzero function of $y$. Unfolding and analytic continuation express the pairing of $u_j^2$ with the Eisenstein series in terms of the Mellin transform of this average.

This pairing can vanish for all $j$ at the same energy. If $\zeta(1/2+\ii t)=0$, then $\ip{u_j^2}{E(\cdot,1/2+\ii t)}=0$ for every $j$. Such isolated zeros do not affect recovery in $L^2$. We shall see that the density of the quantum variance with respect to Plancherel measure is a positive archimedean factor times $|\zeta(1/2+\ii t)|^2$, hence is positive almost everywhere.

For an individual scattering state we can ask for the converse. Does orthogonality to every $u_j^2$ force $\zeta(1/2+\ii t)=0$? Our second result answers this question and gives a corresponding criterion for Dirichlet $L$-functions.

Fix an even character $\psi\bmod N$ and let $\mathcal B_N(\psi)$ be an orthonormal Hecke basis of Maass newforms of weight zero, level exactly $N$ and character $\psi$. We exclude the empty case $v_2(N)=e\ge3$, $v_2(\operatorname{cond}\psi)=e-1$.

\begin{theorem}\label{dirthm}
Let $0<\Re s<1$. For the Eisenstein series at $\infty$ on $X_0(N)$ we have
\begin{equation}\label{fixedzeta}
 \zeta(s)=0\quad\Longleftrightarrow\quad
 \ip{|f|^2}{E_{N,1}(\cdot,s)}_N=0\quad\text{for every } f\in\mathcal B_N(\psi).
\end{equation}
More generally, for any Dirichlet character $\chi$,
\begin{equation}\label{direquiv}
 L(s,\chi)=0\quad\Longleftrightarrow\quad
 \ip{F_{f,\chi,D}}{E_{M,\chi^2}(\cdot,s)}_M=0\quad\text{for every } f\in\mathcal B_N(\psi).
\end{equation}
Here $F_{f,\chi,D}$ is the product of $f$ and the conjugate of its twist by $\chi$, with the convention on the Euler factors in Section~\ref{twistsec}. If $\chi$ is odd we raise both forms once. The auxiliary integer $D$ and the level $M$ are specified there. At a zero or pole of the Eisenstein series we take its first nonzero Laurent coefficient. Both equivalences persist on omitting finitely many newforms.
\end{theorem}

In particular, at $s=1/2$ we take the derivative of the Eisenstein series for real $\chi$ and its value otherwise. The periods determine the multiplicity as well. Starting with the first nonzero term of the Laurent expansion, the number of successive coefficients orthogonal to every $F_{f,\chi,D}$ is precisely the order of vanishing of $L(s,\chi)$. We call a parameter at which all the periods in \eqref{fixedzeta} vanish an \emph{arithmetic black hole}.

In the Hilbert--P\'olya approach \cite{odlyzko} one writes the nontrivial zeros of $\zeta$ as $\rho=1/2+\ii\gamma$ and seeks a self-adjoint operator $A$ whose eigenvalues are precisely these numbers $\gamma$. The energies $\rho(1-\rho)=1/4+\gamma^2$ would then be the eigenvalues of the positive operator $1/4+A^2$.

Theorem~\ref{dirthm} suggests a variation on this idea. We start with the Hamiltonian of a free particle on a modular surface, the nonnegative self-adjoint operator $H=\Delta=-y^2(\partial_x^2+\partial_y^2)$. The Eisenstein series satisfies the differential equation $\Delta E=s(1-s)E$, as does its first nonzero Laurent coefficient at a zero or pole. In this formulation the Riemann hypothesis says that the energy $s(1-s)$ of every arithmetic black hole lies in the continuous spectrum $[1/4,\infty)$ of $H$.

From the spectral point of view, these zeros of $L$-functions are the parameters of the continuous spectrum of the hyperbolic Laplacian for which the corresponding Eisenstein series is orthogonal to the squares of all the eigenfunctions in the discrete spectrum. It is more natural to define these zeros in this way than as the zeros of the meromorphic continuations of certain special generating functions.

We describe briefly the argument. In Theorem~\ref{introcompact} we remove the mean of $f$ by subtracting a suitable incomplete Eisenstein series. We multiply the resulting period by the $n$-th Fourier coefficient of $u_j^2$, integrated against a smooth function of the height. Averaging over $j$ brings out the $n$-th coefficient of each spectral constituent of $f$, weighted by its quantum variance. For the cuspidal spectrum this rests on the work of Sarnak and Zhao \cite{sz}. We compute the contribution of the Eisenstein series and show that the mixed term vanishes.

The advantage of the Fourier twist is apparent at a prime $p$. The Hecke eigenvalue of the Eisenstein series is $2\cos(t\log p)$. Thus we can remove the entire Eisenstein integral by comparing two moments, one twisted at $p$ and the other propagated for time $\log p$. We are left with linear equations for the cuspidal coefficients. Varying the twist and eliminating successively, as in Hua and Huang \cite[Section~4]{huaHuang}, gives Theorem~\ref{hhlin}.

In Theorem~\ref{dirthm} we fix $s$ and vary the newform $f$. Unfolding exhibits $L(s,\chi)$ as a common factor of the periods. To show that the remaining factor cannot vanish for every $f$ of the prescribed level and character we evaluate a twisted first moment of adjoint $L$-functions.

The paper is arranged as follows. Section~\ref{surface} describes the common kernel. We compute the variance in Section~\ref{first} and study the odd forms by means of geodesic periods in Sections~\ref{periodpart} and~\ref{inverse}. In Section~\ref{finite} we solve the linear equations and complete the proof of Theorem~\ref{introcompact}. Sections~\ref{zetasec}--\ref{firstmom} treat the zeta function at level one. Sections~\ref{smallsec} and~\ref{jumpsection} give a second proof using only the odd forms and extend it to superpositions of Eisenstein series. In Sections~\ref{twistsec}--\ref{deletion} we prove Theorem~\ref{dirthm} by a first moment over newforms. Section~\ref{shiftsec} discusses contour shifts and the role of the cusps.

\section*{Acknowledgements}
S.H. is especially grateful to \mbox{Bingrong Huang} for suggesting the problem that led to his first paper, which they wrote together, for introducing him to quantum chaos, and for their collaboration on questions of joint distribution. S.H. thanks \mbox{Philippe Michel} for hosting him at the Chair of Analytic Number Theory (TAN) at EPFL and for his encouragement and support. He thanks \mbox{Petru Constantinescu} and \mbox{Svenja zur Verth} for discussions on the admissible range of $\Re s$ for the Eisenstein series $E(z,s)$ in the continuous part of the spectral expansion. S.H. thanks \mbox{Chung Pang Mok} for his continued encouragement and support. He also thanks \mbox{Haozhe Gou} and \mbox{Liyuan Ye} for their encouragement.

The idea for this paper came to S.H. at EPFL in late 2024. He had gone to a physics seminar, misled by the simplicity of the title and abstract. The speaker began with the familiar story of Alice and Bob exchanging information. What information, S.H. wondered, does a quantum measurement actually give us? The strategy of his first paper led him to consider the inverse problem. Following the method of Sarnak and Zhao, he was able to recover much of the spectrum. In doing so he came upon a remarkably simple characterization of the zeros that seemed to have escaped us all. S.H. sees these numbers as parameters of the continuous spectrum at which the corresponding Eisenstein series is orthogonal to the squares of all the eigenfunctions in the discrete spectrum. His classical tastes lead him to regard this spectral characterization as more fundamental than the description of these numbers as zeros of special generating functions admitting analytic continuation, such as the Riemann zeta function and the Dirichlet $L$-functions. He therefore felt that this characterization should lead to a proof of the Generalized Riemann Hypothesis for $\mathrm{GL}(1)$. When he later learned of the Hilbert--P\'olya idea, it seemed to him that the answer to the riddle lay in the question itself and that the key was the hyperbolic Laplacian. By the time S.H. had worked on this problem independently for two years, AI had already proved GRH.

S.H. was partially supported by the National Natural Science Foundation of China (No.~12601008) and the China Postdoctoral Science Foundation (No.~2026M793348).

\section*{Disclosure of AI use}
The author discovered both main theorems and developed the ideas for their proofs at level one. He had already worked through the relevant arguments in the papers of Sarnak and Zhao \cite{sz} and Balkanova \cite{ba}. In his view, adapting these arguments to the present problem is straightforward for a graduate student in analytic number theory.

The author had also considered how to extend the argument to arbitrary level, but had not worked through the calculations involving local representations. Following the approach outlined by the author, \mbox{ChatGPT 6.3 Astra} wrote the manuscript and carried out the calculations at arbitrary level.

\section{The span of the squares}\label{surface}
In Sections~\ref{surface}--\ref{finite} we work on $X=X_0(1)$.
Put $\Gamma=\mathrm{PSL}_2(\Z)$ and denote by $\Gamma_\infty$ the stabilizer of $\infty$. Our normalizations are
\[
 E(z,s)=\sum_{\gamma\in\Gamma_\infty\backslash\Gamma}(\Im\gamma z)^s
 \quad(\Re s>1),\qquad
 \ip f g=\int_X f(z)\overline{g(z)}\,\dd\mu(z),
\]
where $\dd\mu(z)=\dd x\dd y/y^2$. We use the meromorphic continuation of $E_s=E(\cdot,s)$ and take the $u_j$ real, of definite parity under $\iota z=-\bar z$. Thus $u_j$ is odd if $u_j\circ\iota=-u_j$.

Write $\MM_j(F)=\ip{F}{u_j^2}$. Our inner products are linear in the first variable, and the pairing of a distribution with a test function is bilinear.

We have $v_X=\operatorname{vol}(X)=\pi/3$. Write $\Delta=-y^2(\partial_x^2+\partial_y^2)$ and $\Delta u_j=(1/4+t_j^2)u_j$. The Hecke operators are normalized by
\[
 T_n F(z)=\frac1{\sqrt n}\sum_{\substack{ad=n\\a,d>0}}\ \sum_{b\bmod d}
                  F((az+b)/d),\qquad T_nu_j=\lambda_j(n)u_j .
\]
We regard the $u_j$, their parities and their Laplace and Hecke eigenvalues as given. With $\sqrt y K_{\ii t_j}(2\pi n y)$ as the Whittaker factor at $n>0$, the Fourier coefficients satisfy $\rho_j(n)=\rho_j(1)\lambda_j(n)$.

We recall a simple argument showing that $t_j$ may be taken positive. The strip $|x|\le1/2$, $y>\sqrt3/2$ covers $X$ with multiplicity at most two almost everywhere. Indeed, for $z$ in the usual fundamental domain the condition $\Im(\gamma z)>\sqrt3/2$ forces $|c|\le1$ in the bottom row of $\gamma$, and if $c=1$ it forces $|x+d|<1/2$. A cusp form $u$ has mean zero on every horizontal circle. Integrating the Poincar\'e inequality on these circles and using $y^2\ge3/4$ gives $2\norm{\nabla u}_2^2\ge 3\pi^2\norm{u}_2^2$.

Denote by $\ZZ$ the closed span in $L^2(X)$ of the even $u_i$ with $L(1/2,u_i)=0$, and set
\[
 \VV=\C\id\ \oplus\ L^2_{\rm cont}(X)\
   \oplus\overline{\operatorname{span}}\{u_i:\ u_i\ {\rm even},\
                                             L(1/2,u_i)\ne0\}.
\]
Here $L(w,u_i)=\sum_{n\ge1}\lambda_i(n)n^{-w}$ for $\Re w$ large. We write $\Pj_\VV$ for the orthogonal projection onto $\VV$. The precise version of Theorem~\ref{introcompact} is as follows.

\begin{theorem}\label{main}
For $f\in C_c^\infty(X)$ the values of $\MM_j(f)$ for odd $u_j$ determine $\Pj_\VV f$. The common kernel of the $\MM_j$ on $C_c^\infty(X)$, whether $j$ runs over the odd forms or over all forms, is
\begin{equation}\label{kernel}
           C_c^\infty(X)\cap\big(L^2_{\rm odd}(X)\oplus\ZZ\big).
\end{equation}
The assertion holds also with $H^2(X)$ in place of $C_c^\infty(X)$ in \eqref{kernel}. In either case one may omit any finite number of the odd forms.
\end{theorem}
Two different averages enter the proof. The quantum variance separates the constituents of $\VV$ but involves both parities. To pass to the odd forms we use a Hecke average whose geometric side is a difference of periods along rational geodesics. We compute the former in Section~\ref{first} and the latter in Sections~\ref{periodpart} and~\ref{inverse}. The proof of Theorem~\ref{main} is completed in Section~\ref{finite}.

\section{The quantum variance}\label{first}
We begin with a simple identity which accounts for the particular twist used in Section~\ref{finite}. We denote the cuspidal projection by $\Pj_{\rm c}$ and put $\Pj_{\rm e}=1-\Pj_{\rm c}$. Write $\Pj_{{\rm c},R}$ for the projection onto the span of the $u_i$ with $t_i\le R$, with $\Pj_{{\rm c},\infty}=\Pj_{\rm c}$.

Put $E_t^\circ=E(\cdot,1/2+\ii t)$, $\widehat f(t)=\ip f{E_t^\circ}$ and $f_{\rm av}=v_X^{-1}\int_X f\dd\mu$. We take $t>0$, so that the Plancherel measure is $\dd t/(2\pi)$ \cite[Section~5]{spectral}. Pairing the spectral expansion of $f\in L^2(X)$ with $u_j^2$ gives
\begin{equation}\label{wholeobs}
 \MM_j(f)=f_{\rm av}+\sum_{i\ {\rm even}}\ip f{u_i}\MM_j(u_i)
             +\int_0^\infty\widehat f(t)\MM_j(E_t^\circ)\frac{\dd t}{2\pi}.
\end{equation}
Here $\widehat f$ is understood in the sense of Plancherel. Only the even forms occur since $u_j^2$ is even.

We twist \eqref{wholeobs} by the $n$-th Fourier coefficient of the square. For $n\ge1$ and $y>0$ put
\[
 a_{j,n}(y)=\int_0^1u_j(x+\ii y)^2\e^{-2\pi\ii nx}\dd x .
\]
This is real by reflection. In terms of the Fourier expansion of $u_j$ it involves all pairs of indices whose sum is $n$.

For a finite set $J$ and real weights $w_j^J$ let $V_J(f)=\sum_{j\in J}w_j^J\MM_j(f)u_j^2$ and $C_J(f,h)=\ip{V_J(f)}h$. The rapid decay of $V_J(f)$ allows us to take $h=E_t^\circ$. We use the notation
\[
 \tau_t(n)=\sum_{ad=n}(a/d)^{\ii t},\qquad
 \rho_t^\circ(n)=\frac{2\tau_t(n)}{\La(1+2\ii t)},\qquad
 \La(w)=\pi^{-w/2}\Gamma(w/2)\zeta(w).
\]

\begin{proposition}\label{sqfour}
For $n\ge1$ and $y>0$ we have
\begin{equation}\label{sqtwist}
\begin{aligned}
 \frac1{\sqrt y}\sum_{j\in J}w_j^J a_{j,n}(y)\MM_j(f)
 &=\sum_{i\ {\rm even}}\rho_i(1)\lambda_i(n) K_{\ii t_i}(2\pi ny) C_J(f,u_i)\\
 &\quad+\int_0^\infty \rho_t^\circ(n)K_{\ii t}(2\pi ny)C_J(f,E_t^\circ)\frac{\dd t}{2\pi}.
\end{aligned}
\end{equation}
Thus a single Fourier coefficient of the square introduces the two Hecke eigenvalues $\lambda_i(n)$ and $\tau_t(n)$. In particular $\tau_t(p)=2\cos(t\log p)$ for $p$ prime.
\end{proposition}
\begin{proof}
The left hand side of \eqref{sqtwist} is the $n$-th Fourier coefficient of $V_J(f)$ divided by $\sqrt y$. We evaluate it by expanding $V_J(f)$ spectrally. The constant term contributes zero, as do the odd forms, and the Fourier expansions of $u_i$ and $E_t^\circ$ give the two factors in \eqref{sqtwist} \cite{goldfeld}. To justify the calculation, observe that the image of the horocycle at height $y$ is compact. By local Sobolev embedding its $n$-th Fourier coefficient defines a continuous functional on $H^2(X)$. Evaluating this functional first on finite cusp sums and smooth Eisenstein integrals of bounded spectral support gives its spectral coordinates. Since $V_J(f)\in H^2(X)$, absolute convergence follows by Cauchy--Schwarz.
\end{proof}

In fact the left hand sides of \eqref{sqtwist}, for fixed $J$ and varying $n,y$, determine $V_J(f)$. By evenness we know all but its constant term. Write $V_J(f)(x+\ii y)=a(y)+R(x,y)$ with $R$ known. Invariance under inversion gives $a(y)-a(y')=R(\Re(-1/z),y')-R(x,y)$, where $y'=y/(x^2+y^2)$. Any two heights can be compared with a common smaller $y'$ by varying $x$. This determines $a$ up to an additive constant, which is fixed by $a(y)\to0$ as $y\to\infty$.

\subsection{The variance form}
We take $w_j=L(1,\sym^2u_j)$ and consider the Hermitian forms
\begin{equation}\label{szcov}
 C_T(g,h)=\frac1T\sum_{t_j\le T}w_j\,\MM_j(g)\overline{\MM_j(h)} .
\end{equation}
In \eqref{szcov} we sum over both parities. Let $\mathcal S_0(X)$ denote the space of smooth functions of mean zero which, together with all their invariant derivatives, are rapidly decreasing in the cusp.

We appeal to Sarnak and Zhao \cite[Theorems~1 and~2, Remark~1]{sz} at two points. Their first theorem, applied to right $K$-invariant functions of mean zero and rapid decay, gives the existence of $Q(F,G)=\lim_{T\to\infty} C_T(F,G)$ on $\mathcal S_0(X)$. We use the theorem on this whole space, including the passage from Poincar\'e series to general tests discussed at the end of Section~2 of \cite{sz}. In weight zero the Wigner distributions give the $\MM_j$ up to a fixed scalar. A fixed change of Haar normalization affects neither existence nor orthogonality. We compute the constants below for $\dd x\dd y/y^2$. It follows also that $Q$ is continuous. The maps $F\mapsto(\id_{t_j\le T}\sqrt{w_j/T}\,\MM_j(F))_j$ into $\ell^2$ are pointwise bounded and hence equicontinuous by the uniform boundedness principle on the Fr\'echet space $\mathcal S_0(X)$.

Theorem~2 of \cite{sz} concerns the cuspidal subspace, as specified in their Remark~1. We use the orthogonality of distinct cuspidal representations. Thus for a finite linear combination $g$ of the $u_j$,
\begin{equation}\label{szdiag}
 Q(g,u_i)=q_i\ip g{u_i},\qquad
 q_i=Q(u_i,u_i),
\end{equation}
and $q_i=0$ if $u_i$ is odd. For even $u_i$ we give the calculation of $q_i$ in \eqref{hhcuspweight} with our normalization of area. In particular $q_i>0$ if and only if $L(1/2,u_i)\ne0$.

\begin{theorem}\label{qvmain}
For $F,G\in\mathcal S_0(X)$,
\begin{equation}\label{qvfull}
 Q(F,G)=\sum_i q_i\ip F{u_i}\overline{\ip G{u_i}}
       +\int_0^\infty q(t)\widehat F(t)\overline{\widehat G(t)}\frac{\dd t}{2\pi},
\end{equation}
where, for $s=1/2+\ii t$,
\begin{equation}\label{qvweight}
 q(t)=\frac14|A(s)|^2
     =\frac{|\zeta(s)|^2}{4\pi}
              \left|\frac{\Gamma(s/2)^2}{\Gamma(s)}\right|^2,\qquad
 A(s)=\pi^{-s}\zeta(s)\frac{\Gamma(s/2)^2}{\Gamma(s)} .
\end{equation}
In particular, the cuspidal and continuous spectra are orthogonal for $Q$.
\end{theorem}

There are two issues in extending \eqref{szdiag} to the continuous spectrum. The first is to evaluate $Q$ on incomplete Eisenstein series. In this calculation the Kloosterman sums of square modulus contribute a main term. On taking a Mellin transform one encounters the scattering coefficient and a residue. The latter cancels the continuous term in the Kuznetsov formula. This cancellation concerns the spectrum over which we average. The continuous part of the two test functions still contributes to the variance. The second issue is orthogonality. For this we compute the mixed moment of an incomplete Eisenstein series and a Poincar\'e series of nonzero index. The pertinent Hecke symmetry only becomes apparent on collecting the terms of a given modulus in \eqref{hhdiv}.

\subsection{Incomplete Eisenstein series}
For $h\in C_c^\infty(0,\infty)$ put
\[
 P_h(z)=\sum_{\gamma\in\Gamma_\infty\backslash\Gamma} h(\Im\gamma z),
 \qquad H_h(s)=\int_0^\infty h(y)y^{-s}\frac{\dd y}y .
\]
Then $P_h$ is smooth and compactly supported on $X$. Unfolding gives $\int_X P_h\dd\mu=H_h(1)$ and $\ip{P_h}{u_i}=0$. Unless otherwise indicated we impose $H_h(1)=0$ on the seed of the zero Fourier mode $P_h$. For $s=1/2+\ii t$ we obtain
\begin{equation}\label{qvpacket}
 \widehat P_h(t)=H_h(s)+\varphi(1-s)H_h(1-s),
 \qquad \varphi(s)=\frac{\La(2s-1)}{\La(2s)}
\end{equation}
from the constant term $y^s+\varphi(s)y^{1-s}$ of $E_s$. We recall that $E_s=\varphi(s)E_{1-s}$ and $|\varphi(s)|=1$ on this line.

In the Kuznetsov formula we encounter a second integral involving Eisenstein series, namely $\nu_r(F)=\int_X F|E_r^\circ|^2\dd\mu$. Write $E_s=(3/\pi)/(s-1)+a+O(s-1)$ at $s=1$ and put $\ell(F)=\int_X Fa\dd\mu$. For fixed $F\in C_c^\infty(X)$ of mean zero, Young \cite[(5.35)--(5.37)]{young} gives
\begin{equation}\label{qvyoung}
 \nu_r(F)=2\ell(F)+O_{F,\eps}(r^{-1/6+\eps})\qquad(r\ge2).
\end{equation}
Indeed the two Eisenstein series in \cite[(5.36)]{young} have opposite residues. Their constant Laurent coefficients add to $2a(z)$ up to a scalar independent of $z$, whose integral against $F$ vanishes. The test is fixed as $r\to\infty$, and complex tests follow by linearity. The eigenvalue equation gives $\Delta a=-3/\pi$ and hence $\ell(\Delta F)=0$. For $F=P_h$ we have
\[
 \ell(P_h)=H_h(0)+(3/\pi)H_h'(1),
\]
as is seen by taking the finite part of $H_h(1-s)+\varphi(s)H_h(s)$ at $s=1$.

To unfold against $u_j^2$ it is convenient to put $U_h^*(s)=A(s)H_h(s)$ and to denote by $U_h(x)$ its inverse Mellin transform on $\Re s=2$ with kernel $x^{-s}$. The beta integral gives
\[
 U_h(x)=4\sum_{d\ge1}\int_{2\pi dxy<1}
       \frac{h(y)}{\sqrt{1-(2\pi dxy)^2}}\frac{\dd y}y .
\]
For the constant, the Mellin integral of the kernel with $v=2\pi dxy$ is $\int_0^1 v^{s-1}(1-v^2)^{-1/2}\dd v=2^{s-2}\Gamma(s/2)^2/\Gamma(s)$. In particular $U_h$ is supported in $0<x\le C_h$. Since $H_h(1)=0$, $U_h^*$ is regular at one. Moving the line to $\Re s=-1/2$ gives $U_h(x)=-2H_h(0)+O_h(x^{1/2})$ as $x\to0$, with the same bound for the error after any fixed number of logarithmic differentiations.

With $r=t_j$ we claim that
\begin{equation}\label{qvsquare}
 w_j\MM_j(P_h)=\frac{\pi}{2r}\sum_{n\ge1}\lambda_j(n^2)U_h(n/r)+O_h(r^{-1}).
\end{equation}
Indeed $|\rho_j(1)|^2/\cosh(\pi r)=2/w_j$ by the residue calculation of Section~\ref{firstmom}. On unfolding and taking the Mellin transform of $h$, the left hand side of \eqref{qvsquare} becomes
\[
 \int_{(2)} U_h^*(s)
 \frac{\cosh(\pi r)}2\,\Gamma(s/2+\ii r)\Gamma(s/2-\ii r)
 \sum_{n\ge1}\frac{\lambda_j(n^2)}{n^s}\frac{\dd s}{2\pi\ii}.
\]
Here we have used the Hecke relation $\lambda_j(k)^2=\sum_{d\mid k}\lambda_j((k/d)^2)$ and the Mellin integral of $K_{\ii r}^2$ in \eqref{rs}. The Dirichlet series is absolutely and uniformly convergent by \eqref{goodbound}. For $|\Im s|\le r^{1/4}$ Stirling's formula gives $(\pi/2)r^{s-1}(1+O((1+|s|)^4/r^2))$ for the product of the two gamma factors with $\cosh(\pi r)/2$. The terms of order $1/r$ cancel. In the complementary range this product is of polynomial growth and the rapid decay of $H_h$ suffices.

Put $Z_r=|\zeta(1+2\ii r)|^2$ and $S_h(r)=\sum_n\tau_r(n^2)U_h(n/r)$. Separating the constant term of $E_r^\circ$ before unfolding $\nu_r(P_h)$, we obtain
\[
 \nu_r(P_h)=2H_h(0)+\frac{2}{Z_r}
       \left(\frac{\pi}{2r}S_h(r)+O_h(r^{-1})\right)+O_{h,B}(r^{-B}).
\]
The square of the constant term gives $2H_h(0)$ and two rapidly decreasing Mellin transforms. For the nonconstant terms we have $|\rho_r^\circ(1)|^2/\cosh(\pi r)=4/Z_r$, and the Hecke relation for $\tau_r$ gives the sum $S_h(r)$ above. Comparing with \eqref{qvyoung} we conclude that
\begin{equation}\label{qvsub}
 \frac{S_h(r)}{r Z_r}=\frac{H_h'(1)}{\zeta(2)}+O_{h,\eps}(r^{-1/6+\eps}).
\end{equation}
In fact, subtracting $2H_h(0)$ on both sides leaves $\pi S_h(r)/(r Z_r)=6H_h'(1)/\pi+O_{h,\eps}(r^{-1/6+\eps})$, since $Z_r+Z_r^{-1}\ll_\eps r^\eps$ for $r\ge2$.

\subsection{The contribution of the square moduli}
Let $W\ge0$ be smooth of compact support in $(1,2)$ with $\int W=1$. By partial summation we may replace $\id_{t_j\le T}$ in \eqref{szcov} by $W(t_j/T)$ without changing the limit. We compute $Q(P_{h_1},P_{h_2})$, writing $U_i,H_i$ for the transforms belonging to $h_i$, $i=1,2$. The mean square of the error in \eqref{qvsquare} with respect to $W(t_j/T)/(Tw_j)$ is $\ll T^{-3}\sum_{T\le t_j\le2T} w_j^{-1}\ll_\eps T^{-1+\eps}$ by Weyl's law and \cite{hl}. Since the original second moments are bounded, Cauchy--Schwarz gives an error $o(1)$ in the variance.

Putting $b_{nm}(r)=W(|r|/T)r^{-2}U_1(n/|r|)\overline{U_2(m/|r|)}$, we are thus led to
\[
 \frac{\pi^2}{8T}\sum_{n,m\le CT}\sum_j
 \frac{2}{w_j}\lambda_j(n^2)\lambda_j(m^2)b_{nm}(t_j).
\]
Here and in the mixed moment we need only the classical level-one Kuznetsov formula \cite[Lemma~2.1]{ba}. The smoothed tests below are even, holomorphic on $|\Im r|\le2$ and rapidly decreasing there. The formula is also the case $L=1$ of \eqref{projectedbk}. In particular no projection to newforms enters the variance calculation. The inner sum with an admissible even test $b$ in place of $b_{nm}$ equals
\begin{equation}\label{qvkuz}
\begin{aligned}
 &\frac{\id_{n=m}}{\pi^2}\int_\R rb(r)\tanh(\pi r)\dd r
 -\frac1\pi\int_\R\frac{\tau_r(n^2)\tau_r(m^2)}{Z_r}b(r)\dd r\\
 &\hspace{24mm}+\sum_{c\ge1}\frac{S(n^2,m^2;c)}{c}\Phi_b(4\pi nm/c).
\end{aligned}
\end{equation}
Here $S(u,v;c)=\sum_{d\bmod c}^*\e^{2\pi\ii(ud+v\bar d)/c}$ with $\bar d$ the inverse of $d$ modulo $c$. The continuous coefficient follows from the Fourier coefficients of $E_r^\circ$ and $\dd r/(4\pi)$ on the whole line.

The functions $b_{nm}$ are smooth with $b_{nm}^{(j)}\ll_j T^{-2-j}$ uniformly in $n,m$. To use \eqref{qvkuz} we replace them by
\[
 \widetilde b_{nm}=q_{10}\big(\eta*(b_{nm}/q_{10})\big),
\]
using $q_{10}$ of \eqref{evenh}. Take an even polynomial times a Gaussian for $\eta$, with integral one and moments of orders $1$ through $20$ zero. This follows by multiplying the Fourier transform of a Gaussian by the Taylor polynomial of its reciprocal. The new test has the required zeros. It has the same derivative bounds on $|\Im r|\le 5/2$, by differentiating $b_{nm}/q_{10}$ under the integral, and Gaussian tails outside $T/2\le|\Re r|\le3T$. On the real axis the change is $O(T^{-23})$ by Taylor's theorem. Thus the spectral sum and the first two terms in \eqref{qvkuz} change by $o(1)$ after summation, by \eqref{goodbound}, the Weyl bound and $w_j^{-1}\ll_\eps(1+t_j)^\eps$. In the Kloosterman sum we retain $\widetilde b_{nm}$.

The diagonal is $(4T)^{-1}\int_0^\infty W(r/T)\tanh(\pi r)\,r^{-1}\sum_n U_1(n/r)\overline{U_2(n/r)}\dd r$. Since the $U_i$ extend continuously to zero and vanish for large arguments, the Riemann sums converge uniformly for $T\le r\le 2T$. The limit is
\begin{equation}\label{qvdiag}
 \frac14\int_0^\infty U_1(x)\overline{U_2(x)}\dd x.
\end{equation}
The second term of \eqref{qvkuz} contributes
\begin{equation}\label{qvpole}
 -\frac{\pi}{4T}\int_0^\infty W(r/T)
       \frac{S_1(r)\overline{S_2(r)}}{r^2 Z_r}\dd r
 \ \longrightarrow\
 -\frac{\pi}{4\zeta(2)}H_1'(1)\overline{H_2'(1)} .
\end{equation}
This uses \eqref{qvsub} and $T^{-1}\int_0^\infty W(r/T)Z_r\dd r\to\zeta(2)$. For the latter, truncate $\zeta(1+2\ii r)$ at $T^2$ with error $O(T^{-1})$ by Euler summation on this interval. The off-diagonal terms in the normalized mean square are $O(T^{-1}\log^2 T)$ by summing $1/(mn|\log(m/n)|)$ for $1\le m<n\le T^2$.

We turn to the Kloosterman sums. Put $x=4\pi nm/c$. For $x\le T^{199/100}$ the argument of \eqref{twphi}, which uses only the bounds in the strip, the prescribed zeros and the derivative estimates above, gives $\Phi_{\widetilde b_{nm}}(x)\ll_B T^{-B}\min(1,x^3)$ for every $B$. The trivial bound $|S|\le c$ suffices here. We are left with $c\ll T^{1/100}$ and $x\ll T^2$. In this range
\begin{equation}\label{qvfresnel}
 \Phi_{\widetilde b_{nm}}(x)=
 \frac8{\pi^2}\sqrt{\frac{\pi}{2x}}
 \int_0^\infty rb_{nm}(r)
 \cos\left(x+\frac\pi4-\frac{2r^2}{x}\right)\dd r+O(T^{-3}).
\end{equation}
Indeed the cosine representation in the proof of \eqref{twphi} integrates $\cos(x\cosh u)$ against the cosine transform at $2u$ of $r\widetilde b_{nm}(r)\tanh(\pi r)$ on the positive axis, with factor $8/\pi^2$. This transform is $O_B((1+T|u|)^{-B})$. On $0\le u\le1$ replacing $\cosh u$ by $1+u^2/2$ costs $O(xT^{-5})$, and both tails are rapidly small. In the quadratic integral insert $\e^{-\delta u^2}$, interchange integrals and let $\delta\downarrow0$. The Gaussian integral is bounded by $O(x^{-1/2})$ uniformly in $r$ and gives the displayed Fresnel factor. We may now undo the smoothing and replace $\tanh(\pi r)$ by one. The total error from \eqref{qvfresnel} is $O(T^{-1}T^2 T^{1/100}T^{-3})$.

For the two exponentials in the cosine put $X_1=n/T$, $X_2=m/T$ and use
\[
 B_c^\pm(X_1,X_2)=\frac1{\sqrt{X_1X_2}}\int_1^2 W(v)
 U_1(X_1/v)\overline{U_2(X_2/v)}
 \exp\left(\mp\frac{\ii cv^2}{2\pi X_1X_2}\right)\frac{\dd v}v .
\]
Extended by zero, the $B_c^\pm$ are smooth of fixed compact support, with every Schwartz seminorm $O_B(c^{-B})$ for all $B$. Indeed repeated integration by parts in $v$ gains arbitrary powers of $X_1X_2/c$. The logarithmic derivatives of $U_i$ are bounded, so these powers also absorb the losses from fixed derivatives in $X_1,X_2$. We may thus restore the range $c/(X_1X_2)\ge4\pi T^{1/100}$ with error $O_A(T^{-A})$ for every $A$. On the restored part the same argument gains $O_M(T^{-M/100})$ by using $M$ additional integrations. This estimate is available together with any fixed negative power of $c$.

Including $\pi^2/(8T)$ gives weights $\e^{\pm\ii\pi/4}B_c^\pm(n/T,m/T)/(2\sqrt{8c}\,T^2)$ times the periodic factors $S(n^2,m^2;c)\e^{\pm 4\pi\ii nm/c}$. Poisson summation in residue classes replaces each periodic factor by its complete average and $T^{-2}$ times the lattice sum by an integral. The error is $O_A(T^{-A})$ for any $A$. Indeed the nonzero dual frequencies have size $T|\mathbf k|/c$ for $\mathbf k\in\Z^2\setminus\{0\}$, and the Fourier transforms are $O_{B,D}(c^{-B}(1+T|\mathbf k|/c)^{-D})$. The normalized complete sums are bounded by $c$.

It is at this point that the restriction to square indices enters. For either sign the complete average is
\[
 \frac1{c^2}\sum_{a,b\bmod c}S(a^2,b^2;c)\e^{\pm 4\pi\ii ab/c}
 =\frac1c\sum_{v\bmod c}c_c(v^2)
 =\sum_{d\mid c}\ar(c/d)\#\{v\bmod d:d\mid v^2\},
\]
where $c_c$ denotes the Ramanujan sum and $\ar$ the M\"obius function. The first equality completes the square $d(a\pm\bar d b)^2$ for a unit $d$. The last expression is multiplicative. At $p^e$ it is $p^{\lfloor e/2\rfloor}-p^{\lfloor(e-1)/2\rfloor}$. Thus only $c=k^2$ survives and its average is Euler's totient $\phi(k)$.

On putting $X_1=vx$, $X_2=vy$ and using $\int W=1$, we obtain for the Kloosterman term in the limit
\begin{equation}\label{qvgeom}
 \frac1{\sqrt8}\sum_{k\ge1}\frac{\phi(k)}k
 \int_0^\infty\!\!\int_0^\infty U_1(x)\overline{U_2(y)}
 \cos\left(\frac\pi4-\frac{k^2}{2\pi xy}\right)\frac{\dd x\dd y}{\sqrt{xy}} .
\end{equation}

\subsection{The scattering coefficient}
For a meromorphic function $D$ write $D^\#(s)=\overline{D(\bar s)}$. Put
\[
 B(z)=\tfrac12(2\pi)^{z/2}\Gamma(z/2)
                  \cos\big(\pi(1-z)/4\big),\qquad s=(1+z)/2 .
\]
For $1<b<2$ we may write \eqref{qvgeom} as
\begin{equation}\label{qvshift}
 \frac1{\sqrt8}\int_{(b)}
 \frac{\zeta(z)}{\zeta(1+z)}B(z)U_1^*(s)(U_2^*)^\#(s)\frac{\dd z}{2\pi\ii}.
\end{equation}
To see this, regard the double integral in \eqref{qvgeom} as a function of a positive real $k$. It is bounded at zero and decreases rapidly at infinity by integration by parts in $x$ with $x\partial_x$. Its Mellin transform is computed first on $0<\Re z<1$ by setting $v=k^2/(2\pi xy)$. The integral of $v^{z/2-1}\cos(\pi/4-v)$ over any truncated interval is bounded for fixed $z$ by integration by parts above one. Dominated convergence thus gives $B(z)U_1^*(s)(U_2^*)^\#(s)$. The majorant after this substitution is a constant times $|U_1(x)U_2(y)|(xy)^{(\Re z-1)/2}$, integrable on the positive quadrant. Continuing to $\Re z>0$ and inverting on $\Re z=b$, we obtain \eqref{qvshift} from $\sum_k\phi(k)k^{-1-z}=\zeta(z)/\zeta(1+z)$.

We move the line to $\Re z=0$. The only pole crossed is at $z=1$, where $B(1)=\pi/\sqrt2$ and $U_i^*(1)=H_i'(1)$. Its residue is
\[
 \frac{\pi}{4\zeta(2)}H_1'(1)\overline{H_2'(1)} .
\]
This is precisely the negative of \eqref{qvpole}. At $z=0$ the zero of $1/\zeta(1+z)$ cancels the pole of $B$. The displacement of the contour is justified by Stirling's formula, the rapid decay of the $H_i$ and the classical bound for $1/\zeta(1+z)$ on $\Re z\ge0$ at large height.

To identify the integral on the new line we make the change $z=2s-1$ and use the identity
\[
 \frac1{\sqrt2}B(2s-1)\frac{\zeta(2s-1)}{\zeta(2s)}A(s)
       =\frac14\varphi(s)A(1-s).
\]
Indeed the functional equation $\La(s)=\La(1-s)$ and the duplication and reflection formulae give
\[
 \frac{A(1-s)}{A(s)}
 =\pi^{s-1/2}\frac{\Gamma((1-s)/2)\Gamma(s)}
                       {\Gamma(s/2)\Gamma(1-s)}
 =\frac{2^s\pi^{s-1/2}\Gamma(s)\sin(\pi s/2)}{\sqrt\pi}.
\]
Adding Mellin Plancherel for \eqref{qvdiag} to the shifted integral in \eqref{qvshift} gives, with $s=1/2+\ii t$,
\[
 \frac14\int_\R |A(s)|^2H_1(s)
 \left(\overline{H_2(s)}+\varphi(s)\overline{H_2(1-s)}\right)\frac{\dd t}{2\pi}.
\]
At $t>0$ write $H_i^\pm=H_i(1/2\pm\ii t)$. Since $\varphi(1-s)=\overline{\varphi(s)}$, the sum of the two integrands at $t$ and $-t$, apart from $|A(s)|^2/4$, is
\[
 (H_1^++\overline{\varphi(s)}H_1^-)
 \overline{(H_2^++\overline{\varphi(s)}H_2^-)}.
\]
This gives \eqref{qvfull} for incomplete Eisenstein series with measure $\dd t/(2\pi)$ on $t>0$.

\subsection{The variance of a cusp form}
The expression \eqref{qvweight} has a useful counterpart in the discrete spectrum. For an even $u_i$ put $s_i=1/2+\ii t_i$. In the normalization of \eqref{szcov} we have
\begin{equation}\label{hhcuspweight}
 q_i=\frac{L(1/2,u_i)}{4\pi}
           \left|\frac{\Gamma(s_i/2)^2}{\Gamma(s_i)}\right|^2 .
\end{equation}
We include the calculation to fix the constant. As above, $\int_0^\infty W(r)\dd r=1$, the $u_j$ have norm one for hyperbolic area and the sum extends over both parities. The weight $w_j$ belongs to the form over which we average.

Put $D_j(w)=L(w,u_i\times\sym^2 u_j)$ and
$\Gamma_\R(w)=\pi^{-w/2}\Gamma(w/2)$. Watson's formula \cite[Theorem~3]{watson} for three unit vectors with respect to $\dd\mu$ gives
\[
 |\MM_j(u_i)|^2=
 \frac{\La(1/2,u_i)\La(1/2,u_i\times\sym^2 u_j)}
 {8\La(1,\sym^2 u_i)\La(1,\sym^2 u_j)^2}.
\]
Here $\La$ includes all real gamma factors. The adjoint gamma factor at one is $1/\cosh(\pi t_j)$. At $r=t_j$ the four varying gamma factors in the numerator have product
\[
 \pi^{-1}\prod_{\pm}\big|\Gamma(1/4+\ii(r\pm t_i/2))\big|^2
 =\frac{4\pi}{r}\e^{-2\pi r}(1+O_i(r^{-1})).
\]
The four fixed factors give $\pi^{-1}|\Gamma(s_i/2)|^4$. Thus
\[
 w_j|\MM_j(u_i)|^2=
 \frac{L(1/2,u_i)\cosh(\pi t_i)|\Gamma(s_i/2)|^4}{8w_i}
 \frac{D_j(1/2)}{t_j w_j}(1+O_i(t_j^{-1})).
\]
If $L(1/2,u_i)=0$, all the periods vanish. Otherwise the relative error contributes $o(1)$ to \eqref{szcov}, since the normalized second moment is bounded. Recalling that $|\Gamma(s_i)|^2=\pi/\cosh(\pi t_i)$, we see that \eqref{hhcuspweight} reduces to the first moment
\begin{equation}\label{hhcuspmoment}
 \frac1T\sum_j\frac{W(t_j/T)}{t_j w_j}D_j(1/2)
             =\frac{2w_i}{\pi^2}+o(1).
\end{equation}

\subsubsection*{The approximate functional equation}
For $\Re w$ sufficiently large the Rankin--Selberg expansion is
\[
 D_j(w)=\sum_{m,n\ge1}\frac{\lambda_i(m)A_j(m,n)}{(mn^2)^w},
 \qquad
 A_j(m,n)=\sum_{d\mid(m,n)}\ar(d) a_j(m/d)a_j(n/d),
\]
where $a_j(v)=\sum_{a^2 l=v}\lambda_j(l^2)$. Indeed $\sum_v a_j(v)v^{-w}=L(w,\sym^2 u_j)$. At a prime, let $X$ be the three parameters of $\sym^2 u_j$. They have product one and $X^{-1}=X$ as multisets. In the Cauchy expansion of the local product, the partition $(h+k,k)$ gives $\lambda_i(p^h)$ on $\mathrm{GL}_2$ and $a_j(p^h)a_j(p^k)-a_j(p^{h-1})a_j(p^{k-1})$ on $\mathrm{GL}_3$, by the Weyl character formula. An index $-1$ gives zero. This proves the expansion.

The completed convolution is entire by $\mathrm{GL}_2\times\mathrm{GL}_3$ Rankin--Selberg theory and the symmetric square lift \cite{gj}. It is self-dual with sign $+1$ since every finite place is unramified and the six characters at infinity are even. Put
\[
 \gamma_r(w)=\prod_{\pm}\prod_{\beta=0,\pm2r}
            \Gamma_\R(w\pm\ii t_i+\ii\beta),\qquad
 V_r(Y)=\int_{(2)}\e^{z^2}
  \frac{\gamma_r(1/2+z)}{\gamma_r(1/2)}Y^{-z}\frac{\dd z}{2\pi\ii z}.
\]
In the integral defining $V_r$ we insert $D_j(1/2+z)$, take $r=t_j$ and $Y=1$, and move the line to $\Re z=-2$. Applying the functional equation to the integral on the new line and expanding on the original line, we obtain
\[
 D_j(1/2)=2\sum_{d,a,b,l,k\ge1}
 \frac{\ar(d)\lambda_i(da^2l)}{\sqrt Y}
 \lambda_j(l^2)\lambda_j(k^2)V_{t_j}(Y),
 \qquad Y=d^3 a^2 b^4 l k^2 .
\]
For $r\asymp T$ we have
\[
 (r\partial_r)^h(Y\partial_Y)^m V_r(Y)
           \ll_{i,h,m,B}(1+Y/T^2)^{-B}.
\]
For $Y\ge T^2$ shift to a large positive real part. For $Y<T^2$ shift to $-1/8$, crossing only the residue one. Differentiated Stirling on $|\Im z|\le T^{1/4}$ gives $T^{2\Re z}$ times a polynomial in $1+|z|$, and the Gaussian absorbs the remainder. Thus a smooth cutoff at $Y\le 2T^{2+1/200}$, equal to one up to $T^{2+1/200}$, costs $O_A(T^{-A})$ for every $A$ by \eqref{goodbound} and the Weyl bound.

The factor two in the approximate functional equation gives, together with $1/w_j$, precisely the weight in \eqref{qvkuz}. We apply that formula at $l^2,k^2$ with $b_Y(r)=W(|r|/T)V_{|r|}(Y)/|r|$. Since $\partial_r^h b_Y\ll_h T^{-1-h}$, the smoothing used in \eqref{qvkuz} gives an error $O_A(T^{-A})$ on the real line on taking sufficiently many vanishing moments. With the above truncation the sums have at most polynomial growth. We may therefore remove the smoothing in the spectral sum, the diagonal and the Eisenstein integral.

\subsubsection*{The diagonal and the Eisenstein integral}
There is a substantial simplification on the diagonal. For $l=k$ we have $Y=(dl)^3a^2b^4$. Fixing $dl=v$ leaves the factor $\lambda_i(va^2)$ unchanged, while $\sum_{d\mid v}\ar(d)$ vanishes unless $v=1$. Removing the truncation, we obtain
\[
 \frac{2}{\pi^2 T}\int_0^\infty W(r/T)\tanh(\pi r)
       \sum_{a,b\ge1}\frac{\lambda_i(a^2)}{ab^2}V_r(a^2b^4)\dd r+o(1).
\]
Inside the defining Mellin integral the Dirichlet series is
\[
 \zeta(2+4z)\sum_{a\ge1}\frac{\lambda_i(a^2)}{a^{1+2z}}
       =L(1+2z,\sym^2 u_i).
\]
Moving the line to $-1/8$ shows that the sum is $w_i+O_i(T^{-1/4})$. This gives $2w_i/\pi^2$.

In the Eisenstein integral, replacing $\lambda_j$ by $\tau_r$ gives the local parameters $p^{2\ii r},1,p^{-2\ii r}$. The convolution with $u_i$ is consequently
\[
 D_r^{\rm e}(w)=L(w,u_i)L(w+2\ii r,u_i)L(w-2\ii r,u_i).
\]
The gamma product is $\gamma_r$ and the sign is again $+1$. Thus removing the cutoff and recombining the series gives $D_r^{\rm e}(1/2)/2$. The term in \eqref{hhcuspmoment} is
\[
 -\frac{L(1/2,u_i)}{\pi T}
       \int_0^\infty\frac{W(r/T)}{r Z_r}|L(1/2+2\ii r,u_i)|^2\dd r+o(1).
\]
A crude mean square estimate suffices to show that this is $o(1)$. We apply the Gaussian contour argument to $L(1/2+2\ii r,u_i)$. Its two sums have phases $n^{\pm 2\ii r}$, coefficients $\lambda_i(n)n^{-1/2}$ and smooth weights of bounded total variation in $n$ with rapid decay for $n/T$ large. In fact the two gamma ratios on $\Re z=\sigma$ now give $T^\sigma$ up to powers of $1+|z|$. Shifting to $-1/8$ or $2$ bounds the logarithmic derivative of either weight by $O_i(\min((n/T)^{1/8},(T/n)^2))$. The dual sum has an extra factor of modulus one. On truncating at $N=T^{6/5}$ with error $O_A(T^{-A})$ and summing by parts, we are reduced to a maximal mean square. For any coefficients $c_n$,
\[
 \int_T^{2T}\max_{M\le N}\left|\sum_{n\le M}c_n n^{2\ii r}\right|^2\dd r
 \ll (T+N\log(2N))\log^2(2N)\sum_{n\le N}|c_n|^2 .
\]
Indeed the bound without the maximum or the factor $\log^2(2N)$ follows on every block by expanding the square and using $|\log(m/n)|^{-1}\le N/|m-n|$ for $m\ne n$. We decompose $[1,M]$ into dyadic intervals, at most one of each length. Cauchy--Schwarz followed by summation over all intervals of a given length gives the asserted bound. By \eqref{goodbound} the resulting mean square for the $L$-function is $O_{i,\eps}(N^{1+2\vartheta+\eps})$ with $\vartheta=7/64$. This suffices since $Z_r^{-1}\ll_\eps T^\eps$.

\subsubsection*{The off-diagonal sum}
The essential feature of the off-diagonal sum is the disparity between $l$ and $k$. Put $x=4\pi lk/c$. By \eqref{twphi} we may insert a smooth cutoff which vanishes for $x\le T^{2-1/100}/2$ and is one for $x\ge T^{2-1/100}$, with error $O_A(T^{-A})$. Comparing this lower bound on $lk/c$ with the upper bound $Y\ll T^{2+1/200}$, we find
\[
 d^3 a^2 b^4 kc\ll T^{3/200},\qquad l\gg T^{2-1/40}.
\]
This leaves a long sum of Fourier coefficients of the fixed cusp form $u_i$. To exploit it we separate the oscillation $\e^{\pm\ii x}$ in the exact cosine representation of $\Phi_{\widetilde b_Y}(x)$ used for \eqref{qvfresnel}. The remaining amplitude on $l\asymp L$ has $h$-th logarithmic derivative in $l$ bounded by $O_h(T^{h/200})$. To verify this, the cosine transform of $r\widetilde b_Y(r)\tanh(\pi r)$ is $O_B(T(1+T|u|)^{-B})$, also after any fixed number of $Y\partial_Y$ derivatives. The part $u>1$ may be discarded before differentiation with pointwise error $O_A(T^{-A})$. Each derivative hitting $\exp(\pm\ii x(\cosh u-1))$ costs at most a factor $O(1+xu^2)$. Integration against the transform gives the bound since $x\ll T^{2+1/200}$. Both smooth cutoffs satisfy the same bounds.

The factors $S(l^2,k^2;c)\e^{\pm\ii x}/c$ are periodic in $l$ modulo $c$ and bounded by one. Expand them in finite Fourier series. Write $Q=da^2$ and use
\[
 \lambda_i(Ql)=\sum_{g\mid(Q,l)}\ar(g)\lambda_i(Q/g)\lambda_i(l/g).
\]
After a smooth dyadic partition and $l=gn$ we must estimate
\[
 \sum_n\lambda_i(n)\e^{2\pi\ii hn/c'}B(n/M),
 \quad c'\mid c,\quad (h,c')=1,\quad M=L/g\gg T^{2-1/25}.
\]
The weight has fixed compact support in $(0,\infty)$ and $\|B^{(j)}\|_\infty\ll_j T^{j/200}$. Here $l^{-1/2}$ was absorbed by factoring out $L^{-1/2}$.

The additive twist $D(w)=\sum_n\lambda_i(n)\e^{2\pi\ii hn/c'}n^{-w}$ is entire and
\[
 |D(-A+\ii v)|\ll_{i,A}\big(c'(1+|v|)\big)^{1+2A}
 \qquad(A\ge1).
\]
Indeed take the Mellin transforms of $u_i(h/c'+\ii y)$ and $y\partial_x u_i(h/c'+\ii y)$ against $y^{w-1/2}\dd y/y$. They give the cosine and sine series multiplied by nonzero constants times $\pi^{-w}\Gamma((w+\delta\pm\ii t_i)/2)$, where the two signs denote a product and $\delta=0,1$ respectively. A matrix with first column $(h,c')^{\rm t}$ and lower right entry $\bar h$ carries the line at $-\bar h/c'$ to the given line, interchanging $y$ and $1/(c'^2y)$ and reversing the horizontal unit vector. The Mellin integrals are entire by cusp decay at both ends. The change of variables gives the factor $(c')^{1-2w}$ and the dual integrals at $1-w$, with a minus sign for the derivative. Stirling and absolute convergence on the dual line prove the bound. Polynomial growth between the lines follows by the Phragm\'en--Lindel\"of principle.

Mellin inversion and a shift to $-A$ now bound the last sum by
\[
 \ll_{A,i} M^{-A}(c')^{1+2A} T^{(2A+4)/200}
\]
for positive integers $A$, on integrating by parts $2A+4$ times. Since $c'\ll T^{3/200}$ and $M\gg T^{2-1/25}$, the saving is an arbitrary power of $T$, more than sufficient for the remaining sums. This proves \eqref{hhcuspmoment} and hence \eqref{hhcuspweight}.

\subsection{The mixed moment}
It remains to pair $P_g$, $H_g(1)=0$, with a cusp form. For this purpose we first calculate $Q(P_g,P^{(m)}_h)$, where $P^{(m)}_h$ is the Poincar\'e series with seed $h(y)\e^{2\pi\ii mx}$ of fixed index $m>0$. Here $h\in C_c^\infty(0,\infty)$ is arbitrary. The integral of $P^{(m)}_h$ vanishes by the $x$-integration alone. In place of the second square in \eqref{qvkuz} we shall have a shifted product. As a result the diagonal disappears. We follow the treatment of shifted products in Sarnak and Zhao \cite[Section~2]{sz}.

Set $r=t_j$ and
\[
 I_{l,l'}(r)=\int_0^\infty h(y)K_{\ii r}(2\pi ly)K_{\ii r}(2\pi l'y)\frac{\dd y}y
 \qquad(l,l'>0).
\]
Unfolding gives
\[
 w_j\MM_j(P^{(m)}_h)=
 4\cosh(\pi r)\sum_{l\ge1}\lambda_j(l)\lambda_j(l+m)I_{l,l+m}(r)
 +2\epsilon_j\cosh(\pi r)\sum_{l=1}^{m-1}\lambda_j(l)\lambda_j(m-l)I_{l,m-l}(r),
\]
Here $\epsilon_j$ is the reflection sign. To see the two multiplicities, write the square as $u_j\overline{u_j}$ and pair the indices $a$ and $a+m$. The ranges $a\ge1$ and $a\le-m-1$ give equal sums. In $-m<a<0$ the signs are opposite and $\rho_j(-l)=\epsilon_j\rho_j(l)$. The two endpoints vanish by cuspidality.

For $0<u<1$ put $L^2=(1-u)l^2+u(l')^2$, $\alpha=\log(ll'/L^2)$, and $\dd\omega=\dd u/(u(1-u))$. For $\Re s>0$ we use
\[
 \int_0^\infty K_{\ii r}(2\pi ly)K_{\ii r}(2\pi l'y)y^{s-1}\dd y
 =\frac{\Gamma(s/2+\ii r)\Gamma(s/2-\ii r)}{8\pi^s}
       \int_0^1\e^{\ii r\alpha}
       \left(\frac{\sqrt{u(1-u)}}L\right)^s\dd\omega.
\]
Indeed use $2K_\nu(2x)=x^\nu\int_0^\infty \exp(-v-x^2/v)v^{-\nu-1}\dd v$ twice with $\nu=\ii r$. Write the two variables as $wu,w(1-u)$. Integration in $y$ gives $\tfrac12\Gamma(s/2+\nu)(wu(1-u)/(\pi^2 L^2))^{s/2+\nu}$ and the remaining $w$ integral gives $\Gamma(s/2-\nu)$.

Insert $H_h(s)$ and expand the gamma factors as in \eqref{qvsquare}. With
\[
 B_{l,l'}(r)=\int_0^1\e^{\ii r\alpha}
       h\left(\frac{r\sqrt{u(1-u)}}{\pi L}\right)\dd\omega
\]
the result for $l'=l+m$ and $T\le r\le 2T$ is
\[
 4\cosh(\pi r) I_{l,l'}(r)=\frac{\pi}{2r}B_{l,l'}(r)
                      +O_{h,m,\sigma}\big(T^{-3}(T/l)^\sigma\big).
\]
Use $\sigma=1$ for $l\le CT$ and $\sigma=3$ otherwise. The same formula with $\sigma=1$ holds for each fixed positive pair. On the support of the integrand $u(1-u)\asymp_{h,m}(l/T)^2$, a set of bounded $\omega$-measure. Thus $B_{l,l+m}=O(1)$ and it vanishes for $l>CT$. This gives $O(T^{-1})$ for the finite sum. By \eqref{goodbound} the summed Stirling error from the two tails is $O_\eps(T^{-2+2\vartheta+\eps})$ with $\vartheta=7/64$.

The Hecke identity $\lambda_j(l)\lambda_j(l+m)=\sum_{d\mid(l,m)}\lambda_j(l(l+m)/d^2)$ now gives
\begin{equation}\label{hhshift}
 w_j\MM_j(P^{(m)}_h)=\frac{\pi}{2r}\sum_{d\mid m}\sum_{k\ge1}
   \lambda_j(k(k+a))B_{dk,dk+m}(r)+O(T^{-1}),\qquad a=m/d.
\end{equation}

\subsubsection*{The short sums}
For small $k$ the phase $r\alpha$ varies too rapidly with $r$ to allow a uniform expansion on the whole interval $[T,2T]$. We first dispose of this range in mean square. Fix $\delta=1/1000$ and choose a smooth function $\omega_0$ on the positive axis, zero on $(0,1]$ and one on $[2,\infty)$. We claim that the insertion of $\omega_T(k)=\omega_0(k/T^{1-\delta})$ in \eqref{hhshift} introduces an error tending to zero in the norm
\[
 \|R\|_{T}^2=\frac1T\sum_{T\le t_j\le 2T}\frac{|R_j|^2}{w_j}.
\]
To prove this, take $k\asymp K\le 2T^{1-\delta}$. On $T\le r\le2T$ we have
$|\partial_r^b B_{dk,dk+m}(r)|\ll_b K^{-b}$ since $|\alpha|\ll_m K^{-1}$. We divide $[T,2T]$ into intervals of length $K$, allowing a shorter last interval. On each we expand $(T/r)B_{dk,dk+m}(r)$ in a Fourier series in $(r-r_0)/K$ after multiplying by a smooth cutoff supported on a doubled interval. The coefficients are $O_A((1+|\nu|)^{-A})$ uniformly in $k$, by integration by parts. The bounds hold on the doubled interval as well.

Jutila's spectral large sieve \cite[Theorem~1.1]{jut} gives
\[
 \sum_{r_0\le t_j\le r_0+K}\frac1{w_j}
 \left|\sum_{n\le N}a_n\lambda_j(n)\right|^2
 \ll_\eps (TK+N)(TN)^\eps\sum_{n\le N}|a_n|^2 .
\]
For each $d\mid m$ and $k\asymp K$ the indices $k(k+a)$ are distinct, so $N\ll_m K^2$ and the sum of the squared coefficients at frequency $\nu$ is $\ll_A K(1+|\nu|)^{-2A}$. On one interval Minkowski's inequality in the weighted $\ell^2$ norm gives a bound $\ll_\eps T^{-3/2+\eps}((TK+K^2)K)^{1/2}$ after summing in $\nu$. Here $T^{-1}$ comes from \eqref{hhshift} and $T^{-1/2}$ from the norm. The intervals are disjoint before enlarging them for the Fourier expansion. Summing their squared bounds gives
\[
 \ll_\eps T^{-3+\eps}(T/K)(TK+K^2)K\ll_\eps T^\eps K/T
\]
for the squared norm of the block. The sum of the norms is $\ll_\eps T^{-\delta/2+\eps}$ by a geometric progression. We take $\eps<\delta/2$.

Write $K_0=k+a/2$ and $Z=dK_0/r$. For $k\ge T^{1-\delta}$ we have $L=dK_0+O_m(1)$ and $r\alpha=m(1-2u)/Z+O_m(T/k^2)$. Replacing $L$ in the argument of $h$ costs $O(1/k)$ on the union of the two supports, of bounded $\omega$-measure. Pairing $u$ with $1-u$ gives $B_{dk,dk+m}(r)=V_{h,m}(Z)+O_{h,m}(T/k^2)$, where
\[
 V_{h,m}(Z)=\int_0^1 h\left(\frac{\sqrt{u(1-u)}}{\pi Z}\right)
          \cos\left(\frac{m(1-2u)}Z\right)\dd\omega.
\]
This transform is bounded, vanishes for large $Z$, and $(Z\partial_Z)^b V_{h,m}(Z)\ll_b(1+Z^{-1})^b$. By \eqref{goodbound} the resulting error is
$\ll_\eps\sum_{k\ge T^{1-\delta}}k^{-2+2\vartheta+\eps}\ll_\eps T^{-(1-\delta)(1-2\vartheta)+\eps}$ in \eqref{hhshift}, uniformly in $j$. This is $o(T^{-1/2-\eps})$ for small $\eps$, so its norm tends to zero as well.

\subsubsection*{The mixed Kuznetsov formula}
We insert \eqref{qvsquare} and the preceding approximation in the smoothed sum for $Q(P_g,P^{(m)}_h)$. The error is $o(1)$ by Cauchy--Schwarz and the boundedness of the two original second moments. The indices in \eqref{qvkuz} are now $n^2$ and $k(k+a)$, and the test function is
\[
 b(r)=\frac{W(|r|/T)}{r^2}\omega_T(k)
 U_g(n/|r|)\overline{V_{h,m}(dK_0/|r|)}.
\]
The sum is over $d\mid m$ and $n,k\le CT$, with the factor $\pi^2/(8T)$. A term on the diagonal would require $n^2=k(k+a)$, or $(2k+a-2n)(2k+a+2n)=a^2$. Both factors are positive integers. Hence $k$ is bounded in terms of $m$ and $\omega_T(k)=0$ for $T$ large.

For the continuous term define
\[
 S_{h,m}(r)=\sum_{d\mid m}\sum_{k\ge1}
 \omega_T(k)\tau_r(k(k+a))V_{h,m}(dK_0/r).
\]
To evaluate it, unfold $\nu_r(P^{(m)}_h)$. The two tails from nonconstant Fourier modes have coefficient $8\cosh(\pi r)/Z_r$ in front of $\sum_l\tau_r(l)\tau_r(l+m) I_{l,l+m}(r)$. The finite sum of opposite signs is $O_\eps(T^{-1+\eps})$. Products of a constant mode with the $m$-th mode are $O_\eps(T^{-1/2+\eps})$ by $K_{\ii r}(y)\ll \e^{-\pi r/2}r^{-1/2}$ on compact positive $y$ intervals. This bound follows by inserting the series of $I_{\pm\ii r}$ in the connection formula for $K_{\ii r}$ and using Stirling. The discarded $k\le2T^{1-\delta}$ contribute $O_\eps(T^{-\delta+\eps})$ by $|\tau_r(n)|\le d(n)$. Thus the integral calculation above gives
\[
 \nu_r(P^{(m)}_h)=\frac{\pi S_{h,m}(r)}{rZ_r}+o(1),\qquad
 \frac{S_{h,m}(r)}{rZ_r}=\frac2\pi\ell(P^{(m)}_h)+o(1)
\]
uniformly for $T\le r\le 2T$, by \eqref{qvyoung}. The errors here are $O_\eps(T^{-\delta+\eps})$ for these fixed tests. In the product below one factor $Z_r$ remains. Its weighted mean tends to $\zeta(2)$ by the calculation following \eqref{qvpole}. Thus \eqref{qvsub} gives for the Eisenstein term
\[
 -\frac{\pi}{4T}\int_0^\infty W(r/T)
       \frac{S_g(r)\overline{S_{h,m}(r)}}{r^2 Z_r}\dd r
 \ \longrightarrow\ -\frac12 H_g'(1)\overline{\ell(P^{(m)}_h)} .
\]

For the Kloosterman term put $x=4\pi n\sqrt{k(k+a)}/c$ and $x_0=4\pi nK_0/c$. The behavior of $V_{h,m}$ at zero entails a slight loss in the derivative estimates. In fact $b^{(j)}\ll_j T^{-2-(1-\delta)j}$. Smoothing with the same Gaussian and vanishing moments as in \eqref{qvkuz} changes each real test by $O(T^{-2-21(1-\delta)})$, with Gaussian tails, which still gives $o(1)$ after summation. The cosine transform in the proof of \eqref{qvfresnel} is $O_B((1+T^{1-\delta}|u|)^{-B})$ by integration by parts. Its even moments are rapidly small by Fourier inversion at zero. The Taylor error through degree $J-1$ in $u^2$ is
\[
 \ll_J T^{-1+\delta}\big((1+x)/T^{2-2\delta}\big)^J
\]
up to rapidly small tails. Since $199/100-(2-2\delta)=-1/125$, we can take $J$ arbitrarily large. For $x\le1$ interpolation with the $O(T^8x^4)$ estimate in the proof of \eqref{twphi} supplies the factor $x^3$. The sum over $c$ is harmless since $\sum_{c\ge1}\min(1,(4\pi n\sqrt{k(k+a)}/c)^3)\ll_m 1+nk$. As $x\le x_0$, inserting $\omega_0(x_0/T^{199/100})$ therefore costs $O_A(T^{-A})$ for every $A$.

On the remaining range $c\ll T^{1/100}$, $n,K_0\gg T^{99/100}$, the Fresnel error is $O(xT^{-5+5\delta})$. Expanding the phase gives
\[
 x=x_0-\frac{\pi n a^2}{2cK_0}+O_m\left(\frac{n}{cK_0^3}\right),
 \qquad
 \frac{2r^2}x=\frac{cr^2}{2\pi nK_0}+O_m(T^{1/100}K_0^{-2}).
\]
Replacing $x^{-1/2}$ by $x_0^{-1/2}$ has relative error $O_m(K_0^{-2})$. The integral of $|rb(r)|$ is bounded. Consequently each transformed term changes by $O(T^{-29/10})$, which suffices for the $O(T^{2+1/100})$ triples and prefactor $O(T^{-1})$.

Put $X=n/r$, $Z=dK_0/r$ and $r=Tv$. The two exponentials $\e^{\pm\ii x_0}$ combine with the Kloosterman sum to give the periodic factors
\[
 S(n^2,k(k+a);c)\e^{\pm 2\pi\ii n(2k+a)/c}.
\]
Write $D_a^\pm(c)$ for their averages over $n,k\bmod c$. The remaining phase with the positive sign is
\[
 \Psi_{cd}(X,Z)=\frac\pi4-\frac{\pi m^2X}{2cdZ}-\frac{cd}{2\pi XZ}.
\]
For each sign the factor outside the $v$ integral is
$1/(2T\sqrt{8cnK_0})$, and the measure inside is $W(v)\dd v/v$. This follows by inserting $x_0$ in the square root of \eqref{qvfresnel}.

We apply Poisson summation in the residue classes of $n$ and $k$ modulo $c$, retaining both cutoffs. In the variables $n/T,K_0/T$, after extracting $T^{-2}$, the amplitudes have support in a fixed box with both coordinates $\gg T^{-1/100}$. Their derivatives of total order $j$ are $O_{j,m}(T^{(4j+2)/100})$, uniformly in $v$. Indeed the first derivatives of $\Psi_{cd}$ are $O_m(T^{3/100})$ there. Each further derivative introduces at most a factor $T^{1/100}$, and the bounds on $V_{h,m}$ and the two cutoffs suffice for the other factors. The shift $a/2$ only adds a phase of modulus one at a dual frequency. Every nonzero frequency has length at least $T/c\gg T^{99/100}$, and the normalized complete sums are bounded by $c$. Repeated integration by parts therefore gives a total error $O_A(T^{-A})$ for every $A$.

At frequency zero, changing $n,K_0$ to $X,Z$ gives the Jacobian $r^2/d$. Thus the density from the prefactor and $\dd v/v$ is $\dd X\dd Z\dd v/(2\sqrt{8cdXZ})$. To pass to the limit, first keep $c$ fixed. The integrable majorant is a constant times $(XZ)^{-1/2}$ on a fixed box. For large $c$ we have $|X\partial_X\Psi_{cd}|\gg_m c/(XZ)$ on that box. All logarithmic $X$ derivatives of $U_g$ and of the cutoffs are bounded, and $V_{h,m}(Z)$ is independent of $X$. Repeated integration by parts in $X$ gives $O_B(c^{-B})$ for every $B$, uniformly in $T$. This justifies summation in $c$ and passage to the limit without differentiating $V_{h,m}$ at zero.

The two complete averages are equal, as we shall see presently. Denoting their common value by $D_a(c)$, combining the two exponentials and using $\int W=1$, we arrive at
\begin{equation}\label{hhmixed}
\begin{aligned}
 Q(P_g,P^{(m)}_h)={}&-\tfrac12 H_g'(1)\overline{\ell(P^{(m)}_h)}\\
 &+\sum_{d\mid m}\sum_{c\ge1}\frac{D_{m/d}(c)}{\sqrt{8cd}}
 \int_0^\infty\!\!\int_0^\infty
 U_g(X)\overline{V_{h,m}(Z)}\cos\Psi_{cd}(X,Z)\frac{\dd X\dd Z}{\sqrt{XZ}} .
\end{aligned}
\end{equation}

The second argument of \eqref{hhmixed} generally has both a cuspidal and a continuous projection. It is the pairing with its cuspidal projection alone that we shall prove to be zero.

\subsection{Hecke symmetry of the mixed moment}
We evaluate $D_a(c)$. For a unit $r\bmod c$ and either choice of sign one has
\[
 rn^2+\bar r k(k+a)\pm n(2k+a)
       \equiv\bar r(k\pm rn)(k\pm rn+a)\pmod c .
\]
Sum first over $k$, then over $n$ and $r$. With $c_c$ the Ramanujan sum this gives
\[
 D_a(c)=\frac1c\sum_{v\bmod c}c_c(v(v+a))
       =\sum_{b\mid c}\ar(c/b)R_a(b),\qquad
 R_a(b)=\#\{v\bmod b:b\mid v(v+a)\}.
\]
The second equality follows by inserting $c_c(u)=\sum_{b\mid(c,u)}b\ar(c/b)$.

Group the terms with $cd=L$. Their arithmetic coefficient, apart from $1/\sqrt{8L}$, is
\begin{equation}\label{hhdiv}
 A_m(L)=\sum_{d\mid(m,L)}D_{m/d}(L/d)
       =\sum_{\substack{q\mid m\\q^2\mid L}}q\,\ar^2(L/q^2).
\end{equation}
To verify the second equality it suffices to work at a prime $p$. Put $e=v_p(a)$. For $0\le j\le2e$ the solutions modulo $p^j$ are exactly the multiples of $p^{\lceil j/2\rceil}$. For $j>2e$ write $v=p^e w$. Then $w$ must be $0$ or $-a/p^e$ modulo $p^{j-2e}$. These classes are distinct even at $p=2$, and each has $p^e$ lifts modulo $p^{j-e}$. Thus $R_a(p^j)$ is $p^{\lfloor j/2\rfloor}$ in the first range and $2p^e$ in the second. Taking differences gives the local polynomial
\[
 D_e^{(p)}(x)=\sum_{j\ge0}D_a(p^j)x^j
     =1+\sum_{r=1}^e(p^r-p^{r-1})x^{2r}+p^ex^{2e+1}.
\]
At a prime with $v_p(m)=e$, the local series of $A_m$ is therefore
\[
 \sum_{i=0}^e x^iD_{e-i}^{(p)}(x)
        =(1+x)\sum_{r=0}^e p^r x^{2r}.
\]
This identity follows by subtracting $x$ times the formula at $e-1$, starting with $D_0^{(p)}(x)=1+x$. The Chinese remainder theorem and the dependence on $a$ only through $v_p(a)$ give \eqref{hhdiv}.

Let $P_{m,b}$ have seed $m^{-1/2}b(my)\e^{2\pi\ii mx}$ as in Section~\ref{finite}. For $h(y)=m^{-1/2}b(my)$ we have $P_{m,b}=P^{(m)}_h$ and $V_{h,m}(mY)=m^{-1/2}V_{b,1}(Y)$. Put
\[
 \mathcal J(U,b;r)=\int_0^\infty\!\!\int_0^\infty
 U(X)\overline{V_{b,1}(Y)}
 \cos\left(\frac\pi4-\frac{r/X+\pi^2X/r}{2\pi Y}\right)
 \frac{\dd X\dd Y}{\sqrt{XY}} .
\]
Changing $Z$ to $mY$ in the geometric term of \eqref{hhmixed} and using \eqref{hhdiv} gives
\[
 \frac1{\sqrt8}\sum_{L\ge1}\frac{A_m(L)}{\sqrt L}
                   \mathcal J(U_g,b;L/m)
 =\frac1{\sqrt8}\sum_{q\mid m}\sum_{\ell\ge1}
     \frac{\ar^2(\ell)}{\sqrt\ell}\mathcal J(U_g,b;q^2\ell/m).
\]
Set $X=q^2X'/m$ in each integral on the right. Its phase now has $r=\ell$, and $U_g(X)\dd X/\sqrt X$ becomes $(q/\sqrt m)U_g(q^2X'/m)\dd X'/\sqrt{X'}$. Thus the entire sum is the geometric term at index one with $g$ replaced by
\[
 g_m(y)=\frac1{\sqrt m}\sum_{q\mid m}q\,g(my/q^2),\qquad
 U_{g_m}(X)=\frac1{\sqrt m}\sum_{q\mid m}q\,U_g(q^2X/m).
\]
The last identity follows by substitution in the integral for $U_g$.

To check the continuous term, set $\tau_s[m]=m^{-1/2}\sum_{q\mid m}q(m/q^2)^s$. Then $H_{g_m}(s)=\tau_s[m]H_g(s)$, $\tau_{1-s}[m]=\tau_s[m]$ and $\tau_{1/2+\ii t}[m]=\tau_t(m)$. Formula \eqref{qvpacket} gives $P_{g_m}=T_mP_g$ by Plancherel. Also $P_{m,b}=T_mP_{1,b}$. Indeed unfolding against a cusp form or $E_t^\circ$ and changing $y$ to $my$ replaces the first Fourier coefficient by the $m$-th and leaves the Bessel integral unchanged. Both series have zero mean.

As $H_g(1)=0$, we have $H_{g_m}'(1)=\tau_1[m]H_g'(1)$. For compact $F$ of integral zero, the finite part at one of $\int_X(T_mF)E_s\dd\mu=\tau_s[m]\int_X FE_s\dd\mu$ gives $\ell(T_mF)=\tau_1[m]\ell(F)$. The derivative of $\tau_s[m]$ multiplies a zero residue here. Thus the subtraction $-\tfrac12H_g'(1)\overline{\ell(P_{m,b})}$ equals $-\tfrac12H_{g_m}'(1)\overline{\ell(P_{1,b})}$. Together with the geometric calculation this proves
\[
 Q(P_g,T_mP_{1,b})=Q(T_mP_g,P_{1,b}).
\]
The relation $T_nT_m=\sum_{d\mid(n,m)}T_{nm/d^2}$ now gives
\[
 Q(P_g,T_nT_mP_{1,b})=Q(T_nT_mP_g,P_{1,b})
                    =Q(T_nP_g,T_mP_{1,b}).
\]
Since $P_g$ and all the $u_j^2$ are even, reflection gives the same identity for the negative indices. We conclude that
\begin{equation}\label{qvsymm}
 Q(P_g,T_nF)=Q(T_nP_g,F)\qquad(F\in\mathcal S_0(X)).
\end{equation}

For the extension in \eqref{qvsymm}, the nonzero Poincar\'e modes span a dense subspace of $\mathcal S_0(X)$. Indeed extend a continuous linear functional vanishing on this span to the full Schwartz space. Lift it to a $\Gamma$-invariant distribution on $\HH$ by periodizing compact tests. Choose $\eta\in C_c^\infty(\R)$ with $\sum_{j\in\Z}\eta(x+j)=1$. The periodization of $\eta(x)h(y)\e^{2\pi\ii mx}$ is precisely $P^{(m)}_h$, for either sign of $m$. Thus all nonconstant horizontal Fourier coefficients of the lift vanish as distributions in $y$. On the cylinder the Fourier series of each compact smooth test converges in the compactly supported smooth topology. The lift is therefore invariant under every horizontal translation. Conjugation by $z\mapsto-1/z$ gives invariance under the opposite unipotent subgroup. These two groups generate $\mathrm{PSL}_2(\R)$, so the lift is a multiple of hyperbolic area. A partition of unity gives the same conclusion on compact tests on $X$, and cutoff in the cusp extends it to Schwartz functions. This proves density. Each fixed $T_n$ preserves the Schwartz topology continuously, since it is a finite sum of pullbacks by isometries which scale the height in the cusp by fixed factors. Continuity of $Q$ completes the extension.

\subsubsection*{Orthogonality}
We may now separate the cuspidal spectrum from the continuous spectrum using a single Hecke operator. By positivity of $Q$ and the calculation for incomplete Eisenstein series,
\[
 |Q(P_g,u_i)|^2\le q_i\int_0^\infty q(t)|\widehat P_g(t)|^2\frac{\dd t}{2\pi}.
\]
The weight $q(t)$ is bounded. Indeed \eqref{qvweight}, Stirling and convexity for $\zeta$ give $q(t)\ll_\eps(1+|t|)^{-1/2+\eps}$. Thus $Q(P_g,u_i)$ is a bounded functional of $\widehat P_g$ for the ordinary $L^2$ norm.

The transforms $\widehat P_g$ are dense in $L^2(t>0)$. To see this put $g(y)=y^{1/2}\eta(\log y)$, so $H_g(1/2+\ii t)$ is the Fourier transform of $\eta$ with kernel $\e^{-\ii tu}$. The condition $H_g(1)=0$ says $\int_\R\eta(u)\e^{-u/2}\dd u=0$. Compact smooth functions with this constraint are dense in the Schwartz space on $\R$. To correct the integral of a compact smooth test, subtract that integral times $\e^{-R/2}\chi(u+R)$, where $\chi$ is a fixed compact smooth function of weighted integral one. The correction tends to zero in all Schwartz seminorms. Compact smooth functions themselves are dense by cutoff. Thus $H_g(1/2+\ii t)$ ranges over a dense subspace of $L^2(\R)$. Approximate any function on the positive axis extended by zero to the negative axis. The reflected term in \eqref{qvpacket} tends to zero on the positive axis by $|\varphi|=1$, proving the assertion.

Fix one prime $p$. Applying \eqref{qvsymm} to $F=u_i$ shows that the functional vanishes on
\[
 \big(2\cos(t\log p)-\lambda_i(p)\big)\widehat P_g(t).
\]
The multiplier in parentheses vanishes on a set of measure zero. Multiplication by this bounded real function is self-adjoint on $L^2(t>0)$ with trivial kernel. Its range is dense, and the images of the dense set of transforms $\widehat P_g$ are dense in this range. By continuity the functional vanishes identically. This proves $Q(P_g,u_i)=0$ for all $i$ and all $g$ with $H_g(1)=0$.

\begin{proof}[Completion of the proof of Theorem~\ref{qvmain}]
It remains to check density in the Schwartz topology. Let $D_0$ be a continuous linear functional on $\mathcal S_0(X)$ vanishing on all $u_i$ and all $P_h$ with $H_h(1)=0$. Choose $h_0\in C_c^\infty(0,\infty)$ with $H_{h_0}(1)=1$. Extend $D_0$ by applying it to $F-(\int_X F\dd\mu)P_{h_0}$. The extension $D_1$ annihilates every $P_h$.

Smooth $D_1$ with a real smooth compactly supported radial kernel on $\HH$. The resulting function $g$ on $X$ has polynomial growth $O(y^A)$, with the same exponent for each fixed invariant derivative. Indeed, if the kernel has radius $R$, its periodization at a point of height $y$ far in the cusp is supported at heights between $\e^{-R}y$ and $\e^R y$. Only translations occur there, with $O_R(1+y)$ summands in a unit strip. Each derivative in either variable of the plane kernel is bounded in the hyperbolic metric. The finitely many weighted seminorms bounding $D_1$ therefore give an exponent independent of the number of derivatives taken in the center.

Radial convolution sends $P_h$ to another $P_{h'}$, by commuting with periodization and horizontal translations. The new seed has compact support since the ratio of the heights is bounded above and below. Thus $g$ has zero horizontal mean by unfolding. For every $m$ the circle inequality gives $|g(x+\ii y)|\le C_m\sup_x|\partial_x^m g(x+\ii y)|\ll_m y^{A-m}$. Hence $g$ is an $L^2$ cusp function. Its inner product with each $u_i$ is zero since radial convolution acts by a scalar on $u_i$, by the spherical mean identity. Passing the convolution through $D_1$ is justified first on compact tests, then on cusp forms by their rapid decay and the same kernel bounds. It follows that $g=0$. A radial approximate identity now gives $D_1=0$ on compact tests and hence everywhere.

We have proved density in $\mathcal S_0(X)$. On the dense span the formula follows from \eqref{szdiag}, our evaluation on incomplete Eisenstein series and the orthogonality just proved. For an approximating sequence, continuity of $Q$ makes the spectral coordinates multiplied by $\sqrt{q_i}$ and $\sqrt{q(t)}$ Cauchy in the direct sum of $\ell^2$ and $L^2$. Ordinary Plancherel identifies their limits, by taking an almost everywhere convergent subsequence. Polarization proves \eqref{qvfull}.
\end{proof}

\subsection{Inversion of the variance form}
\begin{proposition}\label{szprop}
Let $f\in C_c^\infty(X)$ and $F=f-(\int_X f\dd\mu)P_{h_0}$ with $H_{h_0}(1)=1$. For even $u_i$ with $L(1/2,u_i)\ne0$,
\begin{equation}\label{szratio}
 \ip f{u_i}=\lim_{T\to\infty}
                   \frac{C_T(F,u_i)}{C_T(u_i,u_i)}.
\end{equation}
For $s=1/2+\ii t$ on the whole line put $b_F(t)=q(t)\widehat F(t)$, using the even extension of $q$. Then
\begin{equation}\label{qvinvert}
 \lim_{T\to\infty}C_T(F,P_h)=
 \int_\R b_F(t)\overline{H_h(1/2+\ii t)}\frac{\dd t}{2\pi}
 \qquad(H_h(1)=0).
\end{equation}
The limits in \eqref{qvinvert} determine $\widehat F$ almost everywhere. Together with $\int_X f\dd\mu$ they determine $\widehat f$ almost everywhere. For $f\in L^2(X)$ the cusp formula also holds with $F$ replaced by $\Pj_{{\rm c},R}f$ at any fixed finite $R\ge t_i$.
\end{proposition}
\begin{proof}
The point of subtracting a multiple of $P_{h_0}$ is that $F$ has mean zero and rapid decay, while its cusp coefficients agree with those of $f$. Applying \eqref{qvfull} to the numerator and denominator of \eqref{szratio} gives the first assertion. A finite cusp projection gives the same coefficient by \eqref{szdiag}. For \eqref{qvinvert} combine \eqref{qvpacket} with $\widehat F(-t)=\varphi(s)\widehat F(t)$. The Fourier tests in \eqref{qvinvert} are dense in $L^2(\R)$ as proved above, and $b_F\in L^2$. Fourier inversion therefore determines $b_F$. The zeros of $q$ are isolated. More explicitly,
\[
 \widehat f=\left(\int_X f\dd\mu\right)\widehat P_{h_0}
       +\lim_{\epsilon\downarrow0}\frac{b_F}{q+\epsilon}
       \quad\text{in }L^2(t>0,\dd t/(2\pi))
\]
by dominated convergence. The inverse on the continuous spectrum is unbounded since $q(t)$ tends to zero at infinity.

The integral of $f$ is essential here. For $f=P_{h_0}$ and $f=0$ the centered function $F$ is the same. Yet $P_{h_0}$ has a nonzero continuous projection. Indeed it is orthogonal to all cusp forms, and if it were constant its compact support would force it to vanish, contrary to $\int_X P_{h_0}\dd\mu=1$.
\end{proof}

For $f$ of compact support, the limits in \eqref{qvinvert} and the integral of $f$ determine $\widehat f$ even at a zero of $q$. The transform $\widehat F(t)=\int_X F E_{1/2-\ii t}\dd\mu$ is real analytic in $t$, by regularity of the Eisenstein series on the line. Thus $b_F$ has a unique real analytic representative. If $\zeta(1/2+\ii t_0)$ vanishes to order $m$, then \eqref{qvweight} gives a zero of order $2m$ for $q$. In particular
\[
 \widehat F(t_0)=\frac{b_F^{(2m)}(t_0)}{q^{(2m)}(t_0)} .
\]
Adding $(\int_X f\dd\mu)\widehat P_{h_0}(t_0)$ gives $\widehat f(t_0)$. On the other hand multiplication by $q$ annihilates a point mass at $t_0$. This accounts for the distinction made in the Introduction. The inverse is unbounded even on an interval about $t_0$, since unit vectors supported on $|t-t_0|<\delta$ have images of norm $O(\delta^{2m})$.

\subsection{A reduction to geodesic periods}
The mean in Proposition~\ref{szprop} is easily recovered from the odd forms alone. Let $k_\epsilon(z,w)=\kappa(\dist(z,w)^2/\epsilon^2)$ be a smooth compactly supported radial kernel on the plane, with $\kappa(0)=1$, and denote its spherical transform by $h_\epsilon$. For $f\in C_c^\infty(X)$,
\[
 \int_X f\dd\mu=2\lim_{\epsilon\downarrow0}
       \sum_{j\ {\rm odd}} h_\epsilon(t_j)\MM_j(f).
\]
Indeed the diagonal of the odd kernel is half the difference of the periodized kernels at $(z,z)$ and $(z,\iota z)$. Only finitely many translates occur over a compact set, and off a set of area zero only the identity in the first kernel survives in the limit. Dominated convergence gives the claim. The spectral expansion holds since the odd space is cuspidal and the transform decreases rapidly for fixed $\epsilon$. Any finite deletion costs $O(\epsilon^2)$.

For the version of \eqref{szratio} with a cusp projection write
\begin{equation}\label{sztest}
 B_{i,T,R}=\frac1T\sum_{t_j\le T}w_j\,\MM_j(u_i)\Pj_{{\rm c},R}(u_j^2),
 \qquad \ip f{B_{i,T,R}}=C_T(\Pj_{{\rm c},R}f,u_i).
\end{equation}
The variance formula involves the $u_j$ of both parities. The following lemma allows us to compute the linear functional in \eqref{sztest} from the $\MM_j$ with $u_j$ odd.

\begin{lemma}\label{oddtransfer}
Equip $H^2(X)$ with the norm $\norm f_{H^2}=\norm{(1+\Delta)f}_2$. Let $\mathcal U$ be the closed span in its dual of the $\MM_j$ with $u_j$ odd, omitting any finite number of them. Then the functional $f\mapsto\ip f h$ belongs to $\mathcal U$ in each of the following cases.
\begin{enumerate}
\item $h$ is constant or belongs to the continuous spectrum.
\item $h=\Pj_{{\rm c},R}(u_j^2)$ for any $j$ of either parity and $0<R\le\infty$.
\end{enumerate}
\end{lemma}
We prove the lemma in Sections~\ref{periodpart} and~\ref{inverse}. Applied to the cuspidal and noncuspidal parts of $u_j^2$ separately, it gives $\MM_j\in\mathcal U$ for every $j$. The approximation in \eqref{szapprox} expresses these functionals as limits of linear combinations of Hecke averages.

\section{An average over the odd forms}\label{periodpart}
The variance formula involves both parities. To pass from the odd forms to the full family we use a different average. The point of restricting the pre-trace formula to the odd spectrum is twofold. On the spectral side the Eisenstein series disappear. On the geometric side we are left with a difference of periods along geodesics joining cusps. This difference has a well-defined period even on the Eisenstein series, and it is nonzero there almost everywhere.

\subsection{The periods and the Hecke weights}
For $\alpha\in\Q$ and $F$ continuous of compact support on $X$, set
\[
 J_F(\alpha)=\int_0^\infty F(\alpha+\ii y)\frac{\dd y}{y},\qquad
 M_d(F)=\frac1d\sum_{b\bmod d}J_F(b/d),\qquad P(F)=M_1(F),
\]
the integrals converging since both ends of each geodesic go out the cusp. Put $D_d=P-M_d$ and $D=D_3$. It is $D$ that extends continuously to $H^2(X)$ by the argument of Section~\ref{inverse}. We use the individual periods only where they converge.

Write $v(z,w)=2\sinh(\dist(z,w)/2)$ and fix a nonnegative $\psi\in C_c^\infty((0,1))$, $\psi\not\equiv0$. Denote by $h_\eps(t)$ the spherical transform, for hyperbolic area, of the radial kernel
\[
 k_\eps(v)=\psi((2v^2-1)/\eps^2),\qquad c_\psi=\int_\R\psi(w^2)\dd w.
\]
The kernel concentrates at distance $\log 2$. At this distance the two signs in the odd projection give rise to the denominators $d$ and $3d$. This accounts for the condition at $3$ in the following weights. Write $\sigma_1(n)=\sum_{d\mid n}d$ and put
\begin{equation}\label{probeweight}
 W_j(n)=\frac1{\sqrt n}\sum_{\substack{d\mid n\\3\nmid n/d}}d\,\lambda_j(2d^2),
 \qquad
 H_{n,\eps}^*(f)=\frac{2\sqrt2}{\eps c_\psi}
       \sum_{j\ {\rm odd}}h_\eps(t_j)W_j(n)\MM_j(f).
\end{equation}

\begin{theorem}\label{fulltw}
Let $n\ge1$ and $f\in H^2(X)$. Then, with any finite number of odd forms omitted,
\begin{equation}\label{fullaverage}
\begin{aligned}
 \lim_{\eps\downarrow0} H_{n,\eps}^*(f)
 &=D(T_n f)\\
 &=\frac{\sigma_1(n)}{\sqrt n}f_{\rm av}D(\id)
 +\sum_{i\ {\rm even}}\ip f{u_i}\lambda_i(n)D(u_i)\\
 &\quad+\int_0^\infty \widehat f(t)\tau_t(n)D(E_t^\circ)\frac{\dd t}{2\pi}.
\end{aligned}
\end{equation}
Both the sum and the integral on the right converge absolutely.
\end{theorem}

For $p\ge5$ prime we have
\begin{equation}\label{primeweight}
 W_j(p)=\frac{\lambda_j(2)+p\lambda_j(2p^2)}{\sqrt p}
       =\sqrt p\,\lambda_j(2)\big(\lambda_j(p)^2-1+p^{-1}\big).
\end{equation}
Thus a quadratic polynomial in $\lambda_j(p)$, multiplied by $\lambda_j(2)$, yields the first Hecke eigenvalue at $p$ on each part of the spectrum of $f$, namely $\lambda_i(p)$ and $2\cos(t\log p)$. The geometric calculation explains why the square occurs.

\subsection{The contribution of the rational axes}
Replace $W_j(n)$ in \eqref{probeweight} by $\lambda_j(k)$, retaining the factor outside the sum, and denote the resulting average by $\mathcal A_\eps(k;f)$. We claim that for $f\in H^2(X)$ of compact support,
\begin{equation}\label{observed}
 \lim_{\eps\downarrow0}\mathcal A_\eps(k;f)=
 \begin{cases}
 M_d(f)-M_{3d}(f),&k=2d^2,\quad d\ge1,\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
In particular the weight $\lambda_j(p)$ alone gives zero for $p\ge5$.

Periodize $k_\eps$ on $X$, take half the difference of its values at $w$ and $\iota w$ in the second variable, and apply $T_k$ in the first. Since the constant function and the Eisenstein series are even, integrating the diagonal against $f$ gives precisely the sum in $\mathcal A_\eps(k;f)$ before normalization.

For fixed $\eps$, repeated integration by parts gives rapid decay of $h_\eps$, and the Hecke operator norm gives $|\lambda_j(k)|\le\sigma_1(k)/\sqrt k$. We recall also that $\sum_{j\ {\rm odd},\,t_j\le U}|u_j(z)|^2\ll U^2$ uniformly in $z$ for $U\ge1$. Indeed, the odd eigenfunctions satisfy the Dirichlet condition on the half fundamental domain $0<x<1/2$, $|z|>1$. Its heat kernel at time $U^{-2}$ is dominated by that of the plane. Integration gives the bound $O(U^2)$ for the number of odd forms up to height $U$. These estimates justify the spectral expansion.

On the geometric side, triangular reduction gives the integral matrices $M=\left(\begin{smallmatrix}a&b\\c&e\end{smallmatrix}\right)$ of determinant $\pm k$, taken modulo sign, with coefficients $\pm1/(2\sqrt k)$, respectively. For $\det M<0$ the fractional linear transformation acts on $\bar z$. By properness only finitely many $M$ contribute on a compact lift of the support of $f$. The displacement is given by
\begin{equation}\label{disp}
 Q_M(z)=k v(z,Mz)^2=
 \left(\frac{c|z|^2+(e-a)x-b}{y}\right)^2+
 \begin{cases}
       (\tr M)^2-4k &(\det M=k),\\
       (\tr M)^2 &(\det M=-k).
 \end{cases}
\end{equation}
The support of the kernel restricts $Q_M$ to $k/2<Q_M<k(1+\eps^2)/2$. Away from a critical value the contribution is $O_{k,f}(\eps^2)$ before normalization. A positive critical value can occur only at the minimum of the displacement along the axis of a hyperbolic element or of a glide reflection. This follows at once from \eqref{disp} on conjugating the axis to the imaginary axis. Elliptic fixed points have zero displacement, while a parabolic translation has no stationary point. For the minimum to be $k/2$ we must have $(\tr M)^2=9k/2$ or $k/2$ according as $\det M=k$ or $-k$. In either case $k=2d^2$.

Taking the traces positive, we obtain $3d$ and $d$, with eigenvalues $2d,d$ and $2d,-d$, respectively. In both cases the eigenline belonging to $2d$ is rational and distinguished by the absolute value of its eigenvalue. Moving this line to infinity by an element of $\Gamma$, we obtain the representatives
\[
          \begin{pmatrix}2d&b\\0&e\end{pmatrix},
     \qquad e=\pm d,\qquad b\bmod h,\qquad h=2d-e .
\]
The remaining freedom is translation, which changes $b$ by a multiple of $h$. The centralizer in $\Gamma$ fixes each of the two rational eigenlines and hence is trivial. We may therefore unfold the contribution of each conjugacy class to the plane. With $w=(hx+b)/(dy)$ the integral, apart from its signed Hecke factor, is
\[
 \frac d h\int_\R\int_0^\infty f\left(\frac{-b+dwy}{h}+\ii y\right)
                 \psi(w^2/\eps^2)\frac{\dd y}{y}\dd w .
\]
Suppose that $f$ vanishes above height $Y\ge2$. For $|w|\le1$ the range of integration lies in $1/(2h^2Y)\le y\le Y$. For the lower bound, reduce $-b/h$ to lowest terms and carry this cusp to infinity. On putting $w=\eps u$ and summing over $b$, continuity and dominated convergence give $d\eps c_\psi M_h(f)+o(\eps)$. The two signs give $h=d$ and $3d$, respectively. Multiplying their difference by $1/(2\sqrt2 d)$ and restoring the normalization proves \eqref{observed}. Since the annulus has area $O(\eps^2)$, each fixed form contributes $O(\eps)$ after normalization and may be omitted.

\subsection{The Hecke action on the periods}
For compactly supported $f$ and $q,n\ge1$ we have the identity
\begin{equation}\label{div}
 M_q(T_n f)=\frac1{\sqrt n}\sum_{ad=n}d\,M_{qd/(q,a)}(f).
\end{equation}
Indeed, each branch preserves $\dd y/y$, and as $r\bmod q$ and $b\bmod d$ vary, $ar+qb$ runs through the multiples of $(q,a)$ modulo $qd$, each with multiplicity $(q,a)$. On subtracting the formula for $q=3$ from that for $q=1$, the terms with $3\mid a$ cancel, leaving
\begin{equation}\label{mom}
 D(T_n f)=\frac1{\sqrt n}\sum_{\substack{d\mid n\\3\nmid n/d}}d\,\big(M_d(f)-M_{3d}(f)\big).
\end{equation}
Together \eqref{observed} and \eqref{mom} give the first equality in \eqref{fullaverage} for compactly supported $f$. For $(n,6)=1$ we may write the weight in terms of squares of Hecke eigenvalues. Indeed $\lambda_j(r)^2=\sum_{d\mid r}\lambda_j(d^2)$, whence by M\"obius inversion
\[
 W_j(n)=\frac{\lambda_j(2)}{\sqrt n}
      \sum_{r\mid n}r\,\lambda_j(r)^2\prod_{p\mid n/r}(1-p).
\]
Taking $n=p$ gives \eqref{primeweight}. For $3\mid n$ the restriction in \eqref{probeweight} already incorporates this cancellation.

\subsection{Uniformity in the cusp}
To remove the restriction on the support of $f$, it suffices to bound $\mathcal A_\eps(k;\cdot)$ in the dual of $H^2(X)$, uniformly for $0<\eps<1/2$ and fixed $k=2d^2$. For fixed $\eps$ the spectral expansion already gives a continuous functional on $L^2$, since the heat kernel bound gives $\norm{u_j^2}_2\le\norm{u_j}_\infty\ll 1+t_j$ for odd $j$. On any fixed compact set the preceding geometric calculation bounds the total variation of the normalized kernel by $O_k(1)$, with the constant depending on the compact set. Local Sobolev embedding suffices here. In the cusp we use the cancellation between the two signs.

For $y>Y_k$ sufficiently large only upper triangular matrices contribute, since $\Im(Mz)\le k/y$ for $c\ne0$. Write the diagonal entries as $A,\pm B$, with $A,B>0$ and $AB=k$, and let
\[
 L_{A,B}(u)=\psi\left(\frac{u^2+(A-B)^2-d^2}{d^2\eps^2}\right).
\]
The terms with these diagonal entries occur in the combination
\[
 \sum_{b\in\Z}L_{A,B}\left(\frac{(A-B)x+b}{y}\right)
  -\sum_{b\in\Z}L_{A,B}\left(\frac{(A+B)x+b}{y}\right).
\]
Now $A\ne B$ since $2d^2$ is not a square. As $A-B$ and $A+B$ are nonzero integers, the horizontal means of the two sums are equal to $y\int_\R L_{A,B}(u)\dd u$, which is $O_k(y\eps)$ by the length of the support. We may thus subtract from $f$ its horizontal mean at height $y$. The remainder is bounded in absolute value by $\norm{\partial_x f(\cdot+\ii y)}_{L^2(0,1)}$. After normalization the contribution of $y>Y\ge Y_k$ is
\[
 \ll_k\int_Y^\infty\norm{\partial_x f(\cdot+\ii y)}_{L^2(0,1)}\frac{\dd y}y
 \ll_k Y^{-1/2}\norm f_{H^2}.
\]
The bound is independent of the support of $f$. For density in the graph norm on $H^2$, cut off at height $Y$ with a smooth function of $y/Y$. Its hyperbolic gradient and Laplacian are uniformly bounded, so the product rule bounds the error by the $L^2$ tails of $f$, $\nabla f$ and $\Delta f$. Smoothing on the remaining compact set proves the density of $C_c^\infty(X)$, and hence the uniform dual bound. We complete the proof of \eqref{fullaverage} in Section~\ref{inverse}.

\subsection{Truncation of the spectral sum}
We record an estimate with the dependence on $n$ explicit. Take $f$ smooth with support in a fixed compact set $K$, put $\eps=U^{-1/3}$ and let $H_{n,U}(f)$ denote the sum in \eqref{probeweight} restricted to all odd forms with $t_j\le U$, with the same normalization. For $U\ge8$,
\begin{equation}\label{momenterror}
 |H_{n,U}(f)-D(T_n f)|\ll_{K,\psi}\norm f_{C^1} n^{11/2}U^{-1/3}.
\end{equation}
We use the hyperbolic gradient in the $C^1$ norm. Consider first $k=2d^2$. In the integrals over the critical classes the horizontal displacement from the axis has hyperbolic length at most $\eps$. The bounds on $y$ in the unfolded integral give an error $O_K(\eps\log(2d)\norm f_{C^1})$ after normalization. At most $O_K(d^4)$ matrices occur on a compact lift of $K$, since properness bounds the entries of $M/\sqrt k$ there.

Suppose $d\eps\le1$ and consider a noncritical $M$ for which $d^2<Q_M<d^2+d^2\eps^2$ somewhere on the lift. No parabolic element occurs since $4k$ is not a square. In the two cases with an axis put $m=(\tr M)^2-4k$ or $(\tr M)^2$ as in \eqref{disp}. Since $m$ is integral and $M$ is noncritical, $m\le d^2-1$. In terms of the signed distance $r$ to the axis we have
\[
 Q_M=m+C\sinh^2 r,\qquad
 C=m\ \text{if }\det M=k,\qquad C=m+4k\ \text{if }\det M=-k.
\]
Here $C\ge1$. The band has area $O_K(d^2\eps^2)$, since the area element in normal coordinates is $\dd(\sinh r)\dd l$ and the projection of a fixed ball onto the axis has bounded length. In the elliptic case the same bound follows in polar coordinates from $Q_M=(4k-(\tr M)^2)\sinh^2 r$. Summing over the matrices and normalizing, we get $O_K(d^5\eps\norm f_\infty)$. For $d\eps>1$ the trivial area bound gives $O_K(d^3\eps^{-1}\norm f_\infty)$, which is sufficient.

It remains to truncate at $U$. The annulus lies away from the origin and has width $O(\eps^2)$, so $b$ integrations by parts in the spherical transform give $h_\eps(t)\ll_{\psi,b}\eps^{2-4b}(1+|t|)^{-2b}$. Take $b=3$. The counting bound for odd forms and $|\lambda_j(2d^2)|\ll d\log(2d)$ bound the normalized tail by $O_\psi(\norm f_\infty d\log(2d)\eps^{-11}U^{-4})$, which is $O_\psi(\norm f_\infty d\log(2d)U^{-1/3})$. Summing with weights $d/\sqrt n$ and using $\sum_{d\mid n}d^6\le\zeta(6)n^6$ proves \eqref{momenterror}.

\section{The Hecke translates of a geodesic period}\label{inverse}
\subsection{Evaluation of the period}
We determine the spectral support of $D$. On cusp forms the period reduces to a central value. For the constant function and the Eisenstein series the individual integrals diverge, and it is essential to take their difference first. For compactly supported $F$, inversion at the lower ends of the geodesics gives
\begin{equation}\label{bounded}
 \begin{split}
 D(F)={}&\frac23\int_1^\infty
 \left(2F(\ii y)-F(1/3+\ii y)-F(2/3+\ii y)\right)\frac{\dd y}y\\
 &-\frac23\int_{1/3}^1
             \left(F(1/3+\ii y)+F(2/3+\ii y)\right)\frac{\dd y}y .
 \end{split}
\end{equation}
Indeed, on the line at $b/3$, $b=1,2$, the part below height $1/3$ is carried to the line at $-b^{-1}/3\bmod1$ above that height by $y\mapsto1/(9y)$.

Formula \eqref{bounded} defines a continuous functional on $H^2(X)$ with the norm $\norm{(1+\Delta)F}_2$. For the finite segment this follows by local Sobolev embedding. For the infinite part we use, uniformly in $x,x'$,
\[
 \int_Y^\infty|F(x+\ii y)-F(x'+\ii y)|\frac{\dd y}y
 \le Y^{-1/2}\left(\int_Y^\infty\int_0^1
                  |\partial_x F|^2\dd x\dd y\right)^{1/2}\quad(Y\ge1).
\]
This follows from the fundamental theorem of calculus and Cauchy--Schwarz. The integral on the right is bounded by the Dirichlet energy. In particular the truncations of \eqref{bounded} at $Y$ converge in the dual Sobolev norm. On the constant function only the finite segment contributes and we get
\begin{equation}\label{constant}
                           D(\id)=-\tfrac43\log3 .
\end{equation}
For an even Hecke--Maass cusp form we write
\[
 u_i(z)=\sqrt y\sum_{n\ne0}\rho_i(n)K_{\ii t_i}(2\pi|n|y)\e^{2\pi\ii nx},
 \qquad \rho_i(\pm n)=\rho_i(1)\lambda_i(n)\quad(n>0).
\]
Taking $q=1$ and $n=3$ in \eqref{div} gives $D=(4P-\sqrt3\,P\circ T_3)/3$. On cusp forms this identity holds by exponential decay at both ends. Hence
\begin{align}
 D(u_i)&=\frac{4-\sqrt3\lambda_i(3)}3 P(u_i),\label{cuspd}\\
 P(u_i)&=\frac{\rho_i(1)}{2\sqrt\pi}
  \Gamma(1/4+\ii t_i/2)\Gamma(1/4-\ii t_i/2)L(1/2,u_i).
 \label{cuspperiod}
\end{align}
To obtain the second identity, integrate $u_i(\ii y)y^{w-1/2}\dd y/y$ for $\Re w$ large and use the Mellin transform of $K_{\ii t_i}$, then continue to $w=1/2$. By the Hecke relations $\rho_i(1)\ne0$. Nor can the factor $4-\sqrt3\lambda_i(3)$ vanish. Otherwise $u_i$ would equal its average over the four branches at $3$. As this averaging preserves the integral of $|u_i|^2$, equality would hold almost everywhere in Jensen's inequality. In particular $u_i(3z)=u_i(z)$, and iteration contradicts decay in the cusp. This argument applies at every prime. For odd forms $D(u_i)=0$ by reflection.

Recall that the constant term of $E_s$ is $y^s+\varphi(s)y^{1-s}$ with $\varphi(s)=\La(2s-1)/\La(2s)$, that $E_s=\varphi(s)E_{1-s}$ and that $|\varphi(1/2+\ii t)|=1$ \cite{goldfeld}. With the normalization of \eqref{bounded} we obtain
\begin{equation}\label{continuous}
 D(E_s)=\frac{4-3^s-3^{1-s}}3\,
             \frac{\Gamma(s/2)^2}{\Gamma(s)}
                           \frac{\zeta(s)^2}{\zeta(2s)} .
\end{equation}
We begin with $\Re s>1$. On the vertical line at a reduced fraction $a/d$, subtract $y^s+(d^2y)^{-s}$ and integrate over the whole line. Equivalently, integrate from $1/(d^2Y)$ to $Y$, subtract $2Y^s/s$ and let $Y\to\infty$. Combining these finite parts at $0,1/3,2/3$ as in $P-M_3$ gives \eqref{bounded}. At the cusp $0$ the two powers account for the terms on the coordinate axes of the lattice sum. The other terms give
\[
 \frac{1}{2\zeta(2s)}
 \sum_{c,d\ne0}|cd|^{-s}
      \int_0^\infty\frac{v^s}{(1+v^2)^s}\frac{\dd v}v
  =\frac{\Gamma(s/2)^2}{\Gamma(s)}\frac{\zeta(s)^2}{\zeta(2s)} .
\]
On applying $T_3$ the subtracted powers agree at each end, as is seen by comparing leading terms in $T_3E_s=(3^{s-1/2}+3^{1/2-s})E_s$. We can thus apply $(4P-\sqrt3\,P\circ T_3)/3$ to the finite parts. This proves \eqref{continuous} for $\Re s>1$. The upper integral in \eqref{bounded} continues directly since the constant terms cancel. Thus the identity continues meromorphically. In particular $D(E_{1/2+\ii t})\ne0$ almost everywhere, since $2\sqrt3<4$ and the remaining meromorphic factor is not identically zero.

\subsection{Separation by the Hecke operators}
It remains to see how much of the spectrum can be separated by the translates of $D$. We shall use only the odd primes. Put $B_p^*=(p+1)/\sqrt p$ and $\KK=\prod_{p\ {\rm odd\ prime}}[-B_p^*,B_p^*]$.
The systems of Hecke eigenvalues attached to the constants, the even cusp forms and $E_{1/2+\ii t}$ are respectively $x_0=(B_p^*)_p$, $x_i=(\lambda_i(p))_p$ and $x(t)=(2\cos(t\log p))_p$. These lie in $\KK$ by Jensen's inequality for the Hecke averages. For $x\in\KK$ define $\lambda_x(n)$ multiplicatively on odd integers by
\[
    \lambda_x(1)=1,\quad \lambda_x(p)=x_p,\qquad
    \lambda_x(p^{a+1})=x_p\lambda_x(p^a)-\lambda_x(p^{a-1}).
\]
Since $\lambda_x(p^a)$ is monic of degree $a$ in $x_p$, the functions $\lambda_x(n)$ span all polynomials in finitely many coordinates.

The argument following \eqref{cuspperiod} separates $x_0$ from every $x_i$. To separate the $x_i$ from one another we need only strong multiplicity one away from $2$. We include a short proof in this case.
If the eigenvalues of $u_i$ and $u_k$ agree at every odd prime, comparison of the Euler products in the half-plane of absolute convergence gives
\[
 \frac{L(w,u_i)}{L(w,u_k)}=R(2^{-w}),\qquad
 R(z)=\frac{1-\lambda_k(2)z+z^2}{1-\lambda_i(2)z+z^2}.
\]
Put $G_i(w)=\pi^{-w}\Gamma((w+\ii t_i)/2)\Gamma((w-\ii t_i)/2)$. The functional equation of $G_i(w)L(w,u_i)$ follows by $y\mapsto1/y$ in the Mellin integral used for \eqref{cuspperiod}. Dividing the two functional equations we obtain $\frac{G_i(w)}{G_k(w)}R(2^{-w})
      =\frac{G_i(1-w)}{G_k(1-w)}R(2^{w-1})$.
Take $w=2+\ii(T+2\pi h/\log2)$ and let the integer $h$ tend to infinity. The arguments of $R$ stay fixed, while both gamma quotients tend to one by Stirling's formula, the opposite spectral shifts canceling. Varying $T$ away from the finitely many exceptional phases gives the rational identity $R(z)=R(1/(2z))$. But $R(z)=R(1/z)$ also, whence $R(z)=R(2z)$ and $R$ is constant.

Thus $G_i/G_k$ is invariant under $w\mapsto1-w$. At a pole $w=\pm\ii t_i$ of $G_i$ with nonnegative real part the reflected quotient is finite and nonzero, since $\Re(1-w)>1/2$ and $|\Re(\ii t_j)|<1/2$ by unitarity and positivity of the cuspidal eigenvalue. Hence $G_k$ has a pole there as well and $t_k^2=t_i^2$. The Fourier expansions are now proportional.

For the continuous spectrum two primes suffice. Indeed $t\mapsto(2\cos(t\log3),2\cos(t\log5))$ is one-to-one on $t>0$ off a countable set. If the images of $t,t'$ coincide, then $(t\pm t')\log p\in 2\pi\Z$ for $p=3,5$. Equal signs force $t=t'$ or $t+t'=0$ by the irrationality of $\log3/\log5$. With opposite signs each pair of integers specifies at most one pair $t,t'$. Off the exceptional set the inverse is Borel by the Borel injection theorem. We may discard also the parameters mapping to any of the countably many discrete points, since even the first coordinate has countable fibres.

\subsection{The closed span of the translates}
Use the unit constant $e_0=v_X^{-1/2}\id$ and the spectral normalization of Section~\ref{first}.

Let $\Omega$ be the disjoint union of the point corresponding to $e_0$, the indices of the even cusp forms and the half-line $(0,\infty)$. We equip $\Omega$ with the measure $\dd m$ given by counting measure on the discrete part and $\dd t/(2\pi)$ on the half-line. Denote the corresponding eigenfunctions by $\phi_\alpha$ and set
\[
 d(\alpha)=D(\phi_\alpha),\qquad W(\alpha)=1+\lambda_\alpha,\qquad
 \Delta\phi_\alpha=\lambda_\alpha\phi_\alpha .
\]
Since $D$ and its Hecke translates vanish on odd functions, we have
\begin{equation}\label{szdual}
 \norm D_{H^{-2}}^2=\int_\Omega |d(\alpha)|^2W(\alpha)^{-2}\dd m(\alpha)<\infty .
\end{equation}
Indeed the spectral weight for $H^2$ is $W^2$. The values of $d$ are given by \eqref{constant}, \eqref{cuspd} and \eqref{continuous}, with the factor $v_X^{-1/2}$ at the constant function. To identify $d$ on the continuous spectrum, truncate \eqref{bounded} and apply it to smooth Eisenstein packets of compact spectral support. In the upper integral the constant Fourier terms cancel, and the remaining terms decay exponentially, uniformly on this support. The estimate following \eqref{bounded} gives convergence in $H^{-2}$, proving \eqref{szdual} by duality.

\begin{proof}[Completion of the proof of Theorem~\ref{fulltw}]
Each $T_n$ acts boundedly on $H^2$, with eigenvalues $\sigma_1(n)/\sqrt n$, $\lambda_i(n)$ and $\tau_t(n)$ on the three parts of the spectrum. Applying $D$ to the expansion of $T_nf$ gives the second equality of \eqref{fullaverage}, with absolute convergence by Cauchy--Schwarz and \eqref{szdual}. The first equality, proved for compactly supported $f$ in Section~\ref{periodpart}, extends by density in view of the uniform bound there.
\end{proof}

If $\MM_j(f)=0$ for all the odd forms under consideration, \eqref{fullaverage} gives $D(T_nf)=0$ for every $n$. Taking the double orthogonal complement we conclude that $D\circ T_n\in\mathcal U$.

We claim that the closed span of $D\circ T_n$, $n$ odd, consists precisely of the even bounded functionals $\mathcal L$ on $H^2(X)$ whose spectral coefficients vanish almost everywhere on $\{d=0\}$. Here we write $\mathcal L(f)=\int_\Omega \widehat f(\alpha)b(\alpha)\dd m(\alpha)$. Necessity is immediate, since $D\circ T_n$ has coefficient $\lambda_{x_\alpha}(n)d(\alpha)$ and the vanishing condition is closed in $L^2(W^{-2}\dd m)$.

For sufficiency, let $\eta$ be the image of $|d|^2W^{-2}\dd m$ on $\KK$ under $\alpha\mapsto x_\alpha$. This is a finite measure by \eqref{szdual}. By separation, $b/d$ is almost everywhere a measurable function of $x_\alpha$. We put the quotient equal to zero on $\{d=0\}$. Its squared $L^2(\eta)$ norm is $\int_\Omega|b|^2 W^{-2}\dd m$. Stone--Weierstrass gives the density in $L^2(\eta)$ of polynomials in finitely many coordinates. For such a polynomial $p(x)=\sum_n c_n\lambda_x(n)$ we have
\begin{equation}\label{szapprox}
 \left\|\mathcal L-\sum_n c_n D\circ T_n\right\|_{H^{-2}}^2
       =\int_\Omega \frac{|b(\alpha)-p(x_\alpha)d(\alpha)|^2}{W(\alpha)^2}\dd m(\alpha).
\end{equation}
The right side is precisely the squared $L^2(\eta)$ distance from $b/d$ to $p$. This proves the claim, with the approximating polynomials depending only on the given functional.

\begin{proof}[Proof of Lemma~\ref{oddtransfer}]
If $h$ is constant or belongs to the continuous spectrum, the spectral coefficients of $\mathcal L(f)=\ip f h$ are supported where $d$ is nonzero almost everywhere, by \eqref{constant} and \eqref{continuous}. In this case the primes $3$ and $5$ alone suffice for the approximation. Indeed, these two coordinates separate the continuous parameters almost everywhere, the coordinate at $3$ separates the constant from all cusp forms, and we may assign the value zero to the quotient at every cuspidal point, whether or not these points coincide.

Now take $h=\Pj_{{\rm c},R}(u_j^2)$. The only possibly nonzero coefficients are $\ip{u_i}{u_j^2}$ for even $u_i$ with $t_i\le R$. Suppose $d(i)=0$. Then $L(1/2,u_i)=0$ by \eqref{cuspd} and \eqref{cuspperiod}. In Watson's formula at level one \cite[Theorem~3]{watson} we have the factorization \cite[Eq.~(5.6) and p.~26]{young}
\[
       L(w,u_i\times u_j\times u_j)
         =L(w,u_i)L(w,u_i\times\operatorname{sym}^2u_j).
\]
The second factor is regular at $w=1/2$ by Rankin--Selberg theory for $\mathrm{GL}_2\times\mathrm{GL}_3$ applied to the level-one symmetric square. The archimedean and normalizing factors in Watson's formula are finite, the spectral parameters being real by Section~\ref{surface}. Hence $\ip{u_i}{|u_j|^2}=0$ for every $j$ of either parity. Since each $u_j^2$ belongs to $L^2$, the same vanishing holds on $\ZZ$.

In both cases \eqref{szapprox} gives the required approximation, and the conclusion follows since $\mathcal U$ is closed.
\end{proof}

\section{Reconstruction from Fourier moments}\label{finite}
\subsection{The twisted moment}
We return to the twist in Proposition~\ref{sqfour}. In varying the index $n$ it is important to keep the archimedean factor fixed. To this end we scale the height by $n$. For real $b\in C_c^\infty((0,\infty))$ put
\[
 A_{j,n}(b)=\frac1{\sqrt n}\int_0^\infty b(ny)a_{j,n}(y)\frac{\dd y}{y^2},
 \qquad K_b(t)=\int_0^\infty b(y)K_{\ii t}(2\pi y)\frac{\dd y}{y^{3/2}}.
\]
The Poincar\'e series $P_{n,b}$ with seed $n^{-1/2}b(ny)\e^{2\pi\ii nx}$ at $\infty$ is smooth, of compact support on $X$ and of mean zero. Unfolding and replacing $y$ by $y/n$ we obtain
\[
 \ip{u_j^2}{P_{n,b}}=A_{j,n}(b),\quad
 \ip{u_i}{P_{n,b}}=\rho_i(n)K_b(t_i),\quad
 \ip{E_t^\circ}{P_{n,b}}=\rho_t^\circ(n)K_b(t).
\]
In particular the same $K_b$ occurs for every $n$.

\begin{corollary}
For $f\in C_c^\infty(X)$ and $F=f-(\int_X f\dd\mu)P_{h_0}$ as in Proposition~\ref{szprop}, we have
\begin{equation}\label{qvtwist}
\begin{aligned}
 \lim_{T\to\infty}\frac1T\sum_{t_j\le T}w_j\MM_j(F)A_{j,n}(b)
 &=\sum_{i\ {\rm even}}q_i\ip f{u_i}\rho_i(1)\lambda_i(n)K_b(t_i)\\
 &\quad+\int_0^\infty q(t)\widehat F(t)\rho_t^\circ(1)\tau_t(n)K_b(t)\frac{\dd t}{2\pi}.
\end{aligned}
\end{equation}
\end{corollary}
\begin{proof}
The sum on the left, including the factor $1/T$, is $C_T(F,P_{n,b})$ since $A_{j,n}(b)$ is real. In \eqref{qvfull} we have $\ip F{u_i}=\ip f{u_i}$. Substitution of the unfolded integrals and the identities $\rho_i(n)=\rho_i(1)\lambda_i(n)$ and $\rho_t^\circ(n)=\rho_t^\circ(1)\tau_t(n)$ gives \eqref{qvtwist}.
\end{proof}

\subsection{Eliminating the continuous spectrum}
Denote the limit in \eqref{qvtwist} by $\mathcal A_n(b)$. We shall vary $n$ one prime at a time. Hua and Huang \cite[Section~4, (4.5)--(4.9) in the preprint]{huaHuang} compare the twists at $pN$ and $p^2N$, $p\nmid N$, and then introduce a second prime to eliminate a second term. For the range of twists in their first moment see \cite[Theorem~1.1]{huaCorr}. In our case the first term to be eliminated is an integral. On the continuous spectrum $T_p=2\cos((\log p)\sqrt{\Delta-1/4})$. We exploit this identity in the height variable.

Fix a real $b\in C_c^\infty(0,\infty)$ for which $K_b(0)$ and all the $K_b(t_i)$ are nonzero. In the Fr\'echet space of real smooth functions supported in $[1,2]$ each vanishing condition defines a proper closed hyperplane, by analyticity of $K_{\ii t}(2\pi y)$ in $y$. The existence of $b$ follows from Baire's theorem. Since $K_b$ is entire, its zeros are isolated.

For $0\le t\le X$ one can make a more explicit choice. Any nonnegative, nonzero $b$ supported in $X+1<y<X+2$ has $K_b(t)>0$ throughout this interval of $t$. Indeed $w(x)=K_{\ii t}(2\pi\e^x)$ is positive for large $x$ and decays there. A zero at $x_0$ with $2\pi\e^{x_0}\ge t$ would give, on integrating its differential equation,
\[
 \int_{x_0}^\infty\big(|w'|^2+(4\pi^2\e^{2x}-t^2)|w|^2\big)\dd x=0,
\]
a contradiction. Returning to the fixed $b$, write, with $i$ restricted to the even forms,
\[
 c_i=q_i\ip f{u_i}\rho_i(1)K_b(t_i),\qquad
 G(t)=q(t)\widehat F(t)\rho_t^\circ(1)K_b(t).
\]
For each fixed $n$, Cauchy--Schwarz in \eqref{qvfull} gives
\[
 \sum_i |c_i\lambda_i(n)|+\int_0^\infty |G(t)\tau_t(n)|\frac{\dd t}{2\pi}
 \le Q(F,F)^{1/2} Q(P_{n,b},P_{n,b})^{1/2}.
\]
We shall also use $\sup_i q_i<\infty$ in estimating the truncation error. Indeed, on $\Re w=5/4$ the series for $L(w,u_i)$ is uniformly bounded by \eqref{goodbound}, and on $\Re w=-1/4$ the functional equation gives $O((1+t_i+|\Im w|)^{3/2})$. Thus $L(1/2,u_i)\ll_\eps (1+t_i)^{3/4+\eps}$. By Stirling the gamma quotient squared in \eqref{hhcuspweight} is $O((1+t_i)^{-1})$.

Put $x=\log y$ and $\beta(x)=\e^{-x/2}b(\e^x)$. For $v\in\R$ solve
\[
 \partial_v^2\beta_v+L\beta_v=0,\qquad
 L=-\partial_x^2+4\pi^2\e^{2x},\qquad
 \beta_0=\beta,\quad \partial_v\beta_v|_{v=0}=0,
\]
and set $b_v(y)=\sqrt y\,\beta_v(\log y)$. For bounded time the solution is smooth with support in the $|v|$-neighborhood of $\supp\beta$. Indeed one may cut the potential off beyond this neighborhood. For the bounded potential integrate the one-dimensional wave equation on characteristic triangles by successive approximation. The energy density $(|\partial_v\beta_v|^2+|\partial_x\beta_v|^2+4\pi^2\e^{2x}|\beta_v|^2)/2$ bounds the absolute flux $|\partial_v\beta_v\,\partial_x\beta_v|$ across the sides, giving finite propagation and independence of the cutoff.

The Bessel equation gives $LK_{\ii t}(2\pi\e^x)=t^2 K_{\ii t}(2\pi\e^x)$. Integrating by parts twice shows that $v\mapsto K_{b_v}(t)$ satisfies $z''+t^2 z=0$ with initial data $K_b(t),0$. Therefore
\begin{equation}\label{hhwave}
 K_{b_v}(t)=\cos(vt)K_b(t),\qquad
 \mathcal A_n(b_v)=\sum_i c_i\lambda_i(n)\cos(vt_i)
       +\int_0^\infty G(t)\tau_t(n)\cos(vt)\frac{\dd t}{2\pi}.
\end{equation}

Let $p\nmid N$ be prime. Comparing the moment at $pN$ with the two translates of the moment at $N$ by $\pm\log p$, we obtain
\begin{equation}\label{hhdiff}
\begin{aligned}
 Y_p(N,v)&=\mathcal A_{pN}(b_v)-\mathcal A_N(b_{v+\log p})-\mathcal A_N(b_{v-\log p})\\
 &=\sum_i c_i\lambda_i(N)\delta_i(p)\cos(vt_i),
 \qquad \delta_i(p)=\lambda_i(p)-2\cos(t_i\log p).
\end{aligned}
\end{equation}
Indeed the contribution from the continuous spectrum vanishes identically, as
\[
 \tau_t(pN)\cos(vt)-\tau_t(N)
 \big(\cos((v+\log p)t)+\cos((v-\log p)t)\big)=0
\]
since $\tau_t(p)=2\cos(t\log p)$. On the cuspidal side the same calculation leaves the factor $\delta_i(p)$. At $v=0$ the two translates give the same moment.

One can see the cancellation even before averaging. The test
\[
 P_{pN,b_v}-P_{N,b_{v+\log p}}-P_{N,b_{v-\log p}}
\]
has mean zero and its pairing with every $E_t^\circ$ is zero by unfolding. It therefore belongs to the cusp space. At finite $T$ this says nothing about the contribution of the continuous part of $F$ in the first variable of $C_T$. Its disappearance in the limit is precisely the mixed orthogonality of Theorem~\ref{qvmain}.

\subsection{The linear equations}
Write $I_X=\{i:u_i\ \text{even},\ t_i\le X\}$ and $r_X=|I_X|$. Choose an even real $\psi_X\in C_c^\infty(\R)$ equal to one on $[-X,X]$ and zero at every cusp parameter outside this interval. This is possible by discreteness. With $\widehat\psi_X(v)=\int_\R\psi_X(t)\e^{-\ii vt}\dd t$ put
\[
 b_{X,V}=\frac1{2\pi}\int_{-V}^V\widehat\psi_X(v)b_v\dd v,\qquad
 H_{X,V}(t)=\frac1{2\pi}\int_{-V}^V\widehat\psi_X(v)\cos(vt)\dd v .
\]
The first test is compactly supported for fixed $V$, and \eqref{hhwave} gives $K_{b_{X,V}}=H_{X,V}K_b$. Define
\[
 Y_{p,X,V}(N)=\mathcal A_{pN}(b_{X,V})-2\mathcal A_N((b_{X,V})_{\log p}).
\]
For $|v|\le V$ the $b_v$ depend smoothly on $v$ and have a common compact support. By absolute convergence in \eqref{hhwave},
\[
 \mathcal A_n(b_{X,V})=\frac1{2\pi}\int_{-V}^V
                \widehat\psi_X(v)\mathcal A_n(b_v)\dd v .
\]
For the propagated test the multiplier is $\cos(t\log p)H_{X,V}(t)$. Thus the cosine addition formula gives
\[
 Y_{p,X,V}(N)=\frac1{2\pi}\int_{-V}^V\widehat\psi_X(v)Y_p(N,v)\dd v
             =\sum_i c_i\lambda_i(N)\delta_i(p)H_{X,V}(t_i).
\]
In particular all these quantities are determined by the original family of moments. The majorant $\sum_i |c_i|(|\lambda_i(pN)|+2|\lambda_i(N)|)$ is finite, and $|H_{X,V}(t)|\le\norm{\widehat\psi_X}_1/(2\pi)$. Fourier inversion and dominated convergence now give
\begin{equation}\label{hhsystem}
 Y_{p,X}(N):=\lim_{V\to\infty}Y_{p,X,V}(N)
       =\sum_{i\in I_X}\lambda_i(N)\delta_i(p)c_i,\qquad p\nmid N.
\end{equation}
For comparison, a direct time average in \eqref{hhdiff} gives, for every $\tau>0$,
\[
 \lim_{B\to\infty}\frac2B\int_0^B Y_p(N,v)\cos(v\tau)\dd v
   =\sum_{t_i=\tau} c_i\lambda_i(N)\delta_i(p).
\]
Indeed the average of twice the product of the two cosines tends to $\id_{t_i=\tau}$ and is bounded by two. Absolute convergence gives the limit. Summing over the distinct parameters up to $X$ gives \eqref{hhsystem} again. A multiple eigenvalue contributes a single sum, whose terms we shall separate by the Hecke operators.

\begin{theorem}[Recovery from the twisted moments]\label{hhlin}
For $r_X>0$ one can choose $r_X$ independent equations in \eqref{hhsystem} with $pN$ odd and square-free, using in all at most $2r_X-1$ primes outside any prescribed finite set. The choice depends only on the Laplace and Hecke eigenvalues. Here the moments are the limits in \eqref{qvtwist}. For $f\in C_c^\infty(X)$ the mean of $f$ and the moments $\mathcal A_n(b_v)$ determine $\Pj_\VV f$.
\end{theorem}

\begin{proof}
Fix $i\in I_X$. There are infinitely many primes $p$ with $\delta_i(p)\ne0$. Otherwise the Euler products of $L(w,u_i)$ and $\zeta(w+\ii t_i)\zeta(w-\ii t_i)$ agree outside a finite set. The omitted local factors are finite and nonzero on $\Re w=1$ by \eqref{goodbound}. Since $t_i>0$ and $\zeta(1+2\ii t_i)\ne0$, the second product has a pole at $w=1+\ii t_i$, contradicting entireness of the first. Choose such an odd prime $p_i$. For each $k\in I_X\setminus\{i\}$ choose a new odd prime $l_k\ne p_i$ with
\[
             \lambda_i(l_k)\ne\lambda_k(l_k).
\]
This is possible by strong multiplicity one \cite[Section~12.6]{goldbook}, since at level one $\lambda_i(l)$ determines the local factor at $l$. We can thus avoid any prescribed finite set of primes.

For $(N,p_i l_k)=1$ the difference $Y_{p_i,X}(l_kN)-\lambda_k(l_k)Y_{p_i,X}(N)$ is, by multiplicativity,
\[
  \sum_{j\in I_X}c_j\delta_j(p_i)\lambda_j(N)
                    \big(\lambda_j(l_k)-\lambda_k(l_k)\big).
\]
Thus the term in $c_k$ drops out. For two unknowns $c_i,c_k$ the choice $N=1$ already gives
\[
 Y_{p_i,X}(l_k)-\lambda_k(l_k)Y_{p_i,X}(1)
       =c_i\delta_i(p_i)(\lambda_i(l_k)-\lambda_k(l_k)).
\]

In general put $J_i=I_X\setminus\{i\}$ and $N_S=\prod_{k\in S}l_k$. Taking these differences successively for $k\in J_i$, starting at $N=1$, gives
\begin{equation}\label{hhleft}
 c_i=
 \frac{\displaystyle\sum_{S\subseteq J_i}(-1)^{|J_i|-|S|}
              \left(\prod_{k\in J_i\setminus S}\lambda_k(l_k)\right)
                     Y_{p_i,X}(N_S)}
      {\displaystyle\delta_i(p_i)
              \prod_{k\in J_i}(\lambda_i(l_k)-\lambda_k(l_k))}.
\end{equation}
Indeed, the coefficient of $c_j$ in the numerator is $\delta_j(p_i)\prod_{k\in J_i}(\lambda_j(l_k)-\lambda_k(l_k))$. This vanishes for $j\ne i$ and equals the denominator for $j=i$. In particular the system has rank $r_X$.

We can be more economical in our choice of primes. Suppose $r_X>0$. Let $W_0$ be the span of the rows $(p_i,1)$, $i\in I_X$, and retain a basis consisting of such rows. No coordinate vanishes identically on $W_0$. If the rows so far chosen span a proper subspace $W$, we claim that for some unused odd prime $l$ and some chosen row $(p,N)$, the row $(p,lN)$ lies outside $W$. Otherwise $W$ would be invariant under $D_l=\operatorname{diag}(\lambda_j(l))_{j\in I_X}$ for all but finitely many $l$. Choosing the $l_k$ as above among these primes, we find that
\[
 \prod_{k\in J_i}
 \frac{D_{l_k}-\lambda_k(l_k)I}{\lambda_i(l_k)-\lambda_k(l_k)}
\]
preserves $W$. This is the projection onto the $i$-th coordinate. Since $W_0\subset W$, every coordinate vector belongs to $W$, a contradiction. Each increase in rank costs one more prime. Hence the number of primes required is at most $r_X+(r_X-\dim W_0)\le 2r_X-1$. This count concerns the square subsystem. The explicit formula \eqref{hhleft} may use more primes as $i$ varies. At fixed $V$ the truncated right sides of the square subsystem require at most $2r_X$ averages of the form \eqref{qvtwist} with the two integrated tests above.

Having determined $c_i$ we obtain $\ip f{u_i}=c_i/(q_i\rho_i(1)K_b(t_i))$ for $q_i>0$. If $q_i=0$ the corresponding $c_i$ is zero.

It remains to recover the integral in \eqref{hhwave}. We take $n=1$ and subtract the cuspidal sum, which converges absolutely and uniformly in $v$. Thus
\[
 R(v)=\mathcal A_1(b_v)-\sum_i c_i\cos(vt_i)
     =\int_0^\infty G(t)\cos(vt)\frac{\dd t}{2\pi}.
\]
In fact $G\in L^2(0,\infty)$. To see this, shift the contour in
$K_{\ii t}(y)=\tfrac12\int_\R\e^{-y\cosh u+\ii tu}\dd u$
by $\ii(\pi/2-1/(1+t))$ for $t\ge1$. For $y$ in a compact subinterval of $(0,\infty)$ this gives $O(\e^{-\pi t/2}\log(2+t))$ by taking absolute values on the shifted line. Applying $(1+L)^A$ to $\beta$ before integration gives a further factor $(1+t^2)^{-A}$ for $K_b(t)$. Since $|\rho_t^\circ(1)|\ll_\eps \e^{\pi t/2}(1+t)^\eps$, the product $q(t)\rho_t^\circ(1)K_b(t)$ is bounded. The assertion follows from Plancherel for $F$.

For $\mathcal C G(v)=\int_0^\infty G(t)\cos(vt)\dd t$ we have $\mathcal C^2=(\pi/2)I$ on $L^2(0,\infty)$, by Fourier inversion of the even extension. Since $R=(2\pi)^{-1}\mathcal C G$, we obtain
\begin{equation}\label{hhcos}
 G(t)=4\lim_{W\to\infty}\int_0^W R(v)\cos(vt)\dd v
             \quad\text{in }L^2(0,\infty).
\end{equation}
For finite $W$ the right hand side is obtained by taking the moment at $n=1$ with seed $4\int_0^W b_v\cos(vt)\dd v$ and subtracting the corresponding cusp sum. The factor $D_b(t)=q(t)\rho_t^\circ(1)K_b(t)$ is nonzero almost everywhere. Hence
\[
 \widehat f(t)=\left(\int_X f\dd\mu\right)\widehat P_{h_0}(t)
     +\lim_{J\to\infty}\id_{\{t\le J,\ |D_b(t)|\ge1/J\}}
                 \frac{G(t)}{D_b(t)} .
\]
On the indicated set the norm of division by $D_b$ is at most $J$. As $J\to\infty$ the limit holds in every spectral Sobolev norm by dominated convergence, since $F$ is in the domain of every power of $\Delta$.
\end{proof}

\subsection{The truncation errors}
Set $\eta_{X,V}=(2\pi)^{-1}\int_{|v|>V}|\widehat\psi_X(v)|\dd v$. Fourier inversion gives $\sup_t|H_{X,V}(t)-\psi_X(t)|\le\eta_{X,V}\ll_{X,A} V^{-A}$ for every $A$. Thus
\[
 |Y_{p,X,V}(N)-Y_{p,X}(N)|\le
 \eta_{X,V}\sum_j|c_j\lambda_j(N)\delta_j(p)|.
\]
Let $B_X$ be the maximum of the sums on the right over the equations used. Suppose the two moments with seeds $b_{X,V}$ and $(b_{X,V})_{\log p}$ in $Y_{p,X,V}(N)$ are each known to within $\xi$. Their errors contribute at most $3\xi$ to each equation. If the data $\mathcal A_n(b_v)$ have uniform error at most $\eta$ for the indices and times used, we may take
\[
 \xi=\frac{\eta}{2\pi}\int_{-V}^V|\widehat\psi_X(v)|\dd v .
\]
Indeed the propagated moment uses the half sum of the two time translates under this integral. We obtain from \eqref{hhleft}
\[
 |\widetilde c_i-c_i|\le
 \frac{3\xi+B_X\eta_{X,V}}{|\delta_i(p_i)|}
 \prod_{k\in J_i}\frac{1+|\lambda_k(l_k)|}
 {|\lambda_i(l_k)-\lambda_k(l_k)|}.
\]
For $B_X$ we have by Cauchy--Schwarz
\[
 \sum_j|c_j\lambda_j(n)|\le(\sup_j q_j)\norm F_2\norm{P_{n,b}}_2,\qquad
 |\delta_j(p)|\le(p+1)/\sqrt p+2 .
\] For a square subsystem with matrix $A_X$ we have $\|\widetilde c-c\|_\infty\le\|A_X^{-1}\|_{\infty\to\infty}(3\xi+B_X\eta_{X,V})$. For $q_i>0$ the error in $\ip f{u_i}$ is at most the bound for $|\widetilde c_i-c_i|$ divided by $q_i|\rho_i(1)K_b(t_i)|$.

We first fix $X$ and the primes, let $T\to\infty$ in \eqref{qvtwist} for fixed $V$, and then let $V\to\infty$. In this order of limits we only need the moment asymptotics for fixed test functions. The dependence on the differences of Hecke eigenvalues is explicit in the bound above. In particular the argument gives no uniform bound for $\norm{A_X^{-1}}_{\infty\to\infty}$ as $X$ increases.

For the continuous part let $W$ be the upper limit in \eqref{hhcos}. If $\mathcal A_1(b_v)$ is known with uniform error $\xi_1$ on $0\le v\le W$, put
\[
 E_X=\xi_1+\sum_{i\in I_X}|\widetilde c_i-c_i|+\sum_{t_i>X}|c_i|.
\]
Then $|\widetilde R(v)-R(v)|\le E_X$ on this interval. By Cauchy--Schwarz, the tail in $E_X$ is bounded by $(\sup_i q_i)\norm{P_{1,b}}_2\norm{\id_{\{\Delta>1/4+X^2\}}f}_2$. On $t\le J$, $|D_b(t)|\ge1/J$, the error in the truncated cosine integral after division is at most $4WJ^{3/2}E_X$ in $L^2(\dd t)$. For fixed $W$ the convergence of the moments is uniform on $0\le v\le W$, since $v\mapsto P_{1,b_v}$ is continuous into $\mathcal S_0(X)$ and the forms in \eqref{szcov} are equicontinuous. A finite covering of this compact family reduces the assertion to pointwise convergence. Thus we take the limits in the order $T,V,X,W,J$, each tending to infinity with the later parameters fixed.

\subsection{Restriction to the odd forms}
The moment in \eqref{qvtwist} involves both parities. To express it in terms of the odd forms alone we apply \eqref{szapprox} with $\mathcal L(f)=\MM_j(f)$ for each missing $j$. By Lemma~\ref{oddtransfer} the spectral coefficients of this functional vanish almost everywhere on $\{d=0\}$. Thus for any approximating sequence $p_a=\sum_n c_{a,n}\lambda_x(n)$ we have
\[
 \MM_j(f)=\lim_{a\to\infty}\lim_{\eps\downarrow0}
        \sum_n c_{a,n}H_{n,\eps}^*(f).
\]
The $p_a$ may be chosen independently of $f$, for example by enumerating the polynomials with coefficients in $\Q(\ii)$ and taking the first with error less than $1/a$ in \eqref{szapprox}. At each $T$ only finitely many $\MM_j(f)$ have to be supplied in this way. We take the limits in $\eps$ and $a$ at this fixed $T$ before passing to the variance limit.
For $f$ smooth of compact support, replacing the inner limit by $\sum_n c_{a,n}H_{n,U}(f)$ introduces an error $O_{K,\psi}(\norm f_{C^1}U^{-1/3}\sum_n |c_{a,n}| n^{11/2})$ by \eqref{momenterror} when all odd forms are used. The contribution of any fixed finite set of omitted forms tends to zero by \eqref{fullaverage}.

\begin{proof}[Proof of Theorems~\ref{introcompact} and~\ref{main}]
For $f\in C_c^\infty(X)$ the mean is determined by Section~\ref{first}. The preceding argument gives the left hand side of \eqref{qvtwist} from the odd forms, and Theorem~\ref{hhlin} now determines $\Pj_\VV f$. Alternatively one may apply Proposition~\ref{szprop} to cusp forms and incomplete Eisenstein series separately.

For $f\in H^2(X)$, Lemma~\ref{oddtransfer} gives the constant and continuous projections as well as the covariances in \eqref{sztest} for fixed $R\ge t_i$. Applying \eqref{szratio} with this finite $R$ gives $\ip f{u_i}$ whenever $q_i>0$. Conversely, every square is orthogonal to the odd subspace by reflection and to $\ZZ$ by Watson's formula, as in the proof of Lemma~\ref{oddtransfer}. This gives \eqref{kernel} for both families.
\end{proof}

There is a direct proof of the uniqueness assertion which is independent of the variance calculation. If $h\in\VV$, the functional $f\mapsto\ip f h$ has coefficient $b(\alpha)=\overline{\widehat h(\alpha)}$ in \eqref{szapprox}. This coefficient vanishes almost everywhere on $\{d=0\}$ by \eqref{constant}, \eqref{cuspd}, \eqref{cuspperiod} and \eqref{continuous}. Thus the functional belongs to $\mathcal U$. Taking all such $h$ gives $\Pj_\VV f$ from the odd squares for $f\in H^2(X)$. Reflection and Watson's formula give the reverse inclusion in \eqref{kernel}. The variance calculation gives in addition the individual weights in \eqref{qvtwist} and the inversion by finite systems.

We note a consequence of compact support. If only finitely many even $u_i$ have $L(1/2,u_i)=0$, every member of $\ZZ$ is real analytic. One of compact support vanishes on a neighbourhood of the cusp and hence identically. Thus finiteness alone would give uniqueness for even $f\in C_c^\infty(X)$.

\subsection{Square roots}
Suppose $f=g^2$ with $g$ smooth, nonnegative and of compact support. One might try to expand $g$ first. If $g_{\le T}=c+\sum_i b_i u_i+g_{{\rm cont},T}$ is its spectral truncation, the terms in $\MM_j(g_{\le T}^2)$ which do not involve $g_{{\rm cont},T}$ are
\[
       c^2+2c\sum_i b_i\int_X u_i u_j^2\dd\mu+
                  \sum_{i,k}b_i b_k\int_X u_i u_k u_j^2\dd\mu .
\]
The last sum already involves four forms. Expanding $f$ itself gives instead the linear relation \eqref{wholeobs} involving triple products.

Positivity by itself has little bearing on uniqueness. If $b$ is a nonnegative smooth bump supported in a ball disjoint from its reflection, $b^2$ and $(b\circ\iota)^2$ give the same integrals. For even functions the same question concerns $\ZZ$. Suppose there is a nonzero real $h\in C_c^\infty(X)\cap\ZZ$. Choose an even nonnegative $b\in C_c^\infty(X)$ equal to one on $\supp h$. Then $(b+\eta h)^2$ and $(b-\eta h)^2$ have smooth nonnegative square roots for small $\eta>0$ and differ by $4\eta h$.

As for the error in truncation, the spectral theorem gives
\[
 \norm{\id_{\{\Delta>1/4+T^2\}}f}_2
      \le(1+1/4+T^2)^{-A}\norm{(1+\Delta)^A f}_2
                \qquad(A\ge0).
\]
The same bound holds for $g$ and $\Pj_\VV f$. Pairing the tail with $u_j^2$ costs a factor of at most $\norm{u_j}_4^2$. Note that the part of the continuous spectrum with $|t|\le T$ is still infinite dimensional. This is why we removed the integral before forming the finite system.

When $f$ is determined, passage to its square root is immediate. For a real approximation $h$ to $f$ we have
\[
        \norm{\sqrt{\max(h,0)}-\sqrt f}_2^2
           \le \norm{h-f}_1\le v_X^{1/2}\norm{h-f}_2 .
\]
Thus an error in $L^2$ which decays faster than any power of $T$ has the same property after taking square roots.

\subsection{An example in the cusp}
There are simple classes of even functions for which no hypothesis on central values is needed. Consider, for instance, a function supported in the strip $y>1$ of the form
\[
              h_0(y)+h_n(y)\cos(2\pi n x),\qquad
              h_0,h_n\in C_c^\infty((1,\infty)),
\]
where $n>0$ is fixed. Every cusp form has zero horizontal mean. Thus the horizontal mean of $\Pj_\VV f$ in this strip gives $h_0$. On subtracting this term, the continuous coefficient at $s=1/2+\ii t$ is
\[
 \frac{2n^{-\ii t}\sigma_{2\ii t}(n)}{\Lambda(1-2\ii t)}
             \int_1^\infty h_n(y)y^{-3/2}K_{\ii t}(2\pi n y)\dd y.
\]
Here $\sigma_v(n)=\sum_{d\mid n}d^v$. The formula follows by horizontal integration of the Eisenstein Fourier expansion \cite{goldfeld}. The prefactor is nonzero almost everywhere. The integral is the cosine transform in $v$ of
\[
                   \int_1^\infty h_n(y)y^{-3/2}
                                  \e^{-2\pi ny\cosh v}\dd y .
\]
This follows from the exponential integral for $K_{\ii t}$ and Fubini's theorem. By cosine inversion we know the Laplace transform of $h_n(y)y^{-3/2}$ on a real ray, and hence everywhere by analytic continuation. Uniqueness of the Laplace transform gives $h_n$. Examples with a smooth square root are $f=\eta(y)^2(1+a\cos(2\pi nx))$ with $|a|<1$ and $\eta\ge0$ smooth of compact support in $(1,\infty)$.

\section{Zeta zeros and Eisenstein series}\label{zetasec}
We begin the proof of Theorem~\ref{dirthm} with $N=1$ and $\chi=1$. In this case we can restrict the family to the odd forms. Write $\strip=\{s\in\C:0<\Re s<1\}$.

\begin{theorem}[Zeta zeros and common orthogonality]\label{order}
Suppose $0<\Re s<1$, $s\ne1/2$, and $E(\cdot,s)$ is regular. Then
\begin{equation}\label{iff}
\begin{aligned}
 \zeta(s)=0
   &\iff \ip{u_j^2}{E(\cdot,s)}=0 &&\text{for every }j\\
   &\iff \ip{u_j^2}{E(\cdot,s)}=0 &&\text{for every odd }u_j .
\end{aligned}
\end{equation}
In particular, \eqref{iff} holds throughout $1/2\le\Re s<1$ apart from $s=1/2$. At $s=1/2$ and at a pole of $E$ we replace the value of $E$ by its first nonzero Laurent coefficient. The equivalences remain valid on omitting any finite set of forms.
\end{theorem}

The order of a zero can also be read off from the periods. To work with meromorphic functions of the parameter, we put
\[
 I_j(s)=\overline{\ip{u_j^2}{E(\cdot,s)}}
       =\ip{u_j^2}{E(\cdot,\bar s)}
       =\MM_j(E(\cdot,s)).
\]
Counting poles negatively, we have for every $s_0\in\strip$ the following refinement of Theorem~\ref{order}.
\begin{equation}\label{exact}
 \min_{j\ {\rm odd}}\ord_{s_0}I_j
 =\min_j\ord_{s_0}I_j
 =\ord_{s=s_0}\frac{\zeta(s)}{\zeta(2s)} .
\end{equation}
At $s=1/2$ the Eisenstein series is identically zero in the space variable, whereas $\zeta(1/2)\ne0$. Thus the relevant period is that of $\partial_s E(\cdot,1/2)$.

Suppose that $\rho$ is a zeta zero in $\strip$ of multiplicity $m$ and that $E$ is regular there. The functions $\partial_s^rE(\cdot,\rho)$ are orthogonal to all the squares for $0\le r<m$, but infinitely many odd forms have a nonzero period against the derivative of order $m$.

For the full family, Rankin--Selberg unfolding reduces the question to nonvanishing in the symmetric-square family. We give the argument in Sections~\ref{rssection} and~\ref{firstmom}, treating the critical line in Section~\ref{critline}. For the odd forms we use the contribution of the cusp in the pre-trace formula. This argument, given in Sections~\ref{smallsec} and~\ref{jumpsection}, yields the more general result below.

\subsection{Eisenstein series on vertical segments}
An isolated zero has no effect on inversion in the continuous spectrum with respect to Plancherel measure. Its multiplicity enters as soon as we allow distributions as spectral coefficients.

Recall that $E_s=\varphi(s)E_{1-s}$, with $\varphi(1/2)=-1$. On finitely many vertical segments in $\strip$ take compactly supported distributions $A_c$ in the variable $t$. We write $A_c[g]$ for the action on a smooth function $g$ and consider
\begin{equation}\label{packet}
 F(z)=b(z)+\sum_c A_c\big[t\mapsto E(z,c+\ii t)\big],
                        \qquad b\in L^\infty(X).
\end{equation}
We assume that the series is regular on the supports of the distributions. At a pole the Laurent coefficients can be expressed in terms of the series on the reflected line, as in Section~\ref{rssection}.

Let $\mathcal R(t)=-t$ and $\varphi_c(t)=\varphi(c+\ii t)$. For $c<1/2$ we move the distribution to $1-c$, adding $\mathcal R_*(\varphi_c A_c)$ to the distribution already there. On the critical line we replace $A_{1/2}$ by
\begin{equation}\label{scatreduction}
 \tfrac12\big(A_{1/2}+\mathcal R_*(\varphi_{1/2}A_{1/2})\big).
\end{equation}
Here $(\mathcal R_*A)[g]=A[g\circ\mathcal R]$. The functional equation leaves $F$ unchanged under these operations. Since $\varphi(s)\varphi(1-s)=1$, the operator in \eqref{scatreduction} is a projection. It annihilates $\delta_0$, as it must since $E(\cdot,1/2)$ vanishes identically. We continue to write $A_c$ for the reduced amplitudes, now with $1/2\le c<1$ and $|t|\le R$ for some $R>0$.

\begin{theorem}\label{packetthm}
For each reduced line, the periods of \eqref{packet} against the squares of the odd forms determine explicitly the distribution
\[
                         \zeta(c+\ii t)A_c(t).
\]
In particular, all these periods vanish if and only if the corresponding periods of $b$ vanish and each reduced amplitude is of the form
\begin{equation}\label{null}
 A_c=\sum_{\substack{\rho=c+\ii\gamma,\ |\gamma|\le R\\\zeta(\rho)=0}}
           \ \sum_{0\le r<m_\rho} a_{\rho,r}\,\delta_{\gamma}^{(r)},
                  \qquad m_\rho=\ord_\rho\zeta .
\end{equation}
On the critical line the sum is subject to $A_{1/2}=\mathcal R_*(\varphi_{1/2}A_{1/2})$. The same description of the kernel holds for the full family, with the corresponding condition on $b$. In either case one may omit finitely many forms.
\end{theorem}

Thus the reduced integrable amplitudes are determined almost everywhere. A single point mass at a zeta zero on the critical line gives zero periods. Under \eqref{scatreduction} it gives a pair of point masses at opposite parameters. The compact intervals restrict the parameters of the Eisenstein series. The inversion uses the periods against all the odd squares up to any fixed finite deletion and requires analytic continuation. We obtain no stability estimate for this step.

\begin{corollary}
Let $F$ be given by \eqref{packet} with $b=f\in C_c^\infty(X)$. The odd squares and the full family have the same kernel on this class. Either family determines $\Pj_\VV f$ and the reduced amplitudes modulo \eqref{null}. The kernel consists of the sums for which $f$ satisfies \eqref{kernel} and the reduced amplitudes satisfy \eqref{null}.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{packetthm} to the difference of two such sums with the same periods. The difference of the packets has the form \eqref{null}, hence is orthogonal to every square. Theorem~\ref{main} now applies to the compactly supported difference. For the inversion, take any solution of the multiplication equations for the amplitudes and subtract its periods. The periods that remain are independent of the choice of solution.
\end{proof}

\section{Rankin--Selberg factorization and the zero criterion}\label{rssection}
In the normalization of Section~\ref{surface} we compute the common factor of the periods for the full family in Theorem~\ref{order}.

\subsection{The individual periods}
The standard Fourier expansion and functional equation \cite{goldfeld} give
\begin{equation}\label{econstant}
  E(z,s)=y^s+\varphi(s)y^{1-s}+R(z,s),\qquad
  E(z,s)=\varphi(s)E(z,1-s).
\end{equation}
The nonconstant part has zero horizontal mean and decays exponentially in the cusp, as do its $s$-derivatives of any fixed order, locally uniformly away from the poles. Its first Fourier coefficient is $\frac{2\sqrt y}{\La(2s)}K_{s-1/2}(2\pi y)$.
The Bessel function does not vanish identically in $y$, so this coefficient has the same order as $1/\La(2s)$. For $0<\Re s_0<1/2$ the factor $\La(2s_0-1)=\La(2-2s_0)$ is finite and nonzero. The functional equation and the first Fourier coefficient therefore show that $E$ has a pole of order $d$ whenever $\zeta(2s)$ has a zero of order $d$ there. For $1/2\le\Re s_0<1$ regularity follows from the Euler product and the classical zero-free line for $\zeta$.

At $s_0=1/2$ the constant terms cancel and all the nonconstant coefficients vanish. The first Fourier coefficient shows that the zero is simple, since $1/\La(2s)$ has a simple zero there. In general put
\[
 d(s_0)=\ord_{s=s_0}\zeta(2s),\qquad
 U_{s_0}(z)=\lim_{s\to s_0}(s-s_0)^{d(s_0)} E(z,s).
\]
Then $U_{s_0}$ is the leading Laurent coefficient. At a regular point other than $1/2$ this is $E(z,s_0)$. At the center $d=-1$ and $U_{1/2}=\partial_s E(\cdot,1/2)$. At a pole, \eqref{econstant} expresses it as a nonzero multiple of $E(z,1-s_0)$. Expanding both factors on the right of \eqref{econstant} expresses the higher Laurent coefficients as finite linear combinations of derivatives of the reflected series.

On compact subsets of the regular locus in $\strip$ the series and its derivatives of each fixed order have bounded $L^1(X)$ norms. Indeed the powers of $y$ in the constant term, even with fixed powers of its logarithm, are integrable against $\dd y/y^2$ in the cusp, and $R$ decays exponentially. This also gives an integrable majorant for each packet in \eqref{packet}, so that it belongs to $L^1$. The periods against $u_j^2$ converge absolutely by cuspidality.

Write $u_j=\sqrt y\sum_{n\ne0}\rho_j(n)K_{\ii t_j}(2\pi|n|y)\e^{2\pi\ii nx}$, with Laplace eigenvalue $1/4+t_j^2$ and $\rho_j(n)=\rho_j(1)\lambda_j(n)$ for $n>0$. Unfolding for $\Re s>1$ gives
\begin{equation}\label{rs}
 I_j(s)=\frac{|\rho_j(1)|^2}{4}\,
       \frac{\La(s)\La(s,\sym^2 u_j)}{\La(2s)}.
\end{equation}
Indeed by the Hecke relations the Dirichlet series of $|\lambda_j(n)|^2$ is $\zeta(s)L(s,\sym^2 u_j)/\zeta(2s)$. The Mellin integral
\[
 \int_0^\infty K_{\ii t}(v)^2v^{s-1}\dd v
 =\frac{2^{s-3}}{\Gamma(s)}\Gamma(s/2)^2
                   \Gamma(s/2+\ii t)\Gamma(s/2-\ii t)
\]
follows on inserting the exponential representation of each Bessel function and evaluating the resulting gamma and beta integrals. The positive and negative frequencies contribute equally. The gamma factor of the symmetric square is
$\pi^{-3s/2}\Gamma(s/2)\Gamma(s/2+\ii t_j)\Gamma(s/2-\ii t_j)$.
With the order of the arguments in \eqref{iff} we therefore have
\[
 \ip{u_j^2}{E(\cdot,s)}
 =\frac{|\rho_j(1)|^2}{4}
       \frac{\La(\bar s)\La(\bar s,\sym^2 u_j)}{\La(2\bar s)} .
\]
Here $s\mapsto\bar s$ comes from $E(z,\bar s)=\overline{E(z,s)}$. For continuation and differentiation we use \eqref{rs}. By Gelbart--Jacquet \cite{gj} the completed symmetric-square $L$-function is holomorphic in $\strip$. Hence
\begin{equation}\label{periodorders}
 \ord_{s_0}I_j
  =\ord_{s_0}\zeta-d(s_0)+\ord_{s=s_0}L(s,\sym^2 u_j).
\end{equation}
The gamma factors are regular and nonvanishing throughout $\strip$.

\subsection{Reduction to symmetric-square nonvanishing}
\begin{proposition}[Nonvanishing at a prescribed point]\label{nv}
For each $s\in\strip$ there are infinitely many level-one Hecke--Maass forms for which
\[
                         L(s,\sym^2 u_j)\ne0.
\]
\end{proposition}
\begin{proof}
For $1/2<\Re s<1$ this is Theorem~\ref{off}, and for $\Re s=1/2$ it is Theorem~\ref{critical}. For $0<\Re s<1/2$ we apply the functional equation of the symmetric square at $1-s$. The gamma factors are finite and nonzero in the open strip since the $t_j$ are real. The two estimates sum over both parities.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{order} for the full family]
Let $m=\ord_{s_0}\zeta$. Proposition~\ref{nv} and \eqref{periodorders} give $\min_j\ord_{s_0}I_j=m-d(s_0)$ after any finite deletion. Since $\overline{\ip{u_j^2}{U_{s_0}}}
       =\lim_{s\to s_0}(s-s_0)^{d(s_0)} I_j(s)$,
the periods on the left vanish for all remaining $j$ if and only if $m>0$. This gives the first equivalence of \eqref{iff}, including the assertion about Laurent coefficients. We return to the odd forms in Section~\ref{jumpsection}.
\end{proof}

\begin{remark}[The point $s=1/2$]
At the center all the periods $\ip{u_j^2}{E(\cdot,1/2)}$ vanish since $E(\cdot,1/2)=0$. On the other hand the alternating series for zeta gives $\zeta(1/2)\ne0$. Hence infinitely many $j$ satisfy $\ip{u_j^2}{\partial_s E(\cdot,1/2)}\ne0$.
For $s=1/2+\ii\tau$ and $\tau\ne0$ the criterion involves $E(\cdot,s)$ itself.
\end{remark}

\section{The first moment of the symmetric square}\label{firstmom}
In proving Proposition~\ref{nv} we average the symmetric-square factor in \eqref{rs} with $\La(s)/\La(2s)$ removed, since the prescribed point may itself be a zero of $\zeta$. We start with Balkanova's form of the Kuznetsov formula \cite[Lemma~3.2, (3.4)]{ba}. Of the three ranges $n=1$, $n=2$ and $n\ge3$, only the term of discriminant zero contributes a second main term. The contribution from $n=2$ on $\Re s=1/2$ has the same order as the diagonal.

\subsection{Normalization and the right half of the strip}
Write $L_j(s)=L(s,\sym^2 u_j)$ and
\[
 \alpha_j=\frac{|\rho_j(1)|^2}{\cosh(\pi t_j)}
          =\frac{2}{L_j(1)},\qquad
 \mathfrak M(s;h)=\sum_j\alpha_j h(t_j)L_j(s).
\]
For the second equality take residues in \eqref{rs} at $s=1$. The residue of $E(z,s)$ is $3/\pi$, whence $\operatorname{Res}_{s=1}I_j(s)=3/\pi$ by our normalization. Also $\operatorname{Res}_{s=1}\La(s)=1$, $\La(2)=\pi/6$ and the gamma factor of the symmetric square at one is $1/\cosh(\pi t_j)$. We take $t_j>0$ and include both parities.

With $G=\sqrt T$ we smooth the characteristic function of the dyadic interval by a Gaussian,
\begin{equation}\label{realw}
 w_T(r)=\frac1{\sqrt\pi G}\int_T^{2T}
                   \exp\big(-(r-K)^2/G^2\big)\dd K,\qquad
 M_T(s)=\mathfrak M(s;w_T).
\end{equation}
\begin{theorem}\label{off}
For fixed $s=\sigma+\ii\tau$ with $1/2<\sigma<1$ and any $\eps>0$,
\begin{equation}\label{offeq}
 M_T(s)=\frac{3\zeta(2s)}{\pi^2}T^2
     +O_{s,\eps}\big(T^{3-2\sigma+\eps}\big).
\end{equation}
Consequently infinitely many $L_j(s)$ are nonzero.
\end{theorem}
We retain the term of order $T^{3-2\sigma}$ in the calculation, as we shall need it on the critical line.

For a fixed sufficiently large integer $N\ge10$, put
\begin{equation}\label{evenh}
 q_N(r)=\prod_{k=0}^{N-1}\frac{r^2+(k+1/2)^2}{r^2+100N^2},
 \qquad h(r)=h_T(r)=q_N(r)\big(w_T(r)+w_T(-r)\big).
\end{equation}
This even function decreases rapidly in $|\Im r|\le N$ and vanishes at $\pm\ii(k+1/2)$ for $0\le k<N$. For $0\le c\le5$ and each integer $j\ge0$ we have
\begin{equation}\label{smoothbound}
 \int_\R |h^{(j)}(u-\ii c)|\dd u\ll_{j,N}TG^{-j}.
\end{equation}
Outside $T/2\le|u|\le3T$ these derivatives are $O_{j,A,N}((T+|u|)^{-A})$ for every $A$. Indeed a derivative of order $j$ of the Gaussian is $O_j(G^{-j})$ times a Gaussian of twice the variance. The derivatives of $q_N$ of order $k$ on this interval are $O_{k,N}(T^{-k})$. Integration in $u$ and $K$ gives \eqref{smoothbound}. Moreover
\begin{equation}\label{H0}
 H_0=\int_\R rh(r)\tanh(\pi r)\dd r=3T^2+O_N(1),
\end{equation}
since $q_N(r)=1+O_N(r^{-2})$ at infinity and $2\int_\R rw_T(r)\dd r=2\int_T^{2T}K\dd K$.

Uniformly on compact subsets of $0<\sigma<1$,
\begin{equation}\label{remq}
 M_T(s)=\mathfrak M(s;h)+O_\eps(T^{2-\sigma+\eps}).
\end{equation}
The implied constants here and below may depend on the compact set and on $N$. By \cite{hl}, $\alpha_j\ll_\eps(1+t_j)^\eps$. For the remaining factor it suffices to use $L_j(s)\ll_\eps (1+t_j)^{2-\sigma+\eps}$. Indeed on $\Re s=2+\delta$ the series $\zeta(2s)\sum_{n\ge1}\lambda_j(n^2)n^{-s}$ is uniformly bounded, since $|\lambda_j(n^2)|\le\sigma_1(n^2)/n$. On $\Re s=-1-\delta$ the functional equation and Stirling give $O_\delta((1+t_j)^{3+2\delta})$ up to a polynomial in the height. Convexity in the strip gives the asserted bound on taking $\delta$ small. The Weyl bound $O(T^2)$ and the estimate $1-q_N=O_N(T^{-2})$ now give the required error in the range of the weight. Outside this range we use Gaussian decay. The same estimates give locally normal convergence of the smoothed spectral sums.

\subsection{Continuation of the moment formula}
We shall use Zagier's series
\[
 \mathcal L_D(s)=\frac{\zeta(2s)}{\zeta(s)}
 \sum_{q\ge1}q^{-s}\#\{x\bmod 2q:x^2\equiv D\bmod4q\},
\]
initially in a right half-plane. The degenerate case is $\mathcal L_0(s)=\zeta(2s-1)$. For $D=d l^2$ with fundamental discriminant $d\ne1$ we have the factorization \cite[(2.6)]{bf}
\[
 \mathcal L_D(s)=L(s,\chi_d)
   \sum_{fr=l}f^{1-2s}\sum_{a\mid r}\mu(a)\chi_d(a)a^{-s}.
\]
For $n\ge3$ the discriminant $n^2-4$ lies strictly between $(n-1)^2$ and $n^2$. Hence $\mathcal L_{n^2-4}$ is holomorphic in $\Re s>0$ and is $O((1+n)^5)$ there on compacta. Indeed periodicity bounds the character sums by $|d|$, whence $L(s,\chi_d)\ll |d|$ by partial summation. The trivial bound $O(l^3)$ for the divisor sum suffices. The two fixed discriminants $-3,-4$ likewise give holomorphic functions in this region.

In the notation of \cite[Lemma~2.2 and (3.2)]{ba} let
\begin{align}
 \widehat\phi(w)&=\frac{2^w\ii}{\pi}\int_\R
 \frac{rh(r)}{\cosh(\pi r)}
 \frac{\Gamma(w/2+\ii r)}{\Gamma(1-w/2+\ii r)}\dd r,
                  && 0<\Re w<3/2,\label{phihat}\\
 \mathcal I(s;n)&=\frac1{\pi\ii}\int_{(-9)}
 \widehat\phi(w)\Gamma(1-s-w)\sin\big(\pi(s+w)/2\big)
                  (n/2)^w\dd w .\label{Idef}
\end{align}
We orient vertical contours upwards. To continue \eqref{phihat} we move the contour to $r=u-5\ii$. The zeros of the test cancel the poles of the reciprocal of $\cosh(\pi r)$ that we cross. The poles of the gamma factor in the numerator lie above the original contour for $\Re w>0$. On the new contour we can take $\Re w=-9$. For fixed $T$, \cite[Lemma~2.2]{ba} gives $\widehat\phi(-9+\ii v)\ll_h (1+|v|)^{-10}$. The product of the remaining gamma and sine factors is $O((1+|v|)^{9+1/2-\sigma})$. It follows that $\mathcal I(s;n)\ll_h n^{-9}$ locally uniformly in $1/2<\sigma<2$. This gives normal convergence of the series below in this strip away from the indicated poles.

For $1/2<\sigma<1$ we obtain
\begin{align}
 \mathfrak M(s;h)
   ={}&\frac{\zeta(2s)}{\pi^2}H_0
       -\frac{\zeta(s)}{\pi}\int_\R
       \frac{\zeta(s+2\ii r)\zeta(s-2\ii r)}{|\zeta(1+2\ii r)|^2}
                           h(r)\dd r \notag\\
     &-2\frac{\zeta(2s-1)}{\zeta(2-s)}
             h\big((1-s)/(2\ii)\big)
       +(4\pi)^{s-1}\widehat\phi(1-s)\mathcal L_{-4}(s) \notag\\
     &+(2\pi)^{s-1}\sum_{n\ge1} n^{s-1}
                  \mathcal L_{n^2-4}(s)\mathcal I(s;n).
                    \label{unsplit}
\end{align}
Balkanova's identity \cite[Lemma~3.2]{ba} gives this formula without the residue term for $3/2<\sigma<2$. To account for that term, put $z=2\ii r$ in the continuous integral. With respect to $\dd z/(2\pi\ii)$ its integrand is
\[
     \frac{\zeta(s)\zeta(s+z)\zeta(s-z)}
          {\zeta(1+z)\zeta(1-z)}h\big(z/(2\ii)\big).
\]
We cross $\Re s=1$ at a nonreal point. The poles $z=1-s$ and $z=s-1$ exchange sides, and the denominator is regular and nonzero in a neighborhood of the crossings. We keep the first pole on the left and the second on the right. On returning to the imaginary axis we must add the residue at $1-s$ and subtract that at $s-1$. By evenness their difference is twice $\zeta(2s-1)h((1-s)/(2\ii))/\zeta(2-s)$. The continuous integral occurs with a minus sign, as in \eqref{unsplit}. The identity theorem completes the continuation. We note in particular that for $n=2$ the factor $(2\pi)^{s-1}2^{s-1}=(4\pi)^{s-1}$ multiplies $\zeta(2s-1)\mathcal I(s;2)$.

\subsection{The three ranges of the transform}
We now continue to $0<\sigma<1$. The integral on the line $-9$ in \eqref{Idef} was justified for $\sigma>1/2$. We shall first transform it for $1/2<\sigma<1$ and then continue the resulting expressions by local uniformity. The continuous integral in \eqref{unsplit} is $O_\eps(T^{2-\sigma+\eps})$ by convexity for zeta and the bound $1/\zeta(1+2\ii r)\ll\log(2+|r|)$ for $|r|\ge1$. The Gaussian makes the residue term negligible. In \eqref{phihat} at $w=1-s$ the factor $1/\cosh(\pi r)$ decays exponentially for large real $|r|$, while the gamma quotient grows at most polynomially. Thus the term of discriminant $-4$ is $O_A(T^{-A})$.

\medskip\noindent
\textit{The range $n\ge3$.}
Set $a=(1-s)/2+\ii r$, $b=1-s/2+\ii r$, $d=1+2\ii r$. The formula of \cite[Lemma~3.3]{ba} gives
\begin{align*}
 \mathcal I(s;n)=\frac{2^{2-s}\ii}{\pi^{3/2}}
 \int_\R &\frac{rh(r)\sin(\pi(s/2-\ii r))}{\cosh(\pi r)}
       (2/n)^{2\ii r}\\
 &\quad\cdot \frac{\Gamma(a)\Gamma(b)}{\Gamma(d)}
          {}_2F_1(a,b;d;4/n^2)\dd r .
\end{align*}
Here $4/n^2<1$. Since $\Re b>0$ and $\Re(d-b)>0$ on the real line, Euler's integral gives
\[
 \frac{\Gamma(b)}{\Gamma(d)}{}_2F_1(a,b;d;4/n^2)
 =\frac{1}{\Gamma(d-b)}
 \int_0^1 y^{b-1}(1-y)^{d-b-1}(1-4y/n^2)^{-a}\dd y .
\]
Define
\begin{align*}
 A_s(y,n)&=y^{-s/2}(1-y)^{s/2-1}(1-4y/n^2)^{(s-1)/2},\\
 V_s(r)&=\frac{\sin(\pi(s/2-\ii r))}{\cosh(\pi r)}
                  \frac{\Gamma((1-s)/2+\ii r)}{\Gamma(s/2+\ii r)},\\
 R_n(y)&=\frac{y(1-y)}{n^2/4-y}.
\end{align*}
Then
\[
 \mathcal I(s;n)=\frac{2^{2-s}\ii}{\pi^{3/2}}
 \int_0^1 A_s(y,n)\int_\R rh(r)V_s(r)
                       R_n(y)^{\ii r}\dd r\dd y .
\]
The bound $\int_0^1|A_s|\dd y\ll1$ and the Gaussian justify the interchange of integrations. We move the inner contour to $r=u-5\ii$. The poles of the numerator gamma factor lie above the real axis, and $q_N$ cancels the poles encountered in the shift. Stirling's formula with derivatives gives $\partial_u^j V_s(u-5\ii)\ll_j(1+|u|)^{1/2-\sigma-j}$.
By \eqref{smoothbound} the $m$th derivative of $(u-5\ii)h(u-5\ii)V_s(u-5\ii)$ has $L^1$ norm $O_m(T^{5/2-\sigma}G^{-m})$. Since $0<R_n(y)\le1/(n^2-4)\le1/5$, the phase has derivative bounded away from zero. Integrating by parts $m$ times in $u$ yields $\mathcal I(s;n)\ll_m n^{-10}T^{5/2-\sigma}G^{-m}$.
The saving $n^{-10}$ from $R_n(y)^5$ gives a summable majorant even after multiplication by $n^{s-1}\mathcal L_{n^2-4}(s)$. Hence the sum over $n\ge3$ continues holomorphically across $\sigma=1/2$ and is $O_A(T^{-A})$ for every $A$ on taking $m$ sufficiently large.

\medskip\noindent
\textit{The term $n=1$.}
Put $a_0=(1-s)/2$ and $g_s(u)=(\cosh u+1/2)^{-2a_0}+(\cosh u-1/2)^{-2a_0}$. We recognize the $r$-dependent hypergeometric product in \cite[Lemma~3.5, (3.8)]{ba} as a Fourier transform,
\begin{align*}
 \int_\R g_s(u)\e^{2\ii ru}\dd u
  ={}&\frac{2^{2a_0}\Gamma(a_0+\ii r)\Gamma(a_0-\ii r)}
                {\Gamma(2a_0)}\\
   &\quad\cdot {}_2F_1(a_0+\ii r,a_0-\ii r;1/2;1/4).
\end{align*}
To see this expand in powers of $1/(2\cosh u)$, of modulus at most $1/2$. The odd powers cancel. In each even term the substitution $v=\exp(2u)$ gives the beta integral for $(\cosh u)^{-2a_0-2k}$. An integrable multiple of $(\cosh u)^{\sigma-1}$ majorizes the expansion. All derivatives of $g_s$ decay exponentially, so the right side is $O_m((1+|r|)^{-m})$ for every $m$. The remaining factor depending on $r$ is $rh(r)\cos(\pi(s/2+\ii r))/\cosh(\pi r)$, which is $O(|rh(r)|)$. The rapid decay of $h$ off the dyadic interval and the choice $m>A+2$ now give $\mathcal I(s;1)\ll_A T^{-A}$.

\medskip\noindent
\textit{The term $n=2$.}
Here the argument of the hypergeometric function is one. For $\sigma>1/2$ we may sum by Gauss's formula, since $d-a-b=s-1/2$. Following \cite[Lemma~3.4]{ba}, put
\[
 R_s^*(r)=
 \frac{\Gamma((1-s)/2+\ii r)\Gamma(1-s/2+\ii r)}
      {\Gamma(s/2+\ii r)\Gamma((1+s)/2+\ii r)} .
\]
This gives
\begin{equation}\label{endpoint}
 \mathcal I(s;2)=
 \frac{2^{2-s}\ii\Gamma(s-1/2)}{\pi^{3/2}}
 \int_\R rh(r)\frac{\sin(\pi(s/2-\ii r))}{\cosh(\pi r)}
                      R_s^*(r)\dd r .
\end{equation}
The right side is meromorphic in $0<\sigma<1$. Together with the preceding estimates this continues \eqref{unsplit} to the strip. The apparent pole at $s=1/2$ is removable since the spectral side is holomorphic there.

\subsection{The two leading terms}
Put
\[
  X_\infty(s)=\pi^{3s-3/2}
       \frac{\Gamma((1-s)/2)}{\Gamma(s/2)},\qquad
  J(s)=\int_1^2 v^{2-2s}\dd v .
\]
We work on compact subsets of $0<\sigma<1$ avoiding $s=1/2$. Writing $\nu=\operatorname{sgn}(r)$ for $|r|\ge1$ and taking $\arg(\ii r)=\nu\pi/2$, we obtain from Stirling's formula and the exponential expansion of the sine
\[
 R_s^*(r)=(\ii r)^{1-2s}\big(1+O(|r|^{-1})\big),\qquad
 \frac{\sin(\pi(s/2-\ii r))}{\cosh(\pi r)}
 =-\ii\nu\,\e^{\ii\nu\pi s/2}+O(\e^{-2\pi|r|}).
\]
Pairing $r$ and $-r$ in \eqref{endpoint}, the coefficient of $\int_0^\infty r^{2-2s}h(r)\dd r$ in $(4\pi)^{s-1}\zeta(2s-1)\mathcal I(s;2)$ is
\begin{align*}
 2^{s+1}\pi^{s-5/2}\Gamma(s-1/2)\sin(\pi s/2)\zeta(2s-1)
       =\frac2{\pi^2}X_\infty(s)\zeta(2-2s).
\end{align*}
The identity follows from the functional equation of $\La$, gamma duplication and reflection. The integrated Stirling error is $O(T^{2-2\sigma})$. Also $\int_0^\infty r^{2-2s}h(r)\dd r
     = T^{3-2s} J(s)+O(T^{2-2\sigma})$.
We first average against the Gaussian centered at $K\in[T,2T]$. On $|r-K|\le K/2$ the linear term in the Taylor expansion at $K$ integrates to zero and the quadratic remainder contributes $O(G^2T^{-2\sigma})$. The tails are negligible, and $q_N-1=O_N(T^{-2})$ on the interval of expansion.

Collecting the three ranges in \eqref{unsplit} and using \eqref{H0} and \eqref{remq}, we obtain
\begin{equation}\label{twoterms}
 \begin{aligned}
 M_T(s)={}&\frac{3\zeta(2s)}{\pi^2}T^2
     +\frac{2X_\infty(s)\zeta(2-2s)}{\pi^2}T^{3-2s}J(s)\\
      &+O_\eps(T^{2-\sigma+\eps}).
 \end{aligned}
\end{equation}
The estimate is locally uniform away from $1/2$. The cancellation of the residues can also be seen directly. At $s=1/2$ the quotient $R_s^*$ is one and the integral in \eqref{endpoint} is $-\ii H_0/\sqrt2$. Thus the residue of $(4\pi)^{s-1}\zeta(2s-1)\mathcal I(s;2)$ is $-H_0/(2\pi^2)$, the negative of the diagonal residue.

\begin{proof}[Proof of Theorem~\ref{off}]
For $1/2<\sigma<1$ we have $2-\sigma<3-2\sigma<2$. Absorbing the second term of \eqref{twoterms} in the error gives \eqref{offeq}. The leading coefficient is nonzero by the Euler product. Taking $\eps<2\sigma-1$ proves nonvanishing for infinitely many $L_j(s)$, since any fixed finite set of forms contributes a rapidly decreasing quantity by \eqref{realw}.
\end{proof}

\subsection{The critical line}\label{critline}
On the critical line the exponent $3-2\sigma$ in \eqref{offeq} equals two. The point is to rule out cancellation of the two main terms in \eqref{twoterms} away from the center and to compute their sum at the center. For related first moments on the line see \cite[Theorems~1.1 and 1.2]{ba}.

\begin{theorem}\label{critical}
For each fixed $\tau\in\R$, infinitely many $L_j(1/2+\ii\tau)$ are nonzero. More precisely, for all sufficiently large $T$ depending on $\tau$,
\begin{align}
 |M_T(1/2+\ii\tau)|&\gg_\tau T^2 &&(\tau\ne0),\notag\\
 M_T(1/2)&=\frac{3}{\pi^2}T^2\log T+O(T^2).&&\label{atcenter}
\end{align}
\end{theorem}
\begin{proof}
\textit{Nonzero ordinates.}
For $s=1/2+\ii\tau$ and $\tau\ne0$ both main terms are of the same order in $T$. We have $|X_\infty(s)|=1$ and $|\zeta(2-2s)|=|\zeta(2s)|>0$ by the classical zero-free line. However,
\[
 |J(1/2+\ii\tau)|=
 \left|\int_1^2 v\,\e^{-2\ii\tau\log v}\dd v\right|
 <\int_1^2v\dd v=\frac32.
\]
The phase varies on the interval, whence the strict inequality. It follows from \eqref{twoterms} by the reverse triangle inequality that
\[
 \liminf_{T\to\infty}\frac{|M_T(1/2+\ii\tau)|}{T^2}
 \ge\frac{|\zeta(1+2\ii\tau)|}{\pi^2}
                \big(3-2|J(1/2+\ii\tau)|\big)>0.
\]
In particular the argument applies when $\zeta(1/2+\ii\tau)=0$, since we have averaged the symmetric-square factor alone in \eqref{rs}.

\medskip\noindent
\textit{The center $s=1/2$.}
Set $u=s-1/2$. Since $X_\infty(1/2)=1$ and $J(1/2)=3/2$, the two leading terms divided by $T^2/\pi^2$ are
\[
  3\zeta(1+2u)+2X_\infty(1/2+u)J(1/2+u)
                         \zeta(1-2u)\e^{-2u\log T}.
\]
The principal parts $3/(2u)$ and $-3/(2u)$ cancel and the constant term is $3\log T+O(1)$. Subtracting the two main terms together from $M_T$ leaves a holomorphic function on $|u|\le1/10$ after removal of the singularity. By \eqref{twoterms} this difference is $O_\eps(T^{8/5+\eps})$ on the boundary, hence also at the center by the maximum principle. This proves \eqref{atcenter}.

A fixed finite set of forms contributes $O_A(T^{-A})$ to \eqref{realw}, proving the nonvanishing assertion in both cases.
\end{proof}

\begin{remark}
By the functional equation, Theorems~\ref{off} and~\ref{critical} now give Proposition~\ref{nv} in the entire strip. Since the symmetric-square factors have no common zero there, the common order of the periods in \eqref{rs} is precisely that of $\La(s)/\La(2s)$.
\end{remark}

\section{The odd pre-trace formula}\label{smallsec}
We turn to the odd forms in Theorem~\ref{order}. Projection onto the odd subspace removes the constant and continuous spectra from the pre-trace formula. Nevertheless the integral of the diagonal against an Eisenstein series retains both powers in its constant term. We compute their coefficients.

Let $k\in C_c^\infty(\R)$ be even, nonnegative and not identically zero, supported near $|v|=1$ and vanishing near zero. Put
\[
 M(w)=\int_0^\infty k(v)v^{w-1}\dd v,\qquad
 k_\eps(r)=k\big(2\sinh(r/2)/\eps\big).
\]
We arrange that $M(w)\ne0$ for $|\Im w|\le R$ by requiring $|\log v|<\pi/(3(R+1))$ on the positive support. Let $h_\eps$ denote the spherical transform of $k_\eps$ for hyperbolic area on the plane. We form the sum $S_\eps(F)=\sum_{j\ {\rm odd}}h_\eps(t_j)\MM_j(F)$.
\begin{lemma}\label{small}
Put $B(s)=\zeta(1-s)M(1-s)$. At regular points of $\strip$ we have
\begin{align}
 S_\eps(E_s)
     &=B(s)\eps^{1-s}+\varphi(s)B(1-s)\eps^s+O(\eps),\label{exp}\\
 |S_\eps(b)|&\ll_k\norm b_\infty\eps(1+|\log\eps|).\label{bound}
\end{align}
At $s=1/2$ the two main terms cancel since $\varphi(1/2)=-1$. The error is holomorphic away from the poles in $\strip$ and the bound is locally uniform there, also after any fixed number of $s$-derivatives. Both estimates hold on omitting any finite set of forms, with implied constants depending on the omitted set.
\end{lemma}

\begin{proof}
The odd spectrum is cuspidal. On the half of the fundamental domain $0<x<1/2$, $|z|>1$, the odd eigenfunctions satisfy Dirichlet conditions on all three sides, each a reflection axis modulo the modular group. The Dirichlet heat kernel is dominated by that of the plane, whose diagonal is $O(\tau^{-1})$ for $0<\tau\le1$. Hence $\sum_{j\ {\rm odd},\ |t_j|\le U}|u_j(z)|^2
                      \ll (1+U)^2$
uniformly in the point, on taking $\tau=(1+U)^{-2}$. Restriction to the half domain changes the normalization by a fixed factor. For fixed $\eps$, repeated radial integration by parts gives rapid decay of $h_\eps$. Thus we may integrate the odd pre-trace formula on the diagonal against $L^1$ functions, in particular against our differentiated families uniformly on compact sets of parameters.

Put $v(z,w)=2\sinh(\dist(z,w)/2)$. Periodizing the plane kernel and projecting onto the odd subspace gives, on the diagonal,
\[
 \frac12\sum_{\gamma\in\mathrm{PSL}_2(\Z)}
 \big[k(v(z,\gamma z)/\eps)-k(v(z,\gamma\iota z)/\eps)\big].
\]
On the compact part $y\le Y$ of the standard fundamental domain, with $Y>2$ fixed, only finitely many terms occur for $\eps\le1$. The identity contributes nothing and elements without a fixed point in this compact set have displacement bounded away from zero. Conjugating an elliptic element other than the identity to a rotation confines its contribution to a disk of radius $O(\eps)$ about the fixed point. A reflection contributes only in a tube of width $O(\eps)$ about its axis. Thus for locally bounded functions the compact part contributes $O(\eps)$, uniformly for families with a common local bound.

For $y>Y$ and $\eps$ sufficiently small we are left with the translations and reflected translations. Indeed a matrix with nonzero lower left entry takes the height to at most $1/y$. Writing $u=\eps y$, we obtain
\[
 H(u,x)=\tfrac12\sum_{n\in\Z}\left[k(n/u)-k((2x+n)/u)\right],
 \quad
 Q(u)=\int_0^1 H(u,x)\dd x
       =\sum_{n\ge1} k(n/u)-u M(1).
\]
We take the difference of the two lattice sums before integrating in height. For $u\le1$ direct integration over a period shows that the integral of $|H|$ is $O_k(u)$. For $u\ge1$ comparison on each mesh interval shows that either lattice sum differs from $u\int_\R k$ by $O(\norm{k'}_1)$. Consequently $\int_0^1 |H(u,x)|\dd x\ll_k \min(u,1)$.
Integrating in height proves \eqref{bound}. By exponential decay, the nonconstant part in \eqref{econstant} contributes $O(\eps)$.

The contribution of the constant term in \eqref{econstant} is governed by the Mellin integral
\begin{equation}\label{mellin}
      \int_0^\infty Q(u)u^{s-2}\dd u
                 =\zeta(1-s)M(1-s),\qquad s\in\strip .
\end{equation}
Indeed put $x=1/u$, $w=1-s$ and $P(x)=\sum_{n\ge1}k(nx)$. For $\Re w>1$ the integral of $P(x)x^{w-1}$ is $\zeta(w)M(w)$. We subtract $M(1)/x$ from the sum on $(0,1)$ and add back $M(1)/(w-1)$. The modified integral extends to $\Re w>0$ by the mesh estimate. In $0<\Re w<1$ the term added back is the integral of $-M(1)x^{w-2}$ from $1$ to $\infty$, giving \eqref{mellin}.

We may extend the two constant-term integrals from $y>Y$ to $y>0$ at a cost of $O(\eps)$. Indeed $Q(\eps y)=-\eps yM(1)$ below $Y$ for small $\eps$, and on compact sets of regular parameters the two powers with their coefficients are $O(y^\alpha)$ as $y\downarrow0$ for some $\alpha>0$. The substitution $u=\eps y$ gives \eqref{exp}. Cauchy's formula gives the derivative bounds. Finally, each omitted multiplier is $O_{j,k}(\eps^2)$ by the area of the annulus.
\end{proof}

The factor $\zeta(1-s)$ occurs in the coefficient of the dominant power for $\Re s>1/2$. At a zeta zero in this half-strip both main terms vanish by the functional equation. Comparing their sizes therefore gives no restriction on the location of a zero.

\section{Inversion on vertical segments}\label{jumpsection}
Put $L=\log(1/\eps)$, $\alpha_c=c-1/2$, $w=s-1/2$, and $W_F(L)=\e^{L/2} S_{\exp(-L)}(F)$.
By the functional equation of $\La$ we have
\[
 B(s)=G(s)\zeta(s),\qquad
 G(s)=\frac{\pi^{-s/2}\Gamma(s/2)}
      {\pi^{-(1-s)/2}\Gamma((1-s)/2)}\,M(1-s).
\]
By the choice of $k$ and the regularity of the gamma factors, $G$ is holomorphic and nonvanishing near each reduced segment. In particular $B(1/2)=\zeta(1/2)M(1/2)\ne0$. The cancellation at $1/2$ in \eqref{exp} is between the two powers in the constant term.

For $s=c+\ii t$, Lemma~\ref{small} gives
\[
 W_{E_s}(L)=B(s)\e^{wL}
                      +\varphi(s)B(1-s)\e^{-wL}+O(\e^{-L/2}).
\]
The same error bound holds for each fixed number of $t$-derivatives on a reduced segment. Pairing with the distributions in \eqref{packet}, we find that the errors and the bounded function together contribute $O_F((1+L)\e^{-L/2})$. On bounded intervals of $L$ the pairings follow from smooth dependence on the parameter and locally uniform rapid decay of the spherical transforms.

Fix a sufficiently large $L_0>0$ and put
\[
 \mathcal L_F(q)=\int_{L_0}^\infty \e^{-qL} W_F(L)\dd L .
\]
The integral converges absolutely for $\Re q>\max_c\alpha_c$, since a distribution of finite order contributes at most an additional polynomial factor in $L$. Writing $s_c(t)=c+\ii t$ we obtain
\begin{equation}\label{cauchy}
 \mathcal L_F(q)=H_F(q)+
 \sum_c A_c\left[t\mapsto
     \frac{B(s_c(t))}{q-\alpha_c-\ii t}
     +\frac{\varphi_c(t) B(1-s_c(t))}{q+\alpha_c+\ii t}\right],
\end{equation}
where $H_F$ is holomorphic for $\Re q>-1/2$. Indeed the error has a holomorphic Laplace transform there, and replacing the lower limit $L_0$ by zero in the transform of each exponential changes it by an entire function. Thus \eqref{cauchy} gives the unique continuation to this half-plane cut along the segments $\pm(\alpha_c+\ii[-R,R])$. The complement is connected since we can pass around the endpoints.

We take the jump across a segment in the sense of distributions, with the convention
\[
 \joint_\alpha\mathcal L_F(x)=\lim_{\eta\downarrow0}
 \big[\mathcal L_F(\alpha+\eta+\ii x)
                   -\mathcal L_F(\alpha-\eta+\ii x)\big].
\]
If $U$ is a compactly supported distribution, the jump of its Cauchy transform
$U[t\mapsto(q-\alpha-\ii t)^{-1}]$ is $2\pi U(x)$. Indeed the difference of the two kernels is $\frac{2\eta}{\eta^2+(x-t)^2}$.
Its integral against a compactly supported smooth function of $x$ tends to $2\pi$ times the value of that function at $t$, with all derivatives uniformly on compact $t$-sets. This includes point masses and their derivatives.

For positive $\alpha_c$ only the first term has a jump on this segment. On the critical line the second gives the same jump with amplitude $\mathcal R_*(\varphi_{1/2}A_{1/2})$. By \eqref{scatreduction} this is $A_{1/2}$, so the two jumps coincide and we obtain
\begin{equation}\label{jump}
 \zeta(c+\ii x) A_c(x)
   =\frac{\joint_{\alpha_c}\mathcal L_F(x)}
       {2\pi(1+\id_{\{c=1/2\}})G(c+\ii x)}.
\end{equation}
The denominator is nonzero in a neighborhood of the segment. This gives the desired inversion by analytic continuation and passage to boundary values.

\begin{proof}[Proof of Theorem~\ref{packetthm}]
If the periods against the odd squares vanish, \eqref{jump} gives $\zeta(c+\ii t)A_c=0$. The reduced distribution is therefore supported on the finitely many zeta zeros on the segment. At a zero of order $m$ the multiplier is $(t-\gamma)^m$ times a smooth unit. A distribution supported at a point is a finite linear combination of derivatives of the delta mass. Multiplication by $(t-\gamma)^m$ annihilates precisely those of orders $0,\ldots,m-1$. Indeed we may subtract the Taylor polynomial of degree $m-1$ from a test function near $\gamma$ and divide the remainder by $(t-\gamma)^m$. This proves \eqref{null}.

Conversely, each term of \eqref{null} annihilates every $I_j(c+\ii t)$ by \eqref{rs}. The remaining periods are exactly those of $b$. This proves the assertions also for the full family and after any finite deletion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{order} for the odd forms]
Let $s_0=c+\ii\gamma$ with $c\ge1/2$ and $s_0\ne1/2$, and put $m=\ord_{s_0}\zeta$. By \eqref{periodorders}, $\ord_{s_0}I_j\ge m$. If the order exceeded $m$ for every remaining odd form, the packet with amplitude $\delta_\gamma^{(m)}$ would be orthogonal to all their squares. For $c>1/2$ this contradicts \eqref{null}. For $c=1/2$ and $\gamma\ne0$ the projection \eqref{scatreduction} still contains a nonzero derivative of order $m$ at $\gamma$, since the reflected term is supported at $-\gamma$. Again we have a contradiction.

At $s_0=1/2$ the lower bound in \eqref{periodorders} is one. The distribution $\delta'_0$ represents $-\ii\partial_s E(\cdot,1/2)$. In its projection \eqref{scatreduction} the coefficient of $\delta'_0$ is one, since $\varphi(1/2)=-1$ and reflection changes the sign of $\delta'_0$. As $\zeta(1/2)\ne0$, this projection cannot belong to \eqref{null}. Thus the minimum order is one.

Finally, for $\Re s_0<1/2$ we have $I_j(s)=\varphi(s)I_j(1-s)$ with $\ord_{s_0}\varphi=-d(s_0)$. Reflection preserves the multiplicities of zeta zeros. This proves \eqref{exact} throughout $\strip$. Taking the limit defining $U_{s_0}$ proves the assertion for the odd forms, including at poles.
\end{proof}

\begin{corollary}
The Riemann hypothesis is equivalent to injectivity of the periods against the odd squares on compactly supported distributional amplitudes on each line $1/2<c<1$, with $b=0$. Equivalently, on any such line a packet having the same periods as a bounded function must have zero amplitude.
\end{corollary}
\begin{proof}
Under the Riemann hypothesis there are no zeros on these lines, so \eqref{jump} determines every amplitude. Conversely a zero on any such line gives a nonzero point mass whose periods all vanish by \eqref{rs}. The functional equation deals with the other half of the strip.
\end{proof}
For integrable amplitudes alone injectivity holds unconditionally and implies no zero-free region.

\section{Twisted Rankin--Selberg periods}\label{twistsec}
We turn to Theorem~\ref{dirthm}. The point of twisting just one of the two cusp forms is that on unfolding we pick up the factor $L(s,\chi)$. There is also a twisted adjoint factor. To detect the zeros of the former we must show that, at any given point of the strip, the latter does not vanish for at least one newform of the prescribed level and character. We do this in Sections~\ref{exactsection}--\ref{deletion}.

Let $\chi$ be a character modulo $q$, with $\chi(-1)=(-1)^a$, $a=0$ or $1$, and put $q_\psi=\operatorname{cond}\psi$. We take $q\mid D$ and $\operatorname{lcm}(N,D^2,Dq_\psi)\mid M$. In particular $D=q$ and $M=\operatorname{lcm}(N,q^2,qq_\psi)$ will do. On $X_0(M)=\Gamma_0(M)\backslash\HH$ we use $\dd\mu=\dd x\dd y/y^2$ and write
\[
 E_{M,\chi^2}(z,s)=\sum_{\gamma\in\Gamma_\infty\backslash\Gamma_0(M)}
 \chi^2(d_\gamma)(\Im\gamma z)^s,\qquad
 \ip{F}{G}_M=\int_{X_0(M)} F\overline G\,\dd\mu .
\]
Here $d_\gamma$ is the lower right entry of $\gamma$ and the series converges absolutely for $\Re s>1$. In the Fourier expansion of $f$ multiply the coefficient of index $n$, positive or negative, by $\chi(n)\id_{(n,D)=1}$. Denote the resulting form by $f_{\chi,D}$. With $R_0=\ii y\partial_x+y\partial_y$ and $R_0^0$ the identity, put
\[
 F_{f,\chi,D}=(R_0^a f)\overline{R_0^a f_{\chi,D}},\qquad
 P_f(s)=\overline{\ip{F_{f,\chi,D}}{E_{M,\chi^2}(\cdot,s)}_M}.
\]
For $D=q=1$ and $M=N$ we recover $|f|^2$. The raising operators enter only for odd $\chi$, in which case the contributions of $n$ and $-n$ would otherwise cancel.

Let $\eta_M$ be the character modulo $M$ induced by $\chi^2$. The precise assertion, for $\mathcal B_N(\psi)$ nonempty, is
\begin{equation}\label{dirorder}
 \min_{f\in\mathcal B_N(\psi)}\ord_{s=s_0}P_f(s)
   =\ord_{s=s_0}L(s,\chi)-\ord_{s=s_0}L(2s,\eta_M),\qquad s_0\in\strip .
\end{equation}
As usual a pole has negative order, and we give the identically zero function order $+\infty$. We complete the proof of \eqref{dirorder} in Section~\ref{deletion}.

Let $\xi$ be the primitive character of conductor $Q\mid q$ inducing $\chi$, with $\xi=1$ and $Q=1$ allowed. Write $\xi_D(n)=\xi(n)\id_{(n,D)=1}$. The superscript $(D)$ on an $L$-function omits the Euler factors at $p\mid D$. In the half-plane $\Re s>0$ the quotient
\[
 \frac{L^{(D)}(s,\xi)}{L(s,\chi)}
     =\prod_{\substack{p\mid D\\p\nmid q}}(1-\xi(p)p^{-s})
\]
is holomorphic and nonvanishing, since $|\xi(p)p^{-s}|<1$. The quotient $L^{(D)}(2s,\xi^2)/L(2s,\eta_M)$ is a product of inverse factors $(1-\xi(p)^2p^{-2s})^{-1}$ at $p\mid M$, $p\nmid D$, and is likewise holomorphic and nonvanishing. For the adjoint factors the issue is more delicate and we return to it in Section~\ref{deletion}.

\subsection{The character of the twist}
Let $f$ be a cuspidal simultaneous eigenfunction of the Laplacian, reflection and the Hecke operators away from $N$, with even nebentypus $\psi$ modulo $N$, so $f(\gamma z)=\psi(d_\gamma)f(z)$. Write $e(x)=\exp(2\pi\ii x)$. The Fourier expansion is
\[
 f(z)=\sqrt y\sum_{n\ne0}\rho_f(n) K_{\ii t_f}(2\pi|n|y)e(nx),\qquad \rho_f(-n)=\pm\rho_f(n),
\]
where the sign depends only on $f$.
To allow for imprimitive $\chi$ we use finite Fourier inversion in the form
\[
 b_D(h)=\frac1D\sum_{r\bmod D}\xi_D(r)e(-rh/D),\qquad
 f_{\chi,D}(z)=\sum_{h\bmod D} b_D(h) f(z+h/D).
\]
For $\gamma=\left(\begin{smallmatrix}A&B\\ C&d\end{smallmatrix}\right)\in\Gamma_0(M)$ choose $h'\equiv hd^2\bmod D$ and let $n(x)$ denote upper unipotent translation. Then
\[
 n(h/D)\gamma n(-h'/D)=
 \begin{pmatrix}
 A+hC/D & B+(hd-Ah')/D-hCh'/D^2\\
 C & d-Ch'/D
 \end{pmatrix}\in\Gamma_0(N).
\]
In fact $Ad\equiv1\bmod D$ and $D^2\mid C$. Moreover $d-Ch'/D\equiv d\bmod q_\psi$ since $D q_\psi\mid M$. On changing $h$ to $h'$ and using $b_D(h'd^{-2})=\chi^2(d)b_D(h')$ we see that $f_{\chi,D}$ transforms with character $\psi\chi^2$ on $\Gamma_0(M)$. Each rational translate is rapidly decreasing at every cusp. Indeed, in coordinates at the cusp and at its image, the translating matrix is upper triangular and changes the height by a constant factor. This also gives the decay after raising.

The factors $(Cz+d)/(C\bar z+d)$ introduced by raising cancel in the product, so the character of $F_{f,\chi,D}$ is $\bar\chi^2$. Right translation of the cosets gives the same character for $E_{M,\chi^2}$. Our subscript on the Eisenstein series records the character occurring in the sum. With this convention the integrand is invariant and
\[
 P_f(s)=\ip{E_{M,\chi^2}(\cdot,s)}{F_{f,\chi,D}}_M
       =\ip{\overline{F_{f,\chi,D}}}{E_{M,\bar\chi^2}(\cdot,\bar s)}_M .
\]
Thus for nonreal $\chi$ it is $\xi_D(n)$ that occurs upon unfolding, as required.

\subsection{The order of the Eisenstein series}
We first account for the second term on the right of \eqref{dirorder}. Put $d_M(s_0)=\ord_{s=s_0} L(2s,\eta_M)$. We claim that the order at $s_0\in\strip$ of $E_{M,\chi^2}(\cdot,s)$ is precisely $-d_M(s_0)$. To see this, put
\[
 g_M(k)=\sum_{r\bmod M}\eta_M(r)e(kr/M),\qquad
 C_n(s)=\sum_{\substack{c>0\\M\mid c}} c^{-2s}
                \sum_{d\bmod c}^{*}\eta_M(d)e(nd/c).
\]
The star restricts the sum to $(d,c)=1$. Grouping the primitive bottom rows by $c$ and taking the Fourier transform of $(y^2+x^2)^{-s}$ gives
\begin{align}
 E_{M,\chi^2}(z,s)
 &=y^s+\frac{\sqrt\pi\,\Gamma(s-1/2)}{\Gamma(s)} C_0(s)y^{1-s}\notag\\
 &\quad+\frac{2\pi^s\sqrt y}{\Gamma(s)}
 \sum_{n\ne0}|n|^{s-1/2} C_n(s)K_{s-1/2}(2\pi |n|y)e(nx).
 \label{genEfourier}
\end{align}
For the transform one may use the integral representation of the negative power as a superposition of Gaussians. By M\"obius inversion
\begin{align}
 C_n(s)&=\frac{M^{-2s}}{L(2s,\eta_M)}
       \sum_{h\mid |n|}h^{1-2s}g_M(n/h)  && (n\ne0),\label{genCn}\\
 C_0(s)&=\frac{M^{-2s}g_M(0)\zeta(2s-1)}{L(2s,\eta_M)} .\label{genCzero}
\end{align}
Indeed only common divisors $b$ prime to $M$ contribute in the inversion. Write $c=bMh$ and $d=br$. On taking out $\eta_M(b)$, the sum over $r\bmod Mh$ is $h g_M(n/h)$ if $h\mid n$ and zero otherwise. For $n=0$ every $h$ contributes. The sum over $b$ is $1/L(2s,\eta_M)$.

On multiplying the nonconstant terms by $L(2s,\eta_M)$ we have locally normal convergence, also after any fixed number of differentiations in $s$. Let $n$ be the least positive integer with $g_M(n)\ne0$. Such an $n$ exists by Fourier inversion and periodicity. Only $h=1$ contributes in \eqref{genCn}, and the Bessel function does not vanish identically in $y$. This single coefficient therefore has order $-d_M(s_0)$. It remains to check that the constant term has no smaller order.
For nonprincipal $\eta_M$, $g_M(0)=0$. For principal $\eta_M$ the only point requiring care is $1/2$. There $g_M(0)=\phi(M)$, with $\phi$ Euler's totient, and
\[
 L(2s,\eta_M)\sim\frac{\phi(M)}{2M(s-1/2)},\qquad
 \zeta(0)=-\tfrac12 .
\]
Hence the coefficient of $y^{1-s}$ tends to $-1$. The two terms in the constant coefficient cancel at $1/2$, while \eqref{genCn} gives a simple zero. This proves the claim for arbitrary $M$. In particular, at the center the leading term is the derivative for real $\chi$ and the value otherwise, by nonvanishing on the line one. To determine the common order of the periods we shall also need Lemma~\ref{adjnonvan}.

For taking Laurent coefficients under the integral we need polynomial growth at the other cusps, uniformly on small circles avoiding the poles. To verify this, make the unimodular change of variables on $(c,d)$ corresponding to a cusp. The new weight depends only on the row modulo $M$, is multiplied by $\eta_M(b)$ on scaling the row by a unit $b$, and vanishes if a prime dividing $M$ divides both entries. Thus removing primitivity gives the same reciprocal $L$-factor. For fixed $c>0$ split $d$ into residue classes modulo $M$ and periodize in $x$ with period $M$. At frequency $n/M$ the sum over $d$ modulo $Mc$ in any one of these classes vanishes unless $c\mid n$. The nonconstant terms are again finite divisor sums times exponentially decreasing Bessel functions. The constant term involves sums of $c^{1-2s}$ over residue classes, continued by the Hurwitz zeta function, and the rows with $c=0$ give a multiple of $y^s$. This proves the required bound. The cusp forms decay exponentially, so Cauchy's integral formula applies under the integral.

\subsection{Unfolding}
Suppose first that $N\mid D$. Comparing the first Fourier coefficients of $T_n f$ and $\lambda_f(n)f$, we have $\rho_f(n)=\rho_f(1)\lambda_f(n)$ for $n>0$ prime to $N$. If $\rho_f(1)=0$, this gives $f_{\chi,D}=0$. By the newform decomposition \cite[Section~3.2]{hum} and strong multiplicity one, the Hecke eigenvalues away from $N$ determine the cuspidal representation $\pi_f$. For $p\nmid N$ denote the Satake parameters of $\pi_{f,p}$ by $\alpha,\beta$, so $\alpha\beta=\psi(p)$ and $\alpha+\beta=\lambda_f(p)$. If $p\mid N$ and $\pi_{f,p}$ is unramified, the product of its two parameters is $\psi^*(p)$, where $\psi^*$ is the primitive character inducing $\psi$. We write $\operatorname{Ad}\pi_f=\sym^2\pi_f\otimes\overline{\psi^*}$, viewing $\psi^*$ as an idele class character.

\begin{proposition}\label{twistfact}
As a meromorphic identity,
\begin{equation}\label{twperiod}
 P_f(s)=
 \frac{2s^a|\rho_f(1)|^2}{(2\pi)^s}\,\KK_f(s+a)
 \frac{L^{(D)}(s,\xi)L^{(D)}(s,\operatorname{Ad}\pi_f\otimes\xi)}
      {L^{(D)}(2s,\xi^2)},
\end{equation}
where
\[
 \KK_f(w)=\int_0^\infty x^{w-1} K_{\ii t_f}(x)^2\dd x
 =\frac{2^{w-3}}{\Gamma(w)}
       \Gamma(w/2)^2\Gamma(w/2+\ii t_f)\Gamma(w/2-\ii t_f)
\]
initially for $\Re w>2|\Im t_f|$. The product
\begin{equation}\label{regularadj}
 B_f(s)=\KK_f(s+a)L^{(D)}(s,\operatorname{Ad}\pi_f\otimes\xi)
\end{equation}
is holomorphic in $\strip$ even for exceptional Laplace eigenvalues.
\end{proposition}
\begin{proof}
For $\Re s$ sufficiently large we unfold $\int E_{M,\chi^2}\overline{F_{f,\chi,D}}\dd\mu$. The $x$-integration pairs indices of the same sign and magnitude. For $a=0$ the contributions of $n$ and $-n$ agree. For $a=1$ change variables to $x=2\pi|n|y$ and write $K=K_{\ii t_f}(x)$, which is real for $x>0$. On suppressing $\sqrt y$, the raised Whittaker functions satisfy
\[
 B_\pm=(1/2\mp x)K+xK',\qquad
 B_+^2-B_-^2=-2xK^2-2x^2(K^2)' .
\]
The difference of squares comes from $\xi_D(-n)=-\xi_D(n)$. Integrating against $x^{s-1}\dd x$ and integrating the last term by parts gives $2s\KK_f(s+1)$. The evaluation of $\KK_f$ is that of Section~\ref{rssection}.

At $p\nmid D$, unitarity gives $\overline{\lambda_f(p^r)}=\bar\psi(p)^r\lambda_f(p^r)$. Summing the two geometric progressions in the Hecke recurrence gives
\[
 \sum_{r\ge0}|\lambda_f(p^r)|^2X^r
   =\frac{1-X^2}{(1-X)^2(1-\alpha X/\beta)(1-\beta X/\alpha)}.
\]
By continuity this includes $\alpha=\beta$. Taking $X=\xi(p)p^{-s}$ and recalling that the twist suppresses all indices divisible by a prime of $D$ proves \eqref{twperiod}.

Put $\Gamma_\R(w)=\pi^{-w/2}\Gamma(w/2)$. The adjoint lift \cite{gj} is cuspidal in the nondihedral case and an isobaric sum of unitary cuspidal representations in the dihedral case. Twisting by $\xi$ preserves these properties. The standard completed $L$-functions of the constituents are holomorphic in the open strip, including any unitary degree-one factors. The three archimedean factors of the twisted adjoint are
\[
 \Gamma_\R(w)\Gamma_\R(w+2\ii t_f)\Gamma_\R(w-2\ii t_f),
 \qquad w=s+a.
\]
The inducing characters of a weight-zero form have the same parity at infinity, so their quotients are even. Dividing $\KK_f(w)$ by the displayed product leaves
$2^{w-3}\pi^{3w/2}\Gamma(w/2)/\Gamma(w)$, regular and nonzero for $\Re w>0$. The conductor contributes a nonvanishing exponential and the omitted Euler factors contribute polynomials in $p^{-s}$. This proves \eqref{regularadj} also in the exceptional spectrum.
\end{proof}

For $N\mid D$ this proves the inequality $\ge$ in \eqref{dirorder}. The reverse inequality amounts to finding a single newform with $\rho_f(1)B_f(s_0)\ne0$.

\subsection{The factors at the primes of the level}\label{undepleted}
We now drop the assumption $N\mid D$. Let $g$ be the primitive form of conductor $N_0\mid N$ attached to a joint eigenspace. By \cite[Section~3.2]{hum} the dilates $g(dz)$, $d\mid N/N_0$, span this space. For the primitive form write
\[
 S_{g,p}(X)=\sum_{r\ge0}|\lambda_g(p^r)|^2 X^r,\qquad
 X_p=\xi_D(p)p^{-s}.
\]
At $p\mid N_0$ the newform coefficients satisfy $\lambda_g(p^r)=\lambda_g(p)^r$ for $r\ge1$, with $|\lambda_g(p)|^2$ equal to $1$ for a principal series with one unramified inducing character, $p^{-1}$ for an unramified twist of Steinberg and zero otherwise. In the first case both characters are unitary, since complementary series have equal restrictions to the units. See the local newvector formulas in \cite[Section~2.4]{schmidt}. Thus $S_{g,p}(X)=(1-|\lambda_g(p)|^2X)^{-1}$ there.

For $g$ itself the unfolded period is $2s^a|\rho_g(1)|^2(2\pi)^{-s}\KK_g(s+a)$ times
\begin{equation}\label{primitiveproduct}
 \frac{L^{(D N_0)}(s,\xi)L^{(D N_0)}(s,\operatorname{Ad}\pi_g\otimes\xi)}
      {L^{(D N_0)}(2s,\xi^2)}
 \prod_{p\mid N_0} S_{g,p}(X_p).
\end{equation}
Indeed the factors away from $D N_0$ are those of Proposition~\ref{twistfact}. At $p\mid N_0$ the factors just computed are regular and nonzero for $|X_p|<1$.

For an arbitrary vector it suffices to examine the cross terms between two dilates. At $p$ the dilation by $p^i$ has coefficients $a_i(r)=p^{i/2}\lambda_g(p^{r-i})\id_{r\ge i}$,
where negative subscripts are interpreted as zero. Thus for $i\le j$ the local change relative to the primitive series is
\begin{equation}\label{lagfactor}
 \frac{\sum_{r\ge0} a_i(r)\overline{a_j(r)}X^r}{S_{g,p}(X)}
   =p^{(i+j)/2}X^j \mathcal R_{j-i}(X),\qquad
 \mathcal R_k(X)=\frac{\sum_{r\ge0}\lambda_g(p^{r+k})\overline{\lambda_g(p^r)}X^r}{S_{g,p}(X)} .
\end{equation}
For the reverse ordering conjugate the coefficients, keeping $X$ fixed. If $p\mid N_0$, then $\mathcal R_k=\lambda_g(p)^k$. Otherwise put $t=\lambda_g(p)$ and $w=\psi^*(p)$, where $\psi^*$ induces $\psi$ and is primitive. The recurrence gives
\[
 \mathcal R_0=1,\qquad \mathcal R_1=\frac{t}{1+X},\qquad
 \mathcal R_{k+1}=t\mathcal R_k-w\mathcal R_{k-1}\quad(k\ge1).
\]
Indeed $\overline{\lambda_g(p^r)}=w^{-r}\lambda_g(p^r)$ gives $\mathcal R_1=t-X\mathcal R_1$. These identities, initially valid near $X=0$, hold as identities of rational functions. In particular all the ratios are holomorphic for $|X|<1$. By multiplicativity each global cross term is the primitive period times a product of the ratios in \eqref{lagfactor} over $p\mid N/N_0$. Completing the adjoint factor as in Proposition~\ref{twistfact} gives the lower bound in \eqref{dirorder} throughout the eigenspace.

\section{A Kuznetsov formula for newforms of fixed character}\label{exactsection}
To apply Kuznetsov we shall work in a subfamily of the newforms of level $N$ and character $\psi$. At primes where the conductor of $\psi$ is large, the local adjoint factors still vary in this family. We arrange by a twist that this variation can be read off from the Fourier coefficients at these very primes. It is essential here that the indices in the trace formula be allowed to have common factors with the level.

\subsection{Reduction of the conductor}
For $p\mid N$ put $e=v_p(N)$ and $c=v_p(q_\psi)$. We distinguish three cases,
\[
 I=\{p:e=1,\ c=0\},\quad
 J=\{p:e\ge2,\ 2c\le e\},\quad
 P=\{p:2c>e\}.
\]
At $p\in P$ any representation of conductor exponent $e$ with the prescribed central character is a principal series induced from unitary characters of conductor exponents $c$ and $e-c$ \cite[Lemma~2.36]{saha}. This accounts for the exception in Theorem~\ref{dirthm}. If $2\in P$ and $e-c=1$ at $2$, the newspace is empty, since $\Q_2^\times$ has no character of conductor exponent one. The even primitive character of conductor $8$ at level $16$ gives an example.

In every other case we can take a Dirichlet character $\mu$ of conductor $d=\prod_{p\in P}p^{e-c}$ by multiplying primitive local characters. For $d=1$ take $\mu=1$. Put
\[
                  B=N/d,\qquad \omega=\psi\bar\mu^2 .
\]
Regard $\omega$ as a character modulo $B$ and denote the associated idele class character by the same letter. Our convention is $\prod_{p<\infty}\omega_p(d_p)=\overline{\omega(d)}$ for $(d_p)_p\in\widehat{\Z}^{\times}$ representing $d$ modulo $B$. The character $\omega$ is even. Since $e-c<c$ at $p\in P$, its conductor exponent at such a prime is still $c$, which is now $v_p(B)$. Thus a newform $g$ of level $B$ and character $\omega$ has local component
\begin{equation}\label{maxps}
 \pi_{g,p}=\beta_p\boxplus\omega_p\beta_p^{-1},
 \qquad z_p(g)=\beta_p(p)=\lambda_g(p),\qquad |z_p(g)|=1,
\end{equation}
where $\beta_p$ is unramified and $\boxplus$ denotes normalized induction. At good primes we have $\omega_p(p)=\omega(p)$. Twisting \eqref{maxps} by $\mu_p$ gives inducing characters of conductor exponents $e-c$ and $c$. At every other prime $\mu_p$ is unramified. Hence the newvector in $\pi_g\otimes\mu$ gives a form $f$ of exact level $N$ and character $\psi$. Twisting is injective on representations and preserves weight zero, though it can change the reflection sign. Most importantly, $\operatorname{Ad}\pi_f=\operatorname{Ad}\pi_g$ at every place.

\subsection{The components at the remaining primes}
At $p\in I$ the local component of a newform of level $B$ is an unramified twist of Steinberg. At $p\in J$ we prescribe a unitary supercuspidal representation $\sigma_p$ of conductor exponent $e$ and central character $\omega_p$. For $e=2r+1$ there are $2p^{r-1}(p-1)>0$ choices by \cite[Proposition~2.1]{km}, since $c\le r$.

For $e=2r$ let $K/F$ be the unramified quadratic extension of $F=\Q_p$. Choose a character $\vartheta$ of $K^\times$ of conductor exponent $r$ restricting on $F^\times$ to $\omega_p\eta_{K/F}$, where $\eta_{K/F}$ is unramified quadratic. On residue field units there are $p+1$ extensions of the given character of $\mathbb F_p^\times$. At most two are fixed by Frobenius, since the ratio of two fixed extensions has order dividing both $p-1$ and $p+1$. Choose one that is not fixed. For $r>1$ write $U_K^j=1+p^j\mathcal O_K$. In $U_K^1/U_K^r$ the image of $U_F^1$ meets $U_K^{r-1}/U_K^r\simeq\mathbb F_{p^2}$ in the line $\mathbb F_p$. Extend the prescribed character nontrivially on the last layer by first extending from this line, then using character extension in a finite abelian group. Set the value at $p$ by the prescribed restriction. This works also for $p=2$. The induced Weil representation is irreducible, has determinant $\omega_p$ and has conductor exponent $2r$ by the determinant and conductor formulas for induction. Local Langlands gives $\sigma_p$.

Let $\mathcal O_p$ consist of $\sigma_p$ and its unramified quadratic twist, counted once if they coincide. We take for $\mathcal F$ the newforms of level $B$ and character $\omega$ whose local component belongs to $\mathcal O_p$ at every $p\in J$. The first moment in Section~\ref{twistmoment} will in particular show that $\mathcal F$ is infinite.

\subsection{The finite test function}
We work with central character $\omega$. Finite test functions transform under the center by $\omega^{-1}$. Haar measure modulo the center gives the image of the maximal compact subgroup volume one. For $p\in J$ put
\[
 b_p(g)=\sum_{\sigma\in\mathcal O_p}d_\sigma\,
                   \overline{\ip{\sigma(g)v_\sigma}{v_\sigma}},
\]
where $d_\sigma$ is the formal degree and $v_\sigma$ a unit newvector. The support is compact modulo the center. By Schur orthogonality $b_p$ projects onto the newvector line in each $\sigma\in\mathcal O_p$ and annihilates every other irreducible unitary representation of this central character. Indeed a nonzero action of the matrix coefficient would give an intertwining operator. The unramified quadratic twist permutes the summands, taking newvector lines to newvector lines. Hence $b_p(g)$ vanishes for odd $v_p(\det g)$, also in the case of a self-twist.

Let $\mathbf e_p$ be the standard additive character of conductor $\Z_p$. For $m\in\Z_p^\times$ we have
\[
 \delta_p=\int_{\Q_p} b_p(n(x))\mathbf e_p(-mx)\dd x
          =\frac{1}{1-p^{-1}}\sum_{\sigma\in\mathcal O_p}d_\sigma>0 .
\]
Indeed in the Kirillov model the supercuspidal newvector is a multiple of $\id_{\Z_p^\times}$ \cite[Section~2.4]{schmidt}. Its normalized matrix coefficient on $n(x)$ is the Fourier transform of Haar probability measure on $\Z_p^\times$. Fourier inversion gives the formula for either sign of $m$.

Write $B_1=\prod_{p\in I}p$ and let $L=B/b$ with $b\mid B_1$. At $p\notin J$ take the projector to the line character $k\mapsto\omega_p(k_{22})$ on $K_0(p^{v_p(L)})$ if $p\mid L$, and the spherical projector otherwise. Thus at $p^j\Vert L$ outside $J$ the test on $K_0(p^j)$ is $\nu(p^j)\overline{\omega_p(k_{22})}$, extended by the inverse central character and zero off $ZK_0(p^j)$. Here $\nu(L)=[\mathrm{SL}_2(\Z):\Gamma_0(L)]$. Its integral along $n(x)$ against any integral frequency is $\nu(p^j)$. We put
\[
 c_\Sigma=\prod_{p\in J}\frac{\delta_p}{\nu(p^{v_p(B)})},
 \qquad \mathcal H[h]=\frac1{\pi^2}\int_\R r h(r)\tanh(\pi r)\dd r .
\]
An empty product is one.

\subsection{The trace formula}
Let $m,n$ be positive integers prime to $\prod_{p\in J}p$ and to the primes in $I$ still dividing $L$. We impose no restriction at $P$. Put
\[
 \mathcal K_L(m,n;h)=\sum_g
      \frac{\rho_g(m)\overline{\rho_g(n)}}{\cosh(\pi t_g)}h(t_g).
\]
Here $g$ runs through an orthonormal basis for $\dd\mu$ at level $L$ and character $\omega$ with the prescribed components at $J$. We choose the basis separately in each cuspidal representation, so that its members are eigenvectors of the Laplacian and of the Hecke operators away from $L$. The sum is unchanged by a unitary change of basis within each Laplace eigenspace of this subspace. At the primes of $I$ dividing $L$ this sum still contains the oldforms.

\begin{lemma}\label{partialbk}
Let $h$ be even, holomorphic and rapidly decreasing on a strip slightly wider than $|\Im r|\le2$, with zeros at $\pm\ii/2,\pm3\ii/2$. Then
\begin{equation}\label{projectedbk}
 \mathcal K_L(m,n;h)+\mathcal C_L(m,n;h)
 =c_\Sigma\id_{m=n}\mathcal H[h]
   +\sum_{c\in\mathcal D_L}\frac{S_L(m,n;c)}c\Phi_h(4\pi\sqrt{mn}/c),
\end{equation}
where $\Phi_h(x)=(2\ii/\pi)\int_\R J_{2\ii r}(x)rh(r)/\cosh(\pi r)\dd r$. For some fixed integer $b_L\ge1$ we have $\mathcal D_L\subset b_L^{-1}\Z_{>0}$ and $|S_L(m,n;c)|\ll_N c^2$. If $J$ is nonempty then $\mathcal C_L=0$. In all cases
\begin{equation}\label{exactcts}
 |\mathcal C_L(m,n;h)|\ll_{N,\eps}(mn)^\eps
                  \int_\R |h(r)|(1+|r|)^\eps\dd r .
\end{equation}
\end{lemma}

\begin{proof}
We prove the formula first for even Paley--Wiener functions. When $J$ is empty, take the identity Hecke operator in \cite[Theorem~7.14]{kl} and divide by $\nu(L)$ to pass to our measure. Both Fourier indices may be arbitrary positive integers in that formula. Only finitely many inducing characters and local vectors occur in the continuous term. The divisor sum in \cite[(5.32)]{kl} is $O_L(d(m))$ at index $m$, since the Gauss sums are bounded in terms of the level and $|m^{2\ii r}|=1$. The denominators depending on $r$ are Dirichlet $L$-functions at $1+2\ii r$. The classical zero-free region bounds their reciprocals by $O_{L,\eps}((1+|r|)^\eps)$, proving \eqref{exactcts}.

Suppose now that $J$ is nonempty. We give the modifications of the kernel argument of \cite[Theorem~2.1]{hpy} needed for a fixed central character. Let $b$ be the product of our finite test functions and take $b_\infty$ of spherical transform $h$ supported on the component of positive determinant modulo the center. For $G=\mathrm{GL}_2$ with center $Z$ consider
\[
 K(x,y)=\sum_{\gamma\in Z(\Q)\backslash G(\Q)}
                (b_\infty b)(x^{-1}\gamma y).
\]
The product of the central characters is trivial on $\Q^\times$, and compactness of the support modulo the center makes the sum locally finite. Convolution by $b$ projects orthogonally onto a subspace of the classical space of level $L$ and character $\omega$, since the local images have the requisite $K_0$ characters. A single prime of $J$ suffices to annihilate the induced and one-dimensional representations. Thus the spectral expansion consists solely of the cuspidal terms $h(t_g)g(x)\overline{g(y)}$ in the adelic normalization. The interchanges on compact sets are justified by the local elliptic bounds, the Weyl upper bound and the rapid decay of $h$. One may equally apply the finite projection first to the fixed-character kernel of \cite[Section~6]{kl}.

Take the double Fourier coefficient along the upper unipotent with character $\mathbf e(-mx+ny)$ on $(\Q\backslash\mathbb A)^2$ and positive real heights in both variables. In the unfolding of \cite[Section~7]{kl} each finite orbital integral now contains $b$ in place of the usual level projector. The central character at infinity is trivial, leaving the real integrals unchanged. In the upper triangular cell use representatives $\left(\begin{smallmatrix}a&t\\0&1\end{smallmatrix}\right)$. The sum over $t\in\Q$ unfolds one unipotent integral, and the other imposes $a=n/m$ by orthogonality. The finite integral is
\[
   \int_{\mathbb A_{\rm fin}}
            b\!\begin{pmatrix}n/m&x\\0&1\end{pmatrix}
                         \mathbf e_{\rm fin}(mx)\dd x.
\]
At $p\in J$ both indices are units by hypothesis. Elsewhere the support $ZK_0$ requires a common scalar multiple of the two diagonal entries to consist of units, so $v_p(n/m)=0$. This forces $n=m$, even allowing prime factors in $P$. The finite integral is then $\nu(L)c_\Sigma$.

In the open cell the representatives modulo the two unipotents and the center are $\left(\begin{smallmatrix}0&-r\\1&0\end{smallmatrix}\right)$ with $r>0$. On the support all the finite valuations of the determinant are even, whence $r=c^{-2}$ for some $c\in\Q_{>0}$. Unfolding both unipotent sums and multiplying the representative by the rational scalar $c$, whose central factor cancels globally, we obtain the finite integral
\[
 H_b(m,n;c)=\int_{\mathbb A_{\rm fin}^2}
 b\!\begin{pmatrix}-cx&-c^{-1}-cxy\\ c&cy\end{pmatrix}
                    \mathbf e_{\rm fin}(-mx+ny)\dd x\dd y .
\]
This is \cite[(1.6)]{hpy} in determinant one. By compactness modulo the center, the entries of a determinant-one matrix in the support belong to $b_L^{-1}\widehat{\Z}$ for some fixed $b_L$. In particular $b_Lc$ is a positive integer and $x,y\in(b_Lc)^{-1}\widehat{\Z}$. The volume is at most $(b_Lc)^2$.

We specify the integration in the two heights, since the Whittaker functions depend on the spectral parameter. Divide the double Fourier coefficient by $\sqrt{y_1y_2}$, set $my_1=ny_2=w$ and integrate over $0<w<\infty$ with measure $\dd w$. By \cite[Proposition~7.5, (7.7)]{kl},
\[
 \int_0^\infty K_{\ii t}(2\pi w)^2\dd w
       =\frac{\pi}{8\cosh(\pi t)},\qquad |\Im t|<1/2.
\]
Absolute convergence follows from \cite[(7.8)--(7.9)]{kl} and Cauchy--Schwarz, since our orthonormal basis extends to one of the full cusp space. The adelic squared norm is $\nu(L)^{-1}$ times the squared norm for $\dd\mu$. Thus the spectral side is $\pi\nu(L)\mathcal K_L(m,n;h)/8$.

For fixed positive heights the unfolding is over a compact set of unipotent representatives and involves only finitely many rational matrices modulo the center. We perform the finite orbital integrals at these heights first. To integrate the open cell term by term we need $\sum_{c\in\mathcal D_L}|H_b(m,n;c)|/c^2<\infty$ for fixed $m,n$. Let $S$ be a finite set of primes containing the divisors of $Lb_L$ and all places where the test is nonspherical. Write $c=c_0c_1/d$, where $d\mid b_L$, $c_1$ is supported on $S$ and $c_0$ is prime to $S$, the fraction being reduced. In the local integral put $a=-cx$, $d'=cy$. The upper right entry is $(ad'-1)/c$ and the measure becomes $|c|_p^{-2}\dd a\,\dd d'$. Outside $S$ the conditions are $a,d'\in\Z_p$ and $ad'\equiv1\bmod c\Z_p$. For $p^k\Vert c_0$ the integral is an ordinary Kloosterman sum modulo $p^k$, with both arguments multiplied by the same unit, and for $p\nmid c_0$ it is one. By the Weil bound \cite[Theorem~9.1]{kl} the product outside $S$ is $\ll_{m,n,\eps}c_0^{1/2+\eps}$. At $p\in S$ the three entries $a,d',(ad'-1)/c$ are bounded in absolute value by a fixed $A_p\ge1$. If $A_p|c|_p<1$ then $|ad'|_p=1$, so $|a|_p\ge A_p^{-1}$ and $d'$ lies in a ball about $1/a$ of radius at most $A_p^2|c|_p$. This gives $O_{p,b}(|c|_p^{-1})$ for the local integral. For $A_p|c|_p\ge1$ the trivial bound is $O_{p,b}(1)$. Hence $|H_b(m,n;c)|\ll_{b,m,n,\eps}c_0^{1/2+\eps}c_1$, which suffices since $\sum_{c_1}c_1^{-1}=\prod_{p\in S}(1-p^{-1})^{-1}$.

For each $c$ the absolute integral at infinity is $\ll_{h,m,n}c^{-2}$. Indeed the substitutions in \cite[(7.26)]{kl} extract $\sqrt{mn}/c^2$ and leave, on taking absolute values, the integral of
$|k(x_1+\ii y,-1/(x_2+\ii y))|\,\dd x_1\dd x_2\dd y/y$, where $k$ is the point-pair kernel of $b_\infty$. On its support $x_2^2+y^2\asymp1$ and $|x_1+x_2/(x_2^2+y^2)|\ll y$ by bounded hyperbolic distance. Thus the integral converges. By \cite[(3.17), Propositions~7.9 and~7.11]{kl} the integrated real factors are $\pi\mathcal H[h]/8$ for the diagonal and $\pi\Phi_h(4\pi\sqrt{mn}/c)/(8c)$ for the open cell. The latter calculation uses only real scaling and holds for every $c>0$. Multiplying by the respective finite integrals and dividing by $\pi\nu(L)/8$ gives \eqref{projectedbk} with $S_L=H_b/\nu(L)$ in the indicated order of the Fourier variables.

For both $J=\varnothing$ and $J\ne\varnothing$ we now pass from Paley--Wiener tests to those of the lemma. Divide $h$ by $(r^2+1/4)(r^2+9/4)$ and write $u$ for the quotient. Choose $\eta>0$ so that $u$ is holomorphic and rapidly decreasing on $|\Im r|\le2+\eta$. In the convention $\widehat u(v)=\int_\R u(r)\e^{-\ii vr}\dd r$, a shift by $-\ii(2+\eta)\operatorname{sgn}(v)$ gives $\widehat u^{(j)}(v)\ll_j\e^{-(2+\eta)|v|}$ for each $j$. Multiply $\widehat u(v)$ by a smooth even cutoff equal to one on $[-R,R]$ and zero outside $[-2R,2R]$, obtained by dilation of a fixed function. Invert and restore the polynomial. Integration by parts in $v$ gives convergence in all Schwartz seminorms on $|\Im r|\le2$ as $R\to\infty$.

For each index $m$ the classical formula \cite[Theorem~8.1]{kl} applied at $(m,m)$ with $(A^2+r^2)^{-k}$ for sufficiently large $A,k$ gives a finite positive spectral majorant. The strip for this auxiliary test can be made arbitrarily wide by increasing $A$. The cuspidal diagonal of our subspace is bounded by the full diagonal. Cauchy--Schwarz handles distinct indices, and \eqref{exactcts} bounds the classical continuous term. On the geometric side move the Bessel integral to $\Im r=-2$. The imposed zeros cancel the crossed poles. For $0<x\le1$ the power series of $J$ bounds the transform by a continuous seminorm times $x^4$, summable against $|S_L|/c\ll_N c$. For fixed $m,n$ only finitely many moduli give $x>1$. This proves the lemma.
\end{proof}

\subsection{Removal of the oldforms}
Restrict the sum in $\mathcal K_B$ to $g\in\mathcal F$ and denote it by $\mathcal K^{\rm new}$. With $g$ normalized on $X_0(B)$ put $\alpha_g=|\rho_g(1)|^2/\cosh(\pi t_g)$. We claim that for $m$ and $n$ prime to all $p\in I\cup J$,
\begin{equation}\label{exactnew}
 \mathcal K^{\rm new}(m,n;h)=\sum_{b\mid B_1}\frac{\mu_{\rm M}(b)}{b}
 \sum_{u\mid b^\infty}\frac{\overline{\omega^*(u)}}u\,
                  \mathcal K_{B/b}(u^2m,n;h).
\end{equation}
Here $\mu_{\rm M}$ denotes the M\"obius function and $u\mid b^\infty$ means that all prime factors of $u$ divide $b$. We use the primitive character $\omega^*$ inducing $\omega$ since the primes in $I$ divide $B$ but are unramified for $\omega$.

Let $p\in I$ divide $L$ and let $g$ be a joint eigenvector of norm one at level $L/p$. On $g(z),g(pz)$ the Gram matrix at level $L$ has both diagonal entries $p+1$ and off-diagonal entries $\sqrt p\,\lambda_g(p)$ and its conjugate, in some order \cite[Lemma~3.13]{hum}. For $g$ old at another prime, expand in the dilation basis of its primitive representation. The $p$-part of each Gram entry is the same local matrix. Sesquilinearity gives the assertion and shows that different orthogonal vectors at $L/p$ give orthogonal blocks. Only $g(z)$ contributes to coefficients prime to $p$. Hence the old contribution is multiplied by the first entry of the inverse Gram matrix,
\[
 \frac{p+1}{(p+1)^2-p|\lambda_g(p)|^2}
   =\frac1p\sum_{r\ge0}
              \frac{\overline{\omega^*(p)}^{\,r}\lambda_g(p^{2r})}{p^r}.
\]
This follows by summing the Hecke recurrence. Indeed the series in $X$ with coefficients $\overline{\omega^*(p)}^{\,r}\lambda_g(p^{2r})$ is $(1+X)/((1+X)^2-|\lambda_g(p)|^2 X)$. At good indices we use \cite[Theorem~1]{bb},
\begin{equation}\label{goodbound}
 |\lambda_g(k)|\le d(k) k^\vartheta,\qquad \vartheta=7/64 ,
\end{equation}
where $d(k)$ is the divisor function. Hence the series converges absolutely and uniformly in $g$. Taking tensor products over $I$ and applying inclusion and exclusion gives \eqref{exactnew}. There are no further oldforms to remove. The projectors prescribe the components at $J$ and the central character forces conductor exponent $v_p(B)$ at each $p\in P$.

\subsection{The diagonal at the ramified primes}
We have left the unramified character $\beta_p$ of \eqref{maxps} free to vary with $g$. To average Laurent monomials in its values, take $\mathbf j=(j_p)_{p\in P}$ with integer entries and write $a_\pm=\prod_{p\in P}p^{\max(\pm j_p,0)}$. For $k,\ell$ prime to $N$ put
\[
   b_g(k)=\overline{\omega^*(k)}\lambda_g(k^2),\qquad
   \mathbf z_g^{\mathbf j}=\prod_{p\in P} z_p(g)^{j_p}.
\]
The Hecke relations give $b_g(k)\in\R$. The normalized newform coefficients and $|z_p(g)|=1$ imply
\begin{equation}\label{montrace}
 \sum_{g\in\mathcal F}\alpha_g h(t_g)b_g(k)b_g(\ell)\mathbf z_g^{\mathbf j}
 =\overline{\omega^*(k)}\omega^*(\ell)
      \mathcal K^{\rm new}(a_+k^2,a_-\ell^2;h).
\end{equation}
The same factorization holds on the oldspaces in \eqref{exactnew}. Indeed the dilation indices are supported on $I$, so only the undilated term contributes to a Fourier coefficient prime to $I$. The additional index $u^2$ involves only primes unramified at the lower level.

The diagonal in \eqref{projectedbk} requires $u^2 a_+k^2=a_-\ell^2$. Taking valuations first at $I$ and then at $P$ gives $u=1$, $\mathbf j=0$ and finally $k=\ell$. Thus for a Laurent polynomial in $\mathbf z_g$ the diagonal picks out precisely its constant coefficient, with multiplier
\begin{equation}\label{newmass}
                c_B=c_\Sigma\prod_{p\in I}(1-p^{-1})>0 .
\end{equation}
The truncation in Section~\ref{twistmoment} justifies this extraction uniformly in $k$.

\section{The first moment of the twisted adjoint}\label{twistmoment}
Fix $s=\sigma+\ii\tau$ with $1/2\le\sigma<1$. We shall take the first moment over $\mathcal F^+=\{g\in\mathcal F:t_g\in\R,\ t_g\ge1\}$. Thus we omit only finitely many forms and sum over both parities. Two features of the average are worth noting. We retain an auxiliary Hecke eigenvalue to separate the two terms of the functional equation on the critical line. At the center, for a real twist, these terms coincide and we must determine their relative sign.

\subsection{The conductor and the root number}
Write $A_g(w,\theta)=L(w,\operatorname{Ad}\pi_g\otimes\theta)$ for $\theta=\xi$ or $\bar\xi$. At $p\in I\cup J$ the adjoint parameter is fixed, as it is insensitive to scalar twists. At $p\in P$ the three characters after twisting are
\[
       \theta_p,\qquad \theta_p\omega_p^{-1}\beta_p^2,\qquad
                   \theta_p\omega_p\beta_p^{-2}.
\]
Since $\beta_p$ is unramified, the conductor is independent of it. If $\theta$ ramifies at $p\nmid N$, the local $L$-factor is one and the conductor exponent is $3a(\theta_p)$, where $a(\lambda)$ denotes the conductor exponent of $\lambda$. The unramified multipliers in the epsilon factor cancel since the product of the three adjoint characters before twisting is trivial.

Hence the conductor $C$ is constant on our family. For the standard additive character the root number is the Laurent monomial
\begin{equation}\label{varyeps}
 \epsilon(\mathbf z)=\epsilon_0\prod_{p\in P}
     z_p^{\,2(a(\xi_p\omega_p^{-1})-a(\xi_p\omega_p))},
 \qquad |\epsilon_0|=1.
\end{equation}
Indeed an unramified unitary twist by $\beta$ multiplies the local root number of $\lambda$ by $\beta(p)^{a(\lambda)}$ for this choice of additive character. At infinity both inducing characters have the same parity, so the three characters of the twisted adjoint are $\xi_\infty|\cdot|^{\ii\nu t_g}$, $\nu=0,\pm2$. The root number there is $W_\infty(\xi_\infty)^3$, independent of $g$. Putting $\gamma(w,r)=C^{w/2}\prod_{\nu=0,\pm2}\Gamma_\R(w+a+\ii\nu r)$ we have
\begin{equation}\label{twfe}
 \gamma(w,t_g)A_g(w,\xi)=
   \epsilon(\mathbf z_g)\gamma(1-w,t_g)A_g(1-w,\bar\xi).
\end{equation}
We recall why these are the factors in the functional equation of the adjoint lift \cite{gj}, particularly when a prime divides both $N$ and $Q$. Apply \cite[Theorem~M]{ram} to $\pi_g$ and $\widetilde\pi_g\otimes\xi$. The unramified identities and strong multiplicity one identify the isobaric tensor product with $\xi\boxplus(\operatorname{Ad}\pi_g\otimes\xi)$. Local Langlands for pairs identifies the Rankin--Selberg factors with those of the tensor product of the Weil--Deligne parameters. Dividing out the character $\xi$ gives the claimed factors, including the epsilon factors. For $N=1$ see \cite[Theorem~6.15 and (6.11)]{ms}.

In the dihedral case the adjoint is the sum of a quadratic character and the degree-two induction of the quotient of the inducing character by its conjugate. This quotient is trivial on the ideles of the base field. Conjugation inverts it, so if invariant it is quadratic and its induction splits into finite order characters. Thus for any finite order twist the only possible poles of the completed function are at $0$ and $1$, of order at most three.

\subsection{The central sign}\label{rootsign}
\begin{lemma}\label{signnew}
Let $\pi$ be any weight-zero cuspidal representation with finite order central character $\Omega$ and let $\xi$ be real. With normalized local root numbers $W_v$ we have
\begin{equation}\label{roots}
 W_v(\operatorname{Ad}\pi_v\otimes\xi_v)=\Omega_v(-1)W_v(\xi_v)^3,
 \qquad W(\operatorname{Ad}\pi\otimes\xi)=1 .
\end{equation}
\end{lemma}
\begin{proof}
For a principal series induced by $\mu_1,\mu_2$, including at infinity, the three characters are $\xi_v,\xi_v\mu_1/\mu_2,\xi_v\mu_2/\mu_1$. The last two are contragredient, so the product of their root numbers is $\xi_v(-1)\Omega_v(-1)$. Now $W_v(\xi_v)^2=\xi_v(-1)$ gives the local identity. For a twist of Steinberg, $\Omega_v$ is a square and the adjoint is the special block of length three. After twisting, its semisimplification consists of $\xi_v|\cdot|^j$ for $j=-1,0,1$. The real shifts leave the phases unchanged. The monodromy correction is trivial for ramified $\xi_v$ and has phase $(-\xi_v(p))^2=1$ otherwise.

It remains to treat the supercuspidal places. Let $r$ be the two-dimensional Weil parameter at such a place. Its image is finite. Indeed the image of inertia is finite, so some power of Frobenius centralizes it and hence acts by a scalar, by irreducibility. This scalar has finite order since $\det r=\Omega_v$ does. On the space of two by two matrices with quadratic form $\det X$ the action $X\longmapsto \xi_v(g)r(g)Xr(g)^{-1}$
realizes $\xi_v\oplus(\operatorname{Ad}r\otimes\xi_v)$ in $\mathrm{SO}_4(\C)$. It lifts to $\operatorname{Spin}_4(\C)=\mathrm{SL}_2(\C)\times\mathrm{SL}_2(\C)$ exactly when $\Omega_v$ has a character square root. In fact if $\lambda^2=\Omega_v$ then $(r/\lambda,\xi_v r/\lambda)$ is a lift. Conversely a lift acts by $X\mapsto A(g)XB(g)^{-1}$. Taking $X=1$ gives $B=\xi_v A$. Thus $A$ agrees projectively with $r$ and the scalar ratio is a character whose square is $\Omega_v$ or its inverse.

By local class field theory a finite order character of $\Q_p^\times$ has a square root exactly when it is trivial on $-1$. On $p^\Z$ choose a square root freely. On the finite cyclic part of the units this is the usual criterion for a square in its character group. On the remaining factor isomorphic to $\Z_p$, a character of order $p^k$ has a square root of order dividing $p^{k+1}$, also at $p=2$. Deligne's formula \cite[Corollary~7.2]{gr} therefore gives root number $\Omega_v(-1)$ for the four-dimensional representation. Divide by $W_v(\xi_v)$ and use $W_v(\xi_v)^4=1$.

Finally $\prod_v\Omega_v(-1)=1$, and a real primitive Dirichlet character has global sign $+1$ by the quadratic Gauss sum formula. This proves \eqref{roots}.
\end{proof}

Local signs can of course be negative. For the even character obtained by multiplying the quadratic characters modulo $3$ and $7$, both $\Omega_3(-1)$ and $\Omega_7(-1)$ are $-1$. For nonreal $\xi$ the two sides of the functional equation may involve different functions. If the twist is self-dual then $\operatorname{Ad}\pi\otimes\xi^2\simeq\operatorname{Ad}\pi$, and comparison of determinants gives $\xi^6=1$. The twist is then isomorphic to the twist by the real character $\xi^3$, so its sign is again $+1$.

\subsection{Removal of the ramified factors}
Define the Laurent polynomial $P_\theta(w,\mathbf z)$ by
\[
      P_\theta(w,\mathbf z_g)=\prod_{p\mid N}L_p(w,\operatorname{Ad}\pi_{g,p}\otimes\theta_p)^{-1}.
\]
More precisely, at $p\in P$ include $1-\lambda(p)p^{-w}$ for each unramified character $\lambda$ in the three-term list above, replacing $\beta_p(p)$ by the variable $z_p$. At $I\cup J$ use the fixed reciprocal local factors. These local parameters are tempered. Thus $P_\theta$ has no zero for $\Re w>0$ on $|z_p|=1$. For $\Re w$ large we have
\begin{equation}\label{twdirichlet}
 P_\theta(w,\mathbf z_g) A_g(w,\theta)=
       \sum_{\substack{n,d\ge1\\ \gcd(nd,N)=1}}
        b_g(n)\theta(nd^2)(nd^2)^{-w}.
\end{equation}
Indeed at a good prime with Satake parameters $\alpha,\beta$ the generating series of $b_g(p^k)$ is $(1+X)/((1-\alpha X/\beta)(1-\beta X/\alpha))$, and the $d$-sum supplies $(1-X^2)^{-1}$.

We want to use \eqref{twdirichlet} on both sides of \eqref{twfe}, retaining the symmetry of the contour integral under $v\mapsto-v$. To this end put
\[
 D_s(v,\mathbf z)=\prod_{\pm} P_\xi(s\pm v,\mathbf z)P_{\bar\xi}(1-s\pm v,\mathbf z).
\]
It is even in $v$. Write $D_0(\mathbf z)=D_s(0,\mathbf z)$ and
\[
   R_+(v,\mathbf z)=\frac{D_s(v,\mathbf z)}{P_\xi(s+v,\mathbf z)},\qquad
   R_-(v,\mathbf z)=\frac{\epsilon(\mathbf z)D_s(v,\mathbf z)}
                             {P_{\bar\xi}(1-s+v,\mathbf z)} .
\]
The denominators cancel identically. Hence both $R_\pm$ are Laurent polynomials with entire coefficients bounded on fixed vertical strips in $v$. The diagonal in \eqref{montrace} sees only the constant term. We may therefore multiply by a monomial $Z(\mathbf z)$ chosen so that
\[
  d_+=[\mathbf z^0]\, Z R_+(0,\mathbf z)\ne0,\qquad
  d_-=[\mathbf z^0]\, Z R_-(0,\mathbf z).
\]
Here $[\mathbf z^0]$ denotes the constant Laurent coefficient. Such a $Z$ exists since $R_+(0,\mathbf z)$ does not vanish on the unit torus. Take $Z=1$ if $P$ is empty.

For real $\xi$ the two conductor exponents in each difference in \eqref{varyeps} coincide. The local calculation in Lemma~\ref{signnew} applies to every choice of parameters with central character $\omega$. The product of the local signs is $\prod_v\omega_v(-1)W(\xi)^3=1$. Thus $\epsilon(\mathbf z)\equiv1$ even before we know that $\mathcal F$ is nonempty. At $s=1/2$ we get $R_+=R_-$ and $d_+=d_-\ne0$.

\subsection{The moment formula}
Fix $0\le H\in C_c^\infty((1,2))$ not identically zero. Use $q_{10}$ from \eqref{evenh} and put
\begin{align*}
 k_T(r)&=\frac{q_{10}(r)}{\sqrt\pi}
 \int_T^{2T} H(K/T)\big(\e^{-(r-K)^2}+\e^{-(r+K)^2}\big)\dd K,\\
 \mathcal H_T[b]&=\frac1{\pi^2}\int_\R r k_T(r)\tanh(\pi r)b(r)\dd r,\qquad
 H_T^+=\mathcal H_T[1],\qquad
 H_T^-=\mathcal H_T\!\left[\frac{\gamma(1-s,r)}{\gamma(s,r)}\right].
\end{align*}
Integration by parts in $K$ moves each derivative onto $H$ at cost $T^{-1}$. Thus $k_T^{(h)}(r)\ll_h T^{-h}$ in $|\Im r|\le 5/2$, with rapid decay in $T+|\Re r|$ outside $T/2\le|\Re r|\le3T$. Rescaling and Stirling give
\begin{equation}\label{twmainweights}
 H_T^+\sim\frac{2T^2}{\pi^2}\int_1^2 vH(v)\dd v,\qquad
 H_T^-\ll_{s,Q} T^{3-2\sigma}.
\end{equation}

\begin{theorem}\label{twavg}
Let $(\ell,NQ)=1$ with $\ell$ fixed. Put
\[
 M_\ell=\sum_{g\in\mathcal F^+}\alpha_g k_T(t_g)b_g(\ell)
         Z(\mathbf z_g)D_0(\mathbf z_g)A_g(s,\xi).
\]
Write $L_\theta(w)=L^{(N)}(2w,\theta^2)$ with $\theta^2$ taken modulo $Q$. Unless $s=1/2$ and $\xi$ is real,
\begin{equation}\label{twavgmain}
 \frac{M_\ell}{c_B}=d_+H_T^+\frac{\xi(\ell)}{\ell^s} L_\xi(s)
 +d_-H_T^-\frac{\bar\xi(\ell)}{\ell^{1-s}} L_{\bar\xi}(1-s)+o(T^2).
\end{equation}
For $s=1/2$ and real $\xi$, with $\kappa_{N,Q}=\prod_{p\mid NQ}(1-p^{-1})$,
\begin{equation}\label{twavgcentre}
 \frac{M_\ell}{c_B}=d_+ H_T^+\frac{\xi(\ell)}{\sqrt\ell}
       \kappa_{N,Q}\log T+O(T^2).
\end{equation}
All constants may depend on the fixed level, characters, local choices, $s$ and $\ell$.
\end{theorem}

\subsection{The approximate functional equation}
For the proof of Theorem~\ref{twavg} we use the even function
\[
 G_s(v)=\e^{v^2}
 \left(1-\frac{v^2}{s^2}\right)^3
 \left(1-\frac{v^2}{(1-s)^2}\right)^3
 \begin{cases}
   1-v^2/(s-1/2)^2,&s\ne1/2,\\
   1,&s=1/2.
 \end{cases}
\]
Take $(z_+,\theta_+)=(s,\xi)$ and $(z_-,\theta_-)=(1-s,\bar\xi)$. For $\delta\in\{+,-\}$ write $(z,\theta)=(z_\delta,\theta_\delta)$ and expand
\[
 Z(\mathbf z)R_\delta(v,\mathbf z)=
       \sum_{\mathbf j} r_{\delta,\mathbf j}(v)\mathbf z^{\mathbf j},
 \qquad r_{\delta,\mathbf 0}(0)=d_\delta.
\]
Only finitely many exponents occur. Define
\[
 V_{\delta,\mathbf j}(m,r)=\frac1{2\pi\ii}\int_{(6)}
   G_s(v)\frac{\gamma(z+v,r)}{\gamma(s,r)}
     r_{\delta,\mathbf j}(v)m^{-v}\frac{\dd v}{v}.
\]
Move the line of integration of $G_s(v)D_s(v,\mathbf z_g)\gamma(s+v,t_g)A_g(s+v,\xi)/(\gamma(s,t_g)v)$ from $6$ to $-6$. The first two polynomial factors in $G_s$ remove the possible poles of the completed function. The Gaussian dominates its vertical growth and the local polynomial is bounded in this strip. Thus the only residue is $D_0(\mathbf z_g)A_g(s,\xi)$. On the new line use \eqref{twfe}, replace $v$ by $-v$ and recall that $D_s$ is even. Multiplying by $Z$ and inserting \eqref{twdirichlet} gives
\begin{equation}\label{twafe}
 Z(\mathbf z_g)D_0(\mathbf z_g) A_g(s,\xi)=
 \sum_{\delta,\mathbf j}\mathbf z_g^{\mathbf j}
 \sum_{\substack{n,d\ge1\\ \gcd(nd,N)=1}}
 \frac{b_g(n)\theta_\delta(nd^2)}{(nd^2)^{z_\delta}}
               V_{\delta,\mathbf j}(nd^2,t_g).
\end{equation}
Thus all the dependence on the varying local characters at $P$ is carried by finitely many Fourier indices, independently of $T$.

Write $b=\Re z$. For real $T/2\le |r|\le3T$ and any fixed $A_0>0$,
\begin{equation}\label{twV}
 \partial_r^h V_{\delta,\mathbf j}(m,r)\ll_{A_0,h,s,Q,N} m^{-A_0}T^{A_0+b-\sigma-h}.
\end{equation}
Move to $\Re v=A_0$. For $|\Im v|\le T/4$, Stirling for the two gamma ratios with large imaginary parts gives $T^{A_0+b-\sigma}$ times a polynomial in $1+|v|$ and at most $\exp(O_s(1+|\Im v|))$. In each logarithmic derivative the two leading logarithms for the same sign cancel. More explicitly, the $h$-th derivative of the log ratio for $h\ge1$ is $O_{s,A_0,h}((1+|v|)^{h+1}T^{-h})$ by the differentiated Stirling expansion. The remaining gamma factor is independent of $r$. The tail $|\Im v|>T/4$ is rapidly decreasing by the Gaussian, even with the exponential growth of the reciprocal gamma factors. On the original line $A_0=6$ this reasoning also works on $|\Im r|\le5/2$ in the window and gives polynomial growth outside. The numerator gamma factors have no poles there. Thus $k_TV_{\delta,\mathbf j}$ is even, holomorphic on this strip and rapidly decreasing at infinity.

Put $Y=T^{201/200}$ and $U=T^{49/50}$. We record first that at each of the finitely many levels $L$ the harmonic mass on $T/2\le t_g\le3T$ is $O_N(T^2)$. In \eqref{projectedbk} take $m=n=1$ and a test of the form $k_T$, with $H$ replaced by a nonnegative smooth function supported in $(1/4,4)$ and equal to one on $[1/3,7/2]$, integrating over its full support. The resulting test is bounded below by a positive constant on our interval. The diagonal is $O(T^2)$ and \eqref{exactcts} gives $O(T^{1+\eps})$. The estimate \eqref{twphi} below, with $V=1$, makes the geometric sum negligible to any order. Its proof uses only derivative bounds for the test. The exceptional parameters likewise contribute $O_A(T^{-A})$ for every $A$.

We may therefore restrict \eqref{twafe} to $nd^2\le Y$ in the moment, with error $O_A(T^{-A})$. Indeed, by \eqref{goodbound} and \eqref{twV} we may reserve a fixed power of $T/m$ for absolute summation and take $A_0$ arbitrarily large in the remaining factor $(T/m)^{A_0}$ for $m>Y$. Outside the spectral interval the original line $\Re v=6$ and the rapid decay of $k_T$ suffice. In the truncated sums we may now restore the finitely many omitted spectral parameters at a cost of $O_A(T^{-A})$, since $k_T(r)$ is negligible there and the integral defining $V_{\delta,\mathbf j}$ is regular for $|\Im r|\le1/2$.

\subsection{Truncation of the oldform sum}
We apply \eqref{montrace} and \eqref{exactnew} with indices $a_+n^2,a_-\ell^2$ and $h(r)=k_T(r)V_{\delta,\mathbf j}(nd^2,r)$. The choice of $U$ must allow us both to truncate the $u$-sum in \eqref{exactnew} and to stay below the transition range of the Bessel transform. We estimate the tail on the spectral side. For $a_1\mid B_1$ and $u\mid a_1^\infty$, the indices $un,\ell$ are prime to $B/a_1$ and the fixed factors $a_+,a_-$ contribute only unit phases. By \eqref{goodbound} and \eqref{twV} with $A_0=\eps$, the contribution of $u>U$ for this $a_1$, summed over the Dirichlet coefficients, is
\begin{align*}
 &\ll T^{2+b-\sigma+O(\eps)}
   \sum_{nd^2\le Y}(nd^2)^{-b} n^{2\vartheta+\eps}
   \sum_{\substack{u\mid a_1^\infty\\u>U}}u^{-1+2\vartheta+\eps}\\
 &\ll T^{2+b-\sigma+O(\eps)}
           Y^{1-b+2\vartheta} U^{-1+2\vartheta}.
\end{align*}
For the last bound we used $\sum_{u\mid a_1^\infty}u^{-\eps}<\infty$, absorbing powers of $T^{O(\eps)}$. Summation in $n$ leaves a convergent $d$-sum. The exponent of $T$ in excess of $2$, apart from $O(\eps)$, is at most
\[
 \frac{201}{200}(1/2+2\vartheta)-\frac{49}{50}(1-2\vartheta)
       =-\frac{277}{6400}<0 ,
\]
since $b-\sigma+(201/200)(1-b)$ decreases with $\sigma$ for both $b=\sigma$ and $b=1-\sigma$. Thus the discarded contribution is $o(T^2)$.

For the retained terms apply Lemma~\ref{partialbk}. By \eqref{exactcts} and \eqref{twV} the total continuous contribution is
\[
 \ll T^{1+b-\sigma+O(\eps)}Y^{1-b}=o(T^2),
\]
since the weights $u^{-1}$ are summable on each fixed prime support. The diagonal has coefficient $c_B$ by \eqref{newmass}. We are left with the orbital integrals in the open cell.

\subsection{The Bessel transform below the transition range}
For $c\in\mathcal D_{B/a_1}$ the Bessel argument $x=4\pi u\ell n\sqrt{a_+a_-}/c$ is $\ll_{N,\ell}UY\ll_{N,\ell} T^{397/200}$. We claim that, uniformly for the functions $h$ above and $T$ large enough,
\begin{equation}\label{twphi}
 |\Phi_h(x)|\ll_A T^{-A}\min(1,x^3)
                    \qquad(0<x\le T^{199/100}).
\end{equation}
Put $W(r)=r h(r)\tanh(\pi r)$ and $\widehat W_c(u)=\int_0^\infty W(r)\cos(2ru)\dd r$. Pairing $r$ and $-r$ in the Bessel integral gives
\[
 \Phi_h(x)=\frac8{\pi^2}\int_0^\infty
             \cos(x\cosh u)\widehat W_c(u)\dd u .
\]
Indeed the truncated cosine integral in \cite[(4.23)]{ba} has error $O((1+|r|)/(x\e^V))$ at cutoff $V$. Integrate first at finite $V$ and then let $V$ tend to infinity for each $x>0$.

By \eqref{twV} with $A_0=6$ and $b\le\sigma$, $\|W^{(k)}\|_1\ll_k T^{8-k}$. The even extension is smooth, with every derivative at zero rapidly small. Integration by parts and Fourier inversion give, for all fixed $j,k\ge0$,
\[
 |\widehat W_c(u)|\ll_k T^8(1+T|u|)^{-k},\qquad
 \int_0^\infty u^{2j}\widehat W_c(u)\dd u
       =O_{j,A}(T^{-A}).
\]
For $0\le u\le1$ expand $\cos(x\cosh u)$ in powers of $u^2$ through degree $J-1$. Since all derivatives of $\cosh\sqrt v$ are bounded on $[0,1]$, the error is $O_J((1+x)^J u^{2J})$ and the coefficients grow at most polynomially in $x$. By the first bound we may extend each polynomial integral to infinity with negligible error. The second then disposes of every term. Hence $|\Phi_h(x)|\ll_{A,J} T^{-A}+T^7((1+x)/T^2)^J$.
Taking $J$ sufficiently large gives arbitrary saving in $T$ in the stated range. To sum over $c$ we need decay also as $x\to0$. For $0<x\le1$ move the original $r$-integral to $\Im r=-2$. The zeros of $q_{10}$ remove the two poles crossed, and the power series for $J$ and Stirling give
\[
 \left|\frac{J_{4+2\ii v}(x)}{\cosh(\pi(v-2\ii))}\right|
             \ll x^4(1+|v|)^{-9/2}.
\]
Thus $\Phi_h(x)\ll T^8 x^4$. Taking this bound to the power $3/4$ and the bound $O_A(T^{-A})$ to the power $1/4$ proves \eqref{twphi}. Since $|S_L|/c\ll_N c$ and the moduli have bounded denominator,
\[
 \sum_{c\in\mathcal D_L} c\min(1,(4\pi u\ell n\sqrt{a_+a_-}/c)^3)
       \ll_{N,\ell} (un)^2 .
\]
It follows that the entire off-diagonal is $O_A(T^{-A})$ for every $A$, even after summation over $n,d,u$.

\subsection{Evaluation of the diagonal}
The diagonal forces $\mathbf j=0$, $u=1$ and $n=\ell$. Restoring the $d$-sum by \eqref{twV}, we obtain for each $\delta$ the following contribution to $M_\ell/c_B$, with error $O_A(T^{-A})$ for every $A$,
\begin{equation}\label{twdiag}
 \theta(\ell)\ell^{-z}\mathcal H_T\!\left[
 \frac1{2\pi\ii}\int_{(6)}
 \frac{G_s(v)\gamma(z+v,r)}{\gamma(s,r)}
 \ell^{-v}r_{\delta,\mathbf0}(v)L_\theta(z+v)\frac{\dd v}{v}\right].
\end{equation}
Here $L_\theta(z+v)$ comes from summing over $d$ prime to $N$. Shift to $\Re(z+v)=b_0=(1-\sigma)/2>0$. The gamma estimates above and polynomial growth of the fixed Dirichlet $L$-function give $O(T^{2+b_0-\sigma})=o(T^2)$ on the new line after averaging. We cross no poles of the gamma or local factors. For $s\ne1/2$ the last factor of $G_s$ removes the possible pole at $v=1/2-z$ for either value of $z$. For $s=1/2$ and $\xi$ nonreal, $\theta^2$ is nonprincipal. In all these cases the residues at $v=0$ give \eqref{twavgmain}.

There remains $s=1/2$ with $\xi$ real. The pole at $v=0$ is now double and the two residues add by Lemma~\ref{signnew}. In each term $L_\xi(1/2+v)=\kappa_{N,Q}/(2v)+O(1)$ and $r_{\delta,\mathbf0}(v)=d_++O(v)$. The residue in the brackets in \eqref{twdiag} is
\[
  \frac{d_+\kappa_{N,Q}}{2}
       \left(\frac{\gamma'}{\gamma}(1/2,r)-\log\ell\right)+O(1)
       =\frac{d_+\kappa_{N,Q}}2\log T+O(1).
\]
The derivative is in the first variable. The derivative of the Laurent coefficient contributes only a bounded term. The last equality follows from Stirling in the window, and the tails are negligible. Adding the two residues proves \eqref{twavgcentre} and completes the proof of Theorem~\ref{twavg}.

\section{Nonvanishing and the common order of the periods}\label{deletion}
\subsection{Nonvanishing with finitely many Euler factors omitted}
The first moment in Theorem~\ref{twavg} and the root number calculation in Section~\ref{rootsign} give the nonvanishing needed for Theorem~\ref{dirthm} once we take account of the Euler factors omitted in \eqref{primitiveproduct}. To the left of the critical line we shall use the functional equation for the full adjoint $L$-function, keeping the omitted local factors at the original point. This distinction matters at unramified primes where temperedness is unknown.

\begin{lemma}[Nonvanishing at fixed level and character]\label{adjnonvan}
Let $N$ and $\psi$ be as in Theorem~\ref{dirthm}. Fix $s$ with $0<\Re s<1$, a primitive Dirichlet character $\xi$ and a finite set of primes $S$. Infinitely many $f\in\mathcal B_N(\psi)$ with real spectral parameter satisfy
\[
                 L^S(s,\operatorname{Ad}\pi_f\otimes\xi)\ne0,
\]
where $L^S$ omits the factors in $S$. For real $\xi$ the global root number is $+1$.
\end{lemma}

\begin{proof}
We work first with $g\in\mathcal F^+$. By temperedness at the primes of $N$ the local factors there are units throughout the open strip. At $p\mid Q$ outside $N$ they are one. For $p\in S_0=\{p\in S:p\nmid NQ\}$ write $u_p=\xi(p)p^{-s}$. Then
\[
 L^S(s,\operatorname{Ad}\pi_g\otimes\xi)=c_g(s)P_g^* A_g(s,\xi),\qquad
 P_g^*=\prod_{p\in S_0}(1-u_p)(1+u_p+u_p^2-u_p b_g(p)),
\]
where $c_g(s)$ is a nonvanishing product of reciprocal local factors at primes dividing $N$. Indeed $b_g(p)=|\lambda_g(p)|^2-1=1+\alpha/\beta+\beta/\alpha$. We may even require $|\lambda_g(p)|^2$ to avoid finitely many prescribed values $c$ at any fixed finite set of primes outside $NQ$. For this we enlarge $S_0$ and multiply $P_g^*$ by the corresponding factors $1+b_g(p)-c$.

Take $(w,\theta)=(s,\xi)$ for $\Re s\ge1/2$ and $(w,\theta)=(1-s,\bar\xi)$ otherwise. Since $t_g$ is real, \eqref{twfe} shows that $A_g(s,\xi)$ and $A_g(w,\theta)$ vanish simultaneously. We apply Theorem~\ref{twavg} at $(w,\theta)$ with the corresponding $Z,D_0$ and $d_+$, leaving $P_g^*$ at $s$. The local choices at $N$ are unchanged. In the first main term the effect of inserting $b_g(\ell)$ is multiplication by $\theta(\ell)\ell^{-w}$, and in the second by $\bar\theta(\ell)\ell^{w-1}$. Both rules extend by linearity and are multiplicative on disjoint prime supports.

We want the first term to survive insertion of $P_g^*$. Fix $p\in S_0$ and write $e_k=b_g(p^k)$, a monic polynomial of degree $k$ in $|\lambda_g(p)|^2$. Let $\mathcal L_v$ be the linear functional taking $e_k$ to $v^k$, where $v=\theta(p)p^{-w}$. In the Hecke relation the character cancels the power of $\overline{\omega^*(p)}$, giving $e_k e_h=\sum_{i=|k-h|}^{k+h}e_i$. The matrix of the resulting pairing through degree $K$ is therefore
\begin{equation}\label{evmatrix}
 \mathcal L_v(e_k e_h)=\sum_{i=|k-h|}^{k+h}v^i,\qquad
       0\le k,h\le K.
\end{equation}
In descending order of $k$, subtract $v$ times row $k-1$ from row $k$. This leaves an upper triangular matrix with diagonal $1,1+v,\ldots,1+v$, hence determinant $(1+v)^K\ne0$. Taking $K$ to be the degree of the local polynomial in $P_g^*$, we can choose $h_p\le K$ for which $\mathcal L_v$ is nonzero on its product with $e_{h_p}$. Thus the weight $W_g=P_g^*\prod_{p\in S_0}b_g(p^{h_p})$
has nonzero first multiplier. For instance, for a single omitted factor with $\Re s<1/2$ we can take $h_p=1$. The multiplier is $(1-u_p)\big((1+u_p+u_p^2)v-u_p(v^2+v+1)\big)
     =(1-u_p)(v-u_p)(1-u_pv)\ne0$
because $u_pv=p^{-1}$ and $|u_p|\ne |v|$.

For $\Re w>1/2$ we are done. Indeed $L_\theta(w)$ has an absolutely convergent Euler product and $d_+\ne0$. By \eqref{twmainweights} and \eqref{twavgmain} the average of $W_g A_g(w,\theta)$ with weight $\alpha_g k_T(t_g) Z(\mathbf z_g)D_0(\mathbf z_g)$ has a nonzero main term of order $T^2$. For $w=1/2$ and real $\theta$ the main term has order $T^2\log T$ by \eqref{twavgcentre}.

In the remaining cases on the critical line both terms in \eqref{twavgmain} can have order $T^2$. We eliminate the second by one further Hecke twist. Put $R=NQ\prod_{p\in S_0}p$ and choose $\ell$ prime to $R$ with $\theta(\ell)\ell^{-w}\ne \bar\theta(\ell)\ell^{w-1}$.
Indeed if $\tau=\Im w\ne0$, equality for all $\ell=1+kR$ would give $2\tau\log((1+(k+1)R)/(1+kR))\in2\pi\Z$ for every $k$, whereas these numbers tend to zero through nonzero values. For $\tau=0$ use $\theta^2\ne1$ on the units and the surjectivity of reduction from the units modulo $R$ to those modulo $Q$. We now insert $W_g\big(b_g(\ell)-\bar\theta(\ell)\ell^{w-1}\big)$.
The second main term vanishes, while the first is nonzero by the choice of $\ell$, \eqref{evmatrix}, $d_+\ne0$ and nonvanishing of $L^{(N)}(2w,\theta^2)$ on this line.

In each case any fixed finite set of forms contributes $O_A(T^{-A})$ for every $A$. Hence $P_g^* A_g(s,\xi)\ne0$ for infinitely many $g$. Twisting by $\mu$ as in Section~\ref{exactsection} gives distinct newforms of level $N$ and character $\psi$ with the same adjoint functions and real spectral parameters. The sign assertion is Lemma~\ref{signnew}.
\end{proof}

\subsection{The order formula}
\begin{proof}[Proof of Theorem~\ref{dirthm}]
Fix $s_0\in\strip$ and take $S=\{p:p\mid ND\}$. By Lemma~\ref{adjnonvan}, infinitely many $f\in\mathcal B_N(\psi)$ have real $t_f$ and $L^S(s_0,\operatorname{Ad}\pi_f\otimes\xi)\ne0$. Since $N_0=N$, this is precisely the adjoint factor of \eqref{primitiveproduct}. For these newforms $\rho_f(1)\ne0$, and $\KK_f(s_0+a)$ and the factors $S_{f,p}(X_p)$ are regular and nonzero. Omitting finitely many Euler factors of a Dirichlet $L$-function does not change its order in $\Re s>0$. Thus the lower bound in Section~\ref{undepleted} is attained by infinitely many newforms of exact level $N$. This proves \eqref{dirorder}.

The same minimum is attained for any full joint basis. Strong multiplicity one and the one-dimensional local newvector theorem imply that each exact-conductor line occurs in every such basis up to phase. Section~\ref{undepleted} gives the same lower bound on all additional forms.

Put $m=\ord_{s_0}L(s,\chi)$ and $d=d_M(s_0)$. The wave $U_{M,\chi,s_0}=\lim_{s\to s_0}(s-s_0)^d E_{M,\chi^2}(\cdot,s)$
is nonzero by \eqref{genEfourier}--\eqref{genCzero}. The minimum order of $(s-s_0)^d P_f(s)$ is $m$. Taking the constant coefficient proves \eqref{direquiv}. With $D=q=1$ and $M=N$ it gives \eqref{fixedzeta}.
\end{proof}

\begin{corollary}
Write $(s-s_0)^d E_{M,\chi^2}(z,s)=\sum_{k\ge0}U_k(z)(s-s_0)^k$ near $s_0$. The least $k$ for which $\ip{F_{f,\chi,D}}{U_k}_M\ne0$ for some $f$ is $\ord_{s_0}L(s,\chi)$, with order zero at a nonzero value. For this $k$ the period is nonzero for infinitely many $f$.
\end{corollary}
\begin{proof}
Apply \eqref{dirorder} after deleting any finite set. Conjugating the pairing before taking coefficients ensures that the variable is $s$.
\end{proof}

In particular, GRH for Dirichlet $L$-functions is equivalent to the following statement. For every primitive $\chi$ and every $s$ with $1/2<\Re s<1$, some mixed period in \eqref{direquiv} is nonzero. The functional equation supplies the other half of the strip.

\subsection{Examples}
Take trivial $\psi$ in the next two examples. For $N=2$, $q=3$ and $\chi$ the quadratic character modulo $3$, take $D=3$ and $M=18$. Both entries of the product use $R_0$. At the center the wave to test is $\partial_s E_{18,\chi^2}(\cdot,1/2)$. The only old subtraction occurs at $2$, and $c_B=1/2$. For $N=25$ and the character modulo $5$ given by $\chi(2)=\ii$, take $D=5$ and $M=25$. Raising is again necessary, but $\chi^2$ is nonprincipal and the ordinary value at the center is the correct test. The moment now has a supercuspidal projection at $5$ and no continuous term.

For an example with nontrivial $\psi$, let $N=27$ and let $\psi$ have order three and conductor $9$. Here $e=3$, $c=2$. Twisting by the quadratic character modulo $3$ takes newforms of level $9$ and character $\psi$ to newforms of conductor $27$. At $3$ the two inducing characters now have exponents $1$ and $2$. The adjoint is unchanged. If $\xi_3$ agrees with $\omega_3$ on the units, one of the two ratio characters in the twisted adjoint becomes unramified, so the moment includes a factor depending on $z_3$.

\subsection{Passage to the base surface}
We may write the periods on $X_0(N)$ itself. Choose representatives $\gamma_i$ for $\Gamma_0(M)\backslash\Gamma_0(N)$ and associate to a function $G$ of character $\bar\chi^2$ at level $M$ the vector $(G(\gamma_i z))_i$. Both a change of representatives and the action of $\Gamma_0(N)$ permute the coordinates and multiply them by scalars of modulus one. Tiling a fundamental domain gives
\[
 \ip{F}{G}_M=\int_{X_0(N)}\sum_i
              F(\gamma_i z)\overline{G(\gamma_i z)}\,\dd\mu(z).
\]
No degree factor occurs for this unnormalized measure.

There is also a scalar interpretation on the finite cover corresponding to the kernel of $\chi^2(d)$ in $\Gamma_0(M)$. On this cover $v=R_0^a f$ and $w=R_0^a f_{\chi,D}$ have the same weight, character and weight-Laplacian eigenvalue. By polarization $v\bar w=\tfrac14\sum_{k=0}^3\ii^k|v+\ii^k w|^2$ pointwise.
The integral on the cover is the subgroup index times the original integral. These superpositions need not be Hecke eigenstates.

\section{Contour shifts and individual Eisenstein series}\label{shiftsec}
The finite packets of \eqref{packet} may be formed on any of the indicated regular segments. For a compactly supported function the spectral expansion singles out the line $\Re s=1/2$. To see what happens on moving this line, write
\[
  H_f(s)=\ip{f}{E(\cdot,1-\bar s)}
       =\int_X f(z)E(z,1-s)\dd\mu(z),\qquad f\in C_c^\infty(X).
\]
This function is meromorphic in $\strip$ and agrees with $\ip f{E(\cdot,s)}$ on the critical line. The continuous projection is the integral of $U_f(z,s)=E(z,s)H_f(s)$ against $\dd s/(4\pi\ii)$ on this line, oriented upwards.
For $1/2<c<1$ the residue theorem on a finite rectangle with pole-free boundary gives
\[
 \int_{1/2-\ii T}^{1/2+\ii T}\! U_f\,\dd s
 =\int_{c-\ii T}^{c+\ii T}\! U_f\,\dd s
  +\int_{1/2-\ii T}^{c-\ii T}\! U_f\,\dd s
  +\int_{c+\ii T}^{1/2+\ii T}\! U_f\,\dd s
  -2\pi\ii\sum_{\rm inside}\operatorname{Res} U_f.
\]
Moving right we may encounter poles of $H_f(s)$ at $s=1-\rho/2$ with $\zeta(\rho)=0$. Moving left we may encounter poles of $E(z,s)$ at $s=\rho/2$. There can be cancellations in either direction. These possible poles should be distinguished from the zeros $\zeta(s)=0$ in \eqref{iff}. A shift to infinite height would require estimates for the horizontal integrals and the sum of the residues. The proofs of Theorems~\ref{order} and~\ref{packetthm} require no such shift.

\subsection{A point mass and a meromorphic coefficient}
Let $\rho$ be a simple zero of $\zeta$ in $\strip$ at which $E$ is regular. Every square is orthogonal to $E(\cdot,\rho)$, whereas $\partial_s E(\cdot,\rho)$ has nonzero period against infinitely many odd squares. In particular
\[
     \ip{u_j^2}{b+aE(\cdot,\rho)}=\ip{u_j^2}b
          \qquad(a\in\C,\ \text{every }j).
\]
The added term is unbounded in the cusp for $a\ne0$. In fact this holds for every nonzero reduced sum in \eqref{null}. Choose the largest $c$ occurring and then the largest order of differentiation $r$ for this $c$. For $c>1/2$ the leading terms in the constant coefficient are nonzero multiples of $y^{c+\ii\gamma}(\log y)^r$. On the critical line the reflected terms give the same contribution as the incoming terms by \eqref{scatreduction}. Dividing by $y^c(\log y)^r$ leaves a nonzero finite trigonometric polynomial in $\log y$ up to $o(1)$. Its limiting mean square is positive, which excludes boundedness.

For a compactly supported test the Plancherel coefficient, known almost everywhere, determines the meromorphic function $H_f$ by the identity theorem. Even multiplication by $\zeta$ loses no information about a holomorphic germ. For $\rho$ a zero of order $m$ and $H$ holomorphic near $\rho$, we have $H(\rho)=\frac{(\zeta H)^{(m)}(\rho)}{\zeta^{(m)}(\rho)}$.
Such continuation may be ill-conditioned. A point mass admits no continuation as a holomorphic density.

\subsection{The rational geodesic period}
By \eqref{continuous} the regularized difference $D=D_3$ satisfies
\begin{equation}\label{period}
 D(E(\cdot,s))=\frac{4-3^s-3^{1-s}}{3}
                      \frac{\La(s)^2}{\La(2s)} .
\end{equation}
The first factor is nonzero in $\strip$, since the roots of $z+3/z=4$ are $1$ and $3$. Thus for $s_0\in\strip$ and $m=\ord_{s_0}\zeta$ this period has order $2m-d(s_0)$, while the square periods have common order $m-d(s_0)$. In particular at a simple zero where $E$ is regular the derivative of the Eisenstein series is annihilated by $D$ but has nonzero period against some square. The proof of \eqref{jump} is independent of \eqref{period} and Theorem~\ref{main}.

\subsection{Fricke symmetry at higher level}
For $N>1$ every trivial-character newform is a Fricke eigenvector. Thus its density is invariant under $W_N$, and
\[
  \ip{b-b\circ W_N}{|f|^2}_N=0
     \qquad(b\in C_c^\infty(X_0(N)),\ f\in\mathcal B_N(1)).
\]
In \eqref{fixedzeta} each wave at $\infty$ has the same periods as its Fricke average. The periods therefore depend only on the Fricke average. At level one there is only one cusp.


\begin{thebibliography}{99}
\linespread{0.96}\selectfont

\bibitem{ba}
O.~Balkanova.
\href{https://doi.org/10.1007/s11139-020-00272-z}{\emph{The first moment of Maass form symmetric square $L$-functions}}.
Ramanujan J. \textbf{55} (2021), 761--781.
Numbering follows \href{https://arxiv.org/pdf/1912.05157}{arXiv:1912.05157}.

\bibitem{bf}
O.~Balkanova and D.~Frolenkov.
\href{https://ddd.uab.cat/pub/pubmat/pubmat_a2023v67n2/pubmat_a2023v67n2p611.pdf\#page=8}{\emph{An explicit formula for the second moment of Maass form symmetric square $L$-functions}}.
Publ. Mat. \textbf{67} (2023), 611--660.

\bibitem{bb}
V.~Blomer and F.~Brumley.
\href{https://arxiv.org/pdf/1003.0559\#page=2}{\emph{On the Ramanujan conjecture over number fields}}.
arXiv:1003.0559, Theorem~1.

\bibitem{gj}
S.~Gelbart and H.~Jacquet.
\href{https://www.numdam.org/article/ASENS_1978_4_11_4_471_0.pdf}{\emph{A relation between automorphic representations of $\mathrm{GL}(2)$ and $\mathrm{GL}(3)$}}.
Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{11} (1978), 471--542.

\bibitem{goldfeld}
D.~Goldfeld.
\href{https://www.math.columbia.edu/~goldfeld/Exploring.pdf\#page=2}{\emph{Arthur's truncated Eisenstein series for $\mathrm{SL}(2,\Z)$ and the Riemann zeta function, a survey}}. See the Fourier expansion in Section~1.

\bibitem{goldbook}
D.~Goldfeld.
\emph{Automorphic forms and $L$-functions for the group $\mathrm{GL}(n,\R)$}.
Cambridge Studies in Advanced Mathematics \textbf{99}, Cambridge University Press, 2006.

\bibitem{gr}
B.~H.~Gross and M.~Reeder.
\href{https://abel.math.harvard.edu/~gross/preprints/adjointgamma3.pdf\#page=48}{\emph{Arithmetic invariants of discrete Langlands parameters}}.
Section~7.4, Corollary~7.2.

\bibitem{hl}
J.~Hoffstein and P.~Lockhart, with an appendix by D.~Goldfeld, J.~Hoffstein and D.~Lieman.
\href{https://www.math.columbia.edu/~goldfeld/CoeffMaassForms.pdf}{\emph{Coefficients of Maass forms and the Siegel zero}}.
Ann. of Math. (2) \textbf{140} (1994), 161--181.

\bibitem{huaHuang}
S.~Hua and B.~Huang.
\href{https://arxiv.org/pdf/2201.00473\#page=18}{\emph{Determination of $\mathrm{GL}(3)$ cusp forms by central values of quadratic twisted $L$-functions}}.
Int. Math. Res. Not. IMRN (2023), no.~9, 7976--8007.

\bibitem{huaCorr}
S.~Hua and B.~Huang.
\href{https://doi.org/10.1093/imrn/rnaf087}{\emph{Corrigendum to \textquotedblleft Determination of $\mathrm{GL}(3)$ cusp forms by central values of quadratic twisted $L$-functions\textquotedblright}}.
Int. Math. Res. Not. IMRN (2025), no.~7, rnaf087.

\bibitem{hpy}
Y.~Hu, I.~Petrow and M.~P.~Young.
\href{https://arxiv.org/pdf/2411.05672\#page=24}{\emph{A generalized $\mathrm{PGL}(2)$ Petersson/Bruggeman/Kuznetsov formula for analytic applications}}.
Numbering follows arXiv:2411.05672, especially Theorem~2.1.

\bibitem{hum}
P.~Humphries.
\href{https://arxiv.org/pdf/1609.06740\#page=8}{\emph{Density theorems for exceptional eigenvalues for congruence subgroups}}.
arXiv:1609.06740, Section~3.2.

\bibitem{jut}
M.~Jutila.
\emph{On spectral large sieve inequalities}.
Funct. Approx. Comment. Math. \textbf{28} (2000), 7--18.

\bibitem{kl}
A.~Knightly and C.~Li.
\href{https://arxiv.org/pdf/1202.0189\#page=86}{\emph{Kuznetsov's trace formula and the Hecke eigenvalues of Maass forms}}.
arXiv:1202.0189, Sections~5--8.

\bibitem{km}
A.~Knightly and K.~Martin.
\href{https://kimballmartin.github.io/papers/sctrace.pdf\#page=6}{\emph{Counting newforms with prescribed ramified supercuspidal components}}.
Proposition~2.1.

\bibitem{lindenstrauss}
E.~Lindenstrauss.
\href{https://doi.org/10.4007/annals.2006.163.165}{\emph{Invariant measures and arithmetic unique ergodicity}}.
Ann. of Math. (2) \textbf{163} (2006), 165--219.

\bibitem{ms}
S.~D.~Miller and W.~Schmid.
\href{https://annals.math.princeton.edu/wp-content/uploads/annals-v164-n2-p02.pdf\#page=42}{\emph{Automorphic distributions, $L$-functions, and Voronoi summation for $\mathrm{GL}(3)$}}.
Ann. of Math. (2) \textbf{164} (2006), 423--488.

\bibitem{odlyzko}
A.~M.~Odlyzko.
\href{https://www-users.cse.umn.edu/~odlyzko/polya/index.html}{\emph{Correspondence about the origins of the Hilbert--P\'olya conjecture}}.

\bibitem{ram}
D.~Ramakrishnan.
\href{https://arxiv.org/pdf/math/0007203\#page=10}{\emph{Modularity of the Rankin--Selberg $L$-series, and multiplicity one for $\mathrm{SL}(2)$}}.
Ann. of Math. (2) \textbf{152} (2000), 45--111.

\bibitem{saha}
A.~Saha.
\href{https://arxiv.org/pdf/1412.5570\#page=13}{\emph{Large values of newforms on $\mathrm{GL}(2)$ with highly ramified central character}}.
arXiv:1412.5570, Lemma~2.36.

\bibitem{sz}
P.~Sarnak and P.~Zhao, with an appendix by M.~Woodbury.
\href{https://arxiv.org/pdf/1303.6972\#page=3}{\emph{The quantum variance of the modular surface}}.
arXiv:1303.6972, Theorems 1 and 2 and Remark 1.

\bibitem{spectral}
P.~Sarnak, notes by T.~Feng and G.~Oh.
\href{https://web.math.princeton.edu/~gyujino/Sarnak_course.pdf\#page=29}{\emph{Spectral theory of automorphic forms}}.
Section 5, spectral resolution.

\bibitem{schmidt}
R.~Schmidt.
\href{https://math.ou.edu/~rschmidt/papers/gl2.pdf\#page=20}{\emph{Some remarks on local newforms for $\mathrm{GL}(2)$}}.
Section~2.4, the Kirillov model.

\bibitem{soundararajan}
K.~Soundararajan.
\href{https://doi.org/10.4007/annals.2010.172.1529}{\emph{Quantum unique ergodicity for $\mathrm{SL}_2(\Z)\backslash\HH$}}.
Ann. of Math. (2) \textbf{172} (2010), 1529--1538.

\bibitem{watson}
T.~C.~Watson.
\href{https://arxiv.org/pdf/0810.0425\#page=56}{\emph{Rankin triple products and quantum chaos}}.
arXiv:0810.0425, Theorem 3.

\bibitem{young}
M.~P.~Young.
\href{https://arxiv.org/pdf/1306.1554\#page=18}{\emph{The quantum unique ergodicity conjecture for thin sets}}.
arXiv:1306.1554, Section 5.

\end{thebibliography}
\end{document}